\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\newcommand{\sourcepaper}[2]{\href{https://github.com/openai/math/blob/main/preprints/#1-December-25-2026/build/main.tex}{#2}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Deterministic recovery of sparse exponential sums and sharp erasure thresholds}}
\title[Sparse Fourier recovery]{Deterministic recovery of sparse exponential sums and sharp erasure thresholds}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We recover exponential sums without frequency separation. On an interval the deterministic bit time is polynomial in total multiplicity, logarithmic bandwidth and input and precision lengths. On a cube, with $k$ frequencies and polynomial amplitudes of degree at most $a$ in each coordinate, the sharp exponent of the positive corruption margin $1-2\tau-\sigma$ is $2k(a+1)-1$. For fixed orders and margin the sample count grows logarithmically with bandwidth.

On quadratic arrays the sharp erasure threshold is the minimum support fraction of a periodic sum in the permitted frequency set. We compute it for closed semialgebraic sets over the real algebraic numbers, give deterministic logarithmic designs and determine the accumulation structure of the bandwidth discontinuities.
\end{abstract}
\maketitle
A continuous observation set and an integer array lose information in different ways. A Remez estimate controls small values on the cube. A periodic sum can vanish on a positive proportion of an integer array, so on that array the decoder needs a support threshold. Parts~V--VIII determine this threshold.

\noindent Two signals compatible with the same record agree up to the noise on at least the fraction $\gamma$ of the sample. Their difference has at most $2k$ frequencies. Thus Theorem~\ref{p19:sharp} with $q=2k$ gives the exponent in Theorems~\ref{p20:sharp} and~\ref{p18:main}. The sampling step must retain this exponent on a finite set chosen before the frequencies are known. Theorem~\ref{p17:decode} addresses the dependence of the running time on $k$ by estimating translations instead of separating roots.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:17]{Translation operators on an interval} & \pageref{part:17}\\
II. & \hyperref[part:19]{Sharp sublevel estimates on a cube} & \pageref{part:19}\\
III. & \hyperref[part:20]{Decoding on continuous and integer boxes} & \pageref{part:20}\\
IV. & \hyperref[part:18]{Polynomial sample bounds in the model orders} & \pageref{part:18}\\
V. & \hyperref[part:23]{Quadratic sampling and arbitrary erasures} & \pageref{part:23}\\
VI. & \hyperref[part:24]{One design for simultaneous estimation} & \pageref{part:24}\\
VII. & \hyperref[part:21]{Effective thresholds for restricted frequencies} & \pageref{part:21}\\
VIII. & \hyperref[part:22]{Right derivatives and accumulation of band edges} & \pageref{part:22}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Translation operators on an interval}{17}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p17:proof:#1]{\ref*{p17:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p17:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\ab}[1]{|#1|}
\newcommand{\LL}{\mathcal L}
\newcommand{\cx}[1]{\|#1\|_{\square}}
\newcommand{\vv}{\mathcal V}

\section{Following a translation}\label{p17:sec1}
Consider the complex signals
\begin{equation}\label{p17:signals}
 f(x)=\sum_j P_j(x)\exp(2\pi\ii\xi_j x),\qquad
 \sum_j(1+\deg P_j)\le k,\qquad |\xi_j|\le F
\end{equation}
on $[0,1]$, with real $\xi_j$ and nonzero complex polynomials. Let $\vv$ be the span of the corresponding monomials times the waves. It is closed under translation. The algorithm initially knows only the integers $k,F\ge1$.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ax] (.2,.35)--(13.52,.35);
\foreach \x/\v in {1/0,5/{s},8/{s+d},12/{t}}{
\draw[navy,thick] (\x,.24)--(\x,.46) node[below=6pt]{$\v$};}
\draw[sea,very thick,->](1,.76)--(4.97,.76);
\draw[sea,very thick,->](5,.76)--(7.97,.76);
\draw[sea,very thick,->](8,.76)--(11.97,.76);
\draw[navy,<->](5,1.28)--(12,1.28)node[midway,above]{$t-s$};
\draw[rust,<->](8,2.06)--(12,2.06)node[midway,above]{$t-s-d$};
\node[navy]at(3.3,3.39){$\ds g_s(y)=\sum_i\lambda_{s,i}f(x_i+y)$};
\node[rust]at(9.81,3.39){$\ds r_s(y)=g_{s+d}(y)-g_s(d+y)$};
\end{tikzpicture}
\caption{The residual $r_s$ belongs to the same space as the signal. A small residual at a few sites bounds it at the remaining distance $t-s-d$. At this argument the two terms telescope along the path. The cost of translation is paid once per summand.}
\end{figure}

\begin{table}[H]\centering\small
\pdfbookmark[1]{Table of results}{p17:front-results}
\caption{Table of results. The numbers lead to the proofs.}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule
Input & Conclusion & Proofs\\
\midrule
Continuous frequencies & Deterministic polynomial bit time, quadratic logarithm in the sample count. & \pfat{decode}\\
A fixed space of waves & Most members of one deterministic family of small grids control all its translates. & \pfat{family}\\
Arbitrary query & Least squares controls the dyadic prefix. A recurrence in forward differences interpolates the remaining fraction of a step. & \pfat{prefix}, \pfat{fraction}\\
Extensions & Fixed dimension by products. Unknown damping with a tradeoff between sampling and amplification. & \pfat{product}, \pfat{damping}\\
\bottomrule
\end{tabularx}
\end{table}

Use $L=\lceil\log_2(2+F)\rceil$. All constants below are absolute unless subscripted. Polynomial bounds in $k$ may contain a constant factor.

\begin{maintheorem}\label{p17:decode}
There is a deterministic design of at most $(2k)^C L^2$ distinct rational sites. From rational complex data $y$ on these sites and a precision $b\ge1$, one can evaluate a single function $g$ at rational queries in $[0,1]$. Simultaneously for every $f$ in \eqref{p17:signals},
\[
 \sup_{x\in[0,1]\cap\mathbb Q}|g(x)-f(x)|\le C^k L\,v+2^{-b}
\]
whenever $|y-f|\le v$ on all but a fraction $1/((2k)^C L)$ of the sites. Declared erasures may be filled arbitrarily and counted as errors. Design and evaluation each take bit time polynomial in $k,L,b$ and the binary lengths of their arguments. The site list is independent of the precision, amplitudes and noise.
\end{maintheorem}

The output is an evaluation algorithm. The same bound holds at real arguments when the final scalar series is evaluated there. Requiring $g$ to be returned in the form \eqref{p17:signals} would impose a separate parameter estimation problem.

\paragraph{Previous work.}
Chen, Kane, Price and Song \cite{b17-ckps} give randomized interpolation with an $L^2$ guarantee and no frequency gap. Li, Song and Xie \cite{b17-lsx} give deterministic interpolation with a gap. The argument below fits all prefixes against the same translation space.

\section{A family of small grids}\label{p17:sec2}
We first prove that there are few possible frequencies carrying substantial energy after multiplication by a smooth window. The estimate must depend on the norm of the sum. Even a bounded signal may have enormous coefficients.

\begin{lemma}\label{p17:family}
One can construct in bit time polynomial in $k,L$ a list of at most $(2k)^C L$ grids $X\subset[0,1/8]$ of at most $(2k)^C$ points each. For every fixed space $\vv$ as above, more than $7/8$ of the grids satisfy
\begin{equation}\label{p17:norming}
       \|u\|_{\infty,[-2,2]}\le D\max_{x\in X}|u(x)|,\qquad u\in\vv,
       \qquad D=C_0^k .
\end{equation}
One may also translate each such grid by any amount in $[0,1/16]$, retaining the estimate on $[0,1]$.
\end{lemma}
\begin{proof}\proofmark{family}
Work first on $[0,1]$ and then divide the grid by eight. We give polynomial choices throughout, with large exponents to simplify the estimates.

\paragraph{An interval estimate.}
Extending an interval to twice its length with one endpoint fixed costs at most $2^{6k}$ in supremum. Indeed, after rescaling to $[0,1]$, to reach $t\in[1,2]$ consider $u(jt/(2k))$. Its recurrence has order at most $k$ and roots of modulus one with multiplicities. Pad to order $k$. Multiplying the generating series by $\prod_{l=1}^k(1-z_l w)$ leaves a polynomial of degree below $k$ with coefficients bounded by $2^k$ times the original supremum. In the reciprocal product the coefficient at $j\le2k$ has modulus at most $\binom{j+k-1}{k-1}$. Convolution gives the assertion. Reflection treats the other end.

We also need $\|u\|_\infty^2\le M\int_0^1|u|^2$ with $M=1000k^2$. To see this, let $G(t)$ be the Gram matrix of a basis on $[0,t]$. Its logarithmic determinant derivative equals the squared norm of evaluation at $t$ for that interval, by differentiating the integral. Translation to $[-t,0]$ identifies it with the squared norm of evaluation at zero, hence the derivative is nonincreasing. We bound the integral of this derivative over $[t/2,t]$. On $[0,t]$ the $L^2$ norm is at most $2^{8k}$ times the norm on $[0,t/2]$. For a direct proof use step $t/(2k)$ and initial points in $[0,t/(2k)]$. The same recurrence estimate bounds each later sample by $2^{6k}$ times the Euclidean norm of the first $k$ samples. Square, sum over the $2k$ samples and integrate the initial point. Thus
\[
 \log\det G(t)-\log\det G(t/2)\le 16k^2\log2 .
\]
The endpoint norm squared is at most $32k^2\log2/t$. Reflection about the midpoint followed by conjugation preserves the space. Apply this bound on the longer side of any evaluation point, proving the claimed estimate.

\paragraph{A short list of integer frequencies.}
Normalize $\|u\|_{\infty,[0,1]}=1$. Set $\delta=1/(16M)$. Convolve the indicator of $[\delta,1-\delta]$ with $2k+3$ uniform probability densities on $[-\delta/(2k+3),\delta/(2k+3)]$, obtaining $\chi$. It is one on $[2\delta,1-2\delta]$ and vanishes outside $[0,1]$. In particular $\int|\chi u|^2\ge 1/(2M)$. Its derivatives through order $2k+2$ have $L^1$ norm at most $R^j$ in order $j$, where $R=(2k+3)/\delta$, by differentiating distinct factors.

For an integer $n$ at distance $d_n>0$ from the frequency list, use the differential equation of $u$ and integrate by parts against $\chi(x)e^{-2\pi\ii nx}$. Normalize the constant term to one after modulation. The coefficient of the derivative of order $j$ is bounded by $\binom kj(2\pi d_n)^{-j}$. Thus for $d_n\ge 2kR$,
\[
        |\widehat{\chi u}(n)|\le (2kR/d_n)^2 .
\]
Indeed the first integration expresses the coefficient as a sum with at least one derivative of the window. Apply the same identity once more to every term. The total is bounded by $((1+R/(2\pi d_n))^k-1)^2$, since derivatives of order up to $2k$ are available.

Take $B=10^4 k^3R^2 M$. All but $1/(20M)$ of the absolute Fourier sum lies in the set $\Gamma$ of integers at distance at most $B$ from a frequency. This follows by summing the inverse squares outside each interval. The series converges absolutely to the windowed function. We have $|\Gamma|\le S=k(2B+3)$, uniformly over the space.

\paragraph{Testing the short list.}
Choose grids on the circle so that, for this fixed $\Gamma$, most have
\begin{equation}\label{p17:bias}
       \left|\frac1{N}\sum_{j=0}^{N-1}
             \exp(2\pi\ii(n-n')x_j)\right|\le\frac1{4S}
                 \qquad(n\ne n'\text{ in }\Gamma).
\end{equation}
The restricted Fourier matrix then has normalized Gram matrix at least $3I/4$ by the row sum bound. Parseval and the tail bound imply $\max_j|u(x_j)|\ge1/(4\sqrt M)$ because $0\le\chi\le1$. This works for the entire space at once. Rescale by eight and extend by the interval estimate to obtain \eqref{p17:norming}, for instance with $C_0=2^{90}$. Translation follows by applying the result to $u(\,\cdot+t)$.

\paragraph{Constructing the grids.}
To keep the number of grids linear in $L$, use primes in $[P,2P]$ with $P$ a sufficiently large fixed power of $2S L$. A nonzero difference of elements of $\Gamma$ has absolute value at most $2(F+B)$. By counting its large prime divisors, at most
$S^2\log(2(F+B))/\log P$ primes identify any two of them. Take
\[
             J=\left\lceil 100 S^2
               \frac{\lceil\log_2(2(F+B))\rceil}{\lfloor\log_2 P\rfloor}
                      \right\rceil
\]
primes, available by the prime count in \cite{b17-rs} and found by sieving. For definiteness one may use $P=(2S L)^{20}$. Fewer than $1/32$ of the primes are bad.

At prime $p$ take grids $x_j=jh/p\bmod1$ of length $N=(100S)^{6}$, for a deterministic list of multipliers $h\in\{1,\ldots,p-1\}$. For each nonzero residue $v$, the proportion of multipliers with
\[
                    \|vh/p\|_{\R/\Z}< 2S/N
\]
is at most $1/(1000S^2)$, by counting residues. Outside this set the geometric sum gives \eqref{p17:bias}. Take a common list length $m_0=\lceil 10^4 S^2\lceil\log_2(2P)\rceil\rceil$. For each $p$ choose its list so that each $v$ is bad in less than $1/(32S^2)$ of the list. For independent uniform choices the expected sum over $v$ of
\[
        2^{\,\#\text{ bad choices for }v-\lfloor m_0/(32S^2)\rfloor}
\]
is at most $2P(1+1/(1000S^2))^{m_0}2^{-\lfloor m_0/(32S^2)\rfloor}<1$.
Choose each multiplier by minimizing the conditional expectation. This uses rational arithmetic of polynomial bit length. A union bound over differences proves the required success fraction. The number $Jm_0$ is polynomial in $k$ times $L$ because $\log P=O(\log(2k)+\log L)$. All exponents are absolute.
\end{proof}

\section{Fitting translations by least squares}\label{p17:sec3}
Let $H$ be the least integer with $2^H\ge 1024 k F$, and write $h=2^{-H}$. We first handle queries $t\le1/2$. For one grid $X=\{x_i\}$ of Lemma~\ref{p17:family}, possibly translated as there, take the readings
\begin{equation}\label{p17:readings}
 f(x_j),\qquad f(x_i+x_j+d)\quad
    (d=0,2^{-1},\ldots,2^{-H}),\qquad
 f(x_i+lh)\quad(0\le l<2k).
\end{equation}
All arguments belong to $[0,1]$. Write $t=s+rh$ with $s=h\lfloor t/h\rfloor$ and $0\le r<1$. Express $s$ as a sum of distinct binary steps and list the partial sums as $s_0=0,\ldots,s_m=s$ with $d_a=s_a-s_{a-1}$. Let $M_d$ be the observed matrix at step $d$ and $b_0$ the observed row at the single points.

\begin{lemma}\label{p17:prefix}
If $X$ is a grid of Lemma~\ref{p17:family} satisfying \eqref{p17:norming} on $[0,1]$ and every reading in \eqref{p17:readings} has error at most $v$, regularized least squares computes estimates of $f(s+lh)$ for $0\le l<2k$ with errors bounded by $C^k(H+1)v$.
\end{lemma}
\begin{proof}\proofmark{prefix}
We use the following fact twice. For rational complex data $A,b$ and positive rational $R^2$ we can compute a rational complex vector $z$ in polynomial bit time with
\[
 \|z\|_2\le2R,\qquad \|Az-b\|_2\le\min_{\|w\|_2\le R}\|Aw-b\|_2 .
\]
Take the least norm least squares solution if it fits the larger ball. Otherwise use $z=(A^*A+\lambda I)^{-1}A^*b$ with $\lambda$ a power of two making the norm lie in $[R,2R]$. Such a choice works by minimizing the penalized sum of squares. In singular coordinates the norm is nonincreasing and halving $\lambda$ at most doubles it. Starting at one, double or halve as needed. At the smallest positive eigenvalue of $A^*A$ the norm is at least half its limit at zero, and it is always at most $\|A^*b\|_2/\lambda$. The smallest positive eigenvalue is at least $2^{-\mathrm{poly}}$ in the input length, since the product of nonzero eigenvalues is a nonzero characteristic coefficient of polynomial bit length and each eigenvalue is bounded by the trace. All solves, including the least norm solution by restriction to the row space, use rational linear algebra.

Write $N=|X|$ and fit all complex rows $\lambda_a$ together with $R^2=(m+1)D^2$, using the concatenated residual
\[
           \lambda_0 M_0-b_0,\qquad
             \lambda_a M_0-\lambda_{a-1}M_{d_a}\quad(1\le a\le m).
\]
For each $s_a$ the evaluation on $\vv$ is a linear combination of grid evaluations of absolute coefficient sum at most $D$, by \eqref{p17:norming} and Hahn--Banach. Applied to $u(x)=f(x+y)$ these rows solve the noiseless equalities for every $y$. They fit the smaller ball and give observed residual norm at most $2Dv\sqrt{N(m+1)}$.

For the computed rows put $g_a(y)=\sum_i\lambda_{a,i}f(x_i+y)$. Their true residuals $g_0-f$ and $g_a(\,\cdot\,)-g_{a-1}(\,\cdot+d_a)$ belong to $\vv$. The norm of all grid residuals together is at most $7NDv\sqrt{m+1}$, since each noise matrix has operator norm at most $Nv$ and the row tuple has norm at most $2R$. By \eqref{p17:norming} and Cauchy--Schwarz the sum of the individual supremum norms on $[0,1]$ is at most $7ND^2v(m+1)$.

Evaluate residual $a$ at $s-s_a+lh$ and add, including the initial residual at $s+lh$. All arguments lie in $[0,1]$. The result is $g_m(lh)-f(s+lh)$. Apply $\lambda_m$ to the observed last group in \eqref{p17:readings}, at additional cost at most $2R\sqrt N v$. Since $N$ is polynomial in $k$, this proves the estimate.
\end{proof}

\section{The last fraction of a step}\label{p17:sec4}
A dense mesh chosen according to the target accuracy would change the sample bound. Instead use the first $2k$ forward differences. We need only a stable recurrence for them, and can choose its coefficients by a second least squares fit.

\begin{lemma}\label{p17:fraction}
Suppose $w(t)$ is a sum of total multiplicity at most $k$ as in \eqref{p17:signals} with $|2\pi\xi_j|\le1/(100k)$. From rational estimates of $w(0),\ldots,w(2k-1)$ with errors at most $\epsilon$, one can evaluate at $r\in[0,1]$ with error at most $C^k\epsilon+2^{-b}$. For rational $r$ the bit time is polynomial in $k,b$ and all input lengths. The algorithm needs no bound on $\epsilon$.
\end{lemma}
\begin{proof}\proofmark{fraction}
Let $a_j=\Delta^j w(0)$ with $\Delta w(t)=w(t+1)-w(t)$ and let $u_j$ be the observed forward differences through $2k-1$. Their errors are at most $4^k\epsilon$. The sequence $a$ satisfies a monic recurrence $Q$ of degree $k$ with roots $\exp(2\pi\ii\xi_j)-1$ of the corresponding multiplicities, padding with zeros. Indeed each factor lowers the polynomial degree on its own wave. Thus the sum of the absolute nonleading coefficients is at most
$(1+1/(100k))^k-1<1/50$.

Fit $P(z)=z^k+\sum_{i<k}p_i z^i$ to the residuals $u_{j+k}+\sum_{i<k}p_i u_{j+i}$ for $0\le j<k$, using the preceding rule with variables $2^{k-i}p_i$ and radius $1/16$. For $Q$ the weighted absolute sum is at most $(1+2/(100k))^k-1<1/16$. Hence the Euclidean residual norm is at most $2\sqrt k\,4^k\epsilon$, and $\sum|p_i|\le1/8$ by Cauchy--Schwarz since $\sum_{i<k}4^{i-k}<1$. Generate $b_j$ by $P$ from the first $k$ observed differences. For $j<2k$ induction gives $|b_j-a_j|\le 6\sqrt k\,4^k\epsilon$, comparing first with $u_j$.

The whole difference sequence satisfies the product recurrence $PQ$, with sum of absolute nonleading coefficients at most $(1+1/8)(1+1/50)-1<1/2$. Hence its maximum decreases by at least a factor two in each successive block of $2k$ entries. The series
\[
                    w(r)=\sum_{j\ge0}\binom rj a_j
\]
is the ordinary binomial expansion on each wave. Differentiating with respect to its frequency recovers polynomial factors by locally uniform convergence inside the circle of convergence, using the logarithm near one. Since $|\binom rj|\le1$, replacing $a_j$ by $b_j$ costs at most $24k^{3/2}\,4^k\epsilon$.

For a finite output, the bound on the coefficients of $P$ gives a decay factor $1/8$ per block of $k$ terms in $b_j$. Truncate once the geometric tail from the first block is below $2^{-b}$. The number of blocks is polynomial in $b,k$ and the input bit length. A common denominator for the recurrence coefficients costs at most its bit length per step in integer arithmetic. The recursion for the binomial coefficients also has polynomial bit length. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p17:decode}]\proofmark{decode}
Use the full grid family for $t\le1/2$ and again on the reflected signal for $t>1/2$. Each grid gives a block of at most $B_0=(2k)^{C_1} L$ distinct sites for a common absolute $C_1$. Translate each grid by a rational number in $[0,1/16]$ so that sites from different blocks are disjoint, also across the two orientations. Indeed each site in a block moves affinely with nonzero slope, and a list with one more candidate than the number of pairs of sites suffices by sequential choice. Merge duplicate sites within a block. Neither translation nor reflection changes the proportion guarantee of Lemma~\ref{p17:family}.

Let $J_0$ be the number of blocks per orientation. Fewer than $J_0/4$ blocks are hit by large errors if the bad fraction is at most $1/(16B_0)$ since the total number of sites is at most $2J_0B_0$. For each fixed comparator $f$ more than half the blocks in the requested orientation are therefore good and unhit. Apply Lemma~\ref{p17:prefix}, followed by Lemma~\ref{p17:fraction} to $w(r)=f(s+rh)$, with precision $b+2$. The real and imaginary medians satisfy the resulting error bound up to $\sqrt2$. The argument uses the same data for every comparator. Absorb $H+1=O(L+\log(2k))$ into the stated bound. The construction, the least squares fits and all subsequent computations use polynomial bit time.
\end{proof}

\begin{corollary}\label{p17:product}
On $[0,1]^d$ suppose every coordinate slice belongs to \eqref{p17:signals}, with the same $k,F$. There is deterministic interpolation with at most $(2k)^{C d}L^{2d}$ sites, tolerance $((2k)^C L)^{-d}$ for arbitrary errors, and uniform error $(C^k L)^d v+2^{-b}$. Bit time is polynomial in the same parameters for fixed $d$.
\end{corollary}
\begin{proof}\proofmark{product}
Use the product design. Evaluate the first coordinate on each fibre, then the second and so on. If a fraction at most $\rho^d$ of the data are bad, at most $\rho^{d-1}$ of the first fibres have bad fraction greater than $\rho$. Iterate with the one-dimensional tolerance for $\rho$. At each step compare against the true slice. Round intermediate answers with precision $b+O(d(k+\log L))$ to absorb accumulated roundoff and keep bit lengths polynomial. If the slice hypotheses are imposed on real arguments, this reasoning applies there with the exact convergent evaluation series in place of rounding.
\end{proof}

\section{Damping and growth}\label{p17:sec5}
Real growth need not enter the amplification constant if we allow extra samples. Each term may grow or decay at its own unknown rate.

\begin{corollary}\label{p17:damping}
In \eqref{p17:signals} allow each term an additional factor $e^{\eta_j x}$ with $|\eta_j|\le D_0$, where the $\eta_j$ are real and $D_0\ge1$ is an integer. Choose any positive integer $W$ and set $K=k+\lceil D_0/W\rceil$. There is a deterministic design with at most $W(2K)^C L^2$ sites, tolerance $1/(W(2K)^C L)$ and uniform error at most $C^K L v+2^{-b}$. Bit time is polynomial in $W,K,L,b$ and the input lengths. In particular $W=D_0$ keeps the amplification independent of the growth bound.
\end{corollary}
\begin{proof}\proofmark{damping}
Divide the interval into $W$ equal pieces and rescale each to $[0,1]$. The new real exponents are bounded by $d=D_0/W$. We check the earlier proof with budget $K$.

For the interval estimate the recurrence roots at step $s>0$ have modulus at most $e^{ds}$. Divide sample $j$ by $e^{jds}$ before the generating function argument. The same coefficient bounds apply to roots in the closed disk. On an interval of length one extended to length two this costs at most $e^{2d}$ in addition to $2^{6k}$, within $2^{6K}$. In each doubling from an interval of length $\ell$ the additional cost is at most $e^{2d\ell}$. To extend $[0,1/8]$ to cover $[-2,2]$ use five doublings to the right and one to the left. The sum of starting lengths is less than eight, so $2^{90K}$ still suffices including the grid factor $4\sqrt{1000K^2}$.

For the Gram estimate on subintervals of length at most one the same rescaling in the integrated recurrence costs at most $e^d$. Reflection changes the sign of the real exponents, so apply the endpoint estimate to the reflected space at the other end. This gives $M=1000K^2$. In the window calculation the denominators are now $2\pi\ii(n-\xi_j)-\eta_j$, with the rescaled frequencies and exponents. Their moduli are still at least $2\pi|n-\xi_j|$. The same grid construction therefore applies with $K,F$.

At step $h$ chosen with $K,F$ we have $h(2\pi F+d)\le(2\pi F+d)/(1024KF)$. When $d>F$, decrease $h$ by a further factor $2^{\lceil\log_2(1+\lceil d\rceil)\rceil}$. In both cases $h(2\pi F+d)\le8/(1024K)$, so every difference root has modulus less than $1/(100K)$. The binomial expansion is valid for these complex exponents. The number of steps remains $O(L+\log(2K))$.

Use the same local design on every piece. If a piece contains $N$ sites there are at most $WN$ sites in the union. The global bound on the number of errors therefore gives the required local bound on every piece, even with common endpoints. Take either adjacent answer at a shared endpoint.
\end{proof}
\par\endgroup

\begingroup
\piece{II}{Sharp sublevel estimates on a cube}{19}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p19:proof:#1]{\ref*{p19:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p19:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\gi}{\mathrm i}
\newcommand{\HH}{\mathcal H}
\newcommand{\prob}{\mathbb P}

\section{The power and the constant}\label{p19:sec1}
Write $Q=[0,1]^d$ with Lebesgue probability measure. Let
\begin{equation}\label{p19:class}
 f(x)=\sum_{i=1}^q P_i(x)\exp(\lambda_i\cdot x),\qquad
 \deg_{x_j}P_i\le m_{ij}-1,\qquad |\Re\lambda_{ij}|\le B,
\end{equation}
where $m_{ij}\ge1$ are integers, $B\ge0$ and the coefficients and exponents may be complex. Let $q\ge2$ and set
\[
 N=\max_j\sum_i m_{ij},\qquad r=N-1,\qquad \delta_{ij}=N-m_{ij}.
\]
In each row $i$ choose a column $j_i$ of largest degree. Put
\[
       \mathcal A=\max_{1\le i\le q}\prod_{j\ne j_i}\frac r{\delta_{ij}} .
\]
All factors lie between one and $r$. An empty product equals one.

\begin{maintheorem}\label{p19:sharp}
For every measurable $E\subset Q$ of volume $\beta>0$,
\begin{equation}\label{p19:main}
 \|f\|_{\infty,Q}\le e^{C_d B}
 \left(\frac{C_d\mathcal A}{\beta}\right)^r \|f\|_{\infty,E}.
\end{equation}
The power $r$ is necessary for each array. Even at $B=0$, the least possible base multiplying $1/\beta$ with this power is at least $c_d\mathcal A$.
\end{maintheorem}

For $m_{ij}=a+1$ one has $\mathcal A\le2^{d-1}$. In this case the constant in the base is independent of $q$ and $a$. If the degrees vary with the term alone, $\mathcal A=(r/(N-\max_i m_i))^{d-1}$ where $m_{ij}=m_i$. With a single term the product $(x_1\cdots x_d)^a$ for $a\ge1$ and $d\ge2$ requires a logarithmic correction at power $a$.

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p19:front-results}
\centering\small
\caption{Table of results. The numbers lead to the proofs.}\label{p19:tab:results}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.1\linewidth}@{}}
\toprule
Setting & Conclusion & Proofs\\
\midrule
Exponential polynomials & The optimal power and the cost of unequal multiplicities on a cube. & \pfat{sharp}\\
Two coordinates & A restriction estimate for each of two parts of a sum bounds a critical negative moment in at least one direction. & \pfat{two}\\
Product spaces & The univariate power persists under a condition on the two parts in each pair of coordinates. & \pfat{tensor}\\
\bottomrule
\end{tabularx}
\end{table}

The interval Tur\'an--Nazarov inequality \cite[Theorem 1.1]{b19-fy} gives \eqref{p19:main} in one dimension. Brudnyi and Yomdin \cite[Theorem 3.2]{b19-by} give a multivariate inequality for constant coefficients on convex bodies. Restricting \eqref{p19:class} to lines can raise the degree of each polynomial from $m_i-1$ to $d(m_i-1)$. Successive coordinate restrictions preserve the individual degrees, but a bound $\prob(|f|\le t)\le C t^{1/r}$ on a normalized line permits a logarithm at the next integration. We show that at every step one can choose a coordinate for which that integral converges with a quantitative bound.

For $\|f\|_{\infty,Q}=1$, write
\[
 Z_i(u)=\sup\{|f(x)|:x\in Q,\ x_i=u\}.
\]
The required integral is $\int_0^1 Z_i(u)^{-1/r}\dd u$. It can be infinite for a function of $x_i$ alone. The proof shows that at most one coordinate can have a large integral, even when the small values responsible for the two integrals occur at different levels.

\section{Interpolation in two coordinates}\label{p19:sec2}
We first state the argument for continuous functions. For this proof we say a subspace $V$ of $C[0,1]$ has order $a$ if its dimension is at most $a+1$ and it satisfies
\begin{equation}\label{p19:norm}
 \|g\|_{\infty,[0,1]}\le D^r |A|^{-a}\|g\|_{\infty,A}
 \qquad(g\in V,\ |A|>0).
\end{equation}
Here $D\ge1$ and $r\ge1$ are fixed throughout the argument. We use compact $A$.

\begin{lemma}\label{p19:two}
Let $f$ be continuous of supremum one on $Q$. In two distinct coordinates $i,j$ suppose the sections on parallel lines satisfy \eqref{p19:norm} with order $r$. Suppose $f=g+h$ where each $i$-section of $g$ lies in one common space of order $a$ and each $j$-section of $h$ in one common space of order $b$, with $a,b\ge0$ integers and $a+b=r-1$. Then
\[
 \min_{\nu=i,j}\int_0^1 Z_\nu(u)^{-1/r}\dd u
       \le C D^3\,\frac{r}{1+\min(a,b)} .
\]
\end{lemma}
\begin{proof}\proofmark{two}
For a compact set $A$ of length $\alpha>0$ take interpolation nodes in $A$ maximizing the absolute evaluation determinant of a basis of the space of order $a$. By \eqref{p19:norm} this determinant is nonzero. Each cardinal function has modulus at most one on $A$ by replacing a row of the determinant. Thus interpolation $P$ in coordinate $i$ reproduces $g$, with norm from $A$ to the interval at most
$(a+1)D^r\alpha^{-a}\le(2D)^r\alpha^{-a}$. For the zero space take the zero operator. Likewise a compact $B'$ of length $\beta'>0$ gives $Q'$ in coordinate $j$ reproducing $h$. The operators commute. Since $(I-P)(I-Q')f=0$,
\begin{equation}\label{p19:cross}
                  f=Pf+Q'f-PQ'f .
\end{equation}
The last term uses just the rectangular intersection of the two sets of slices.

Put $A=\{Z_i\le e^{-rs}\}$ and $B'=\{Z_j\le e^{-rt}\}$ for $s,t\ge0$. Write
\[
 S_i(s)=e^s |A|,\qquad S_j(t)=e^t|B'|,\qquad D_0=2D .
\]
Both functions are bounded by $D$ by applying the full line estimate through a maximum. At positive lengths set $p=D_0^r\alpha^{-a}$ and $p'=D_0^r(\beta')^{-b}$. The three terms in \eqref{p19:cross} give
\begin{equation}\label{p19:both}
 1\le p e^{-rs}+p'e^{-rt}+pp'e^{-r\max(s,t)} .
\end{equation}
The maximum in the last exponent uses the better of the two bounds on the intersection.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[navy!10](0,0)rectangle(4,3.06);
\fill[sea!27](1.06,0)rectangle(2.25,3.06);
\fill[rust!21](0,1.03)rectangle(4,1.92);
\fill[navy!76](1.06,1.03)rectangle(2.25,1.92);
\draw[navy](0,0)rectangle(4,3.06);
\draw[sea,thick](1.06,0)--(2.25,0)node[midway,below]{$A$};
\draw[rust,thick](0,1.03)--(0,1.92)node[midway,left]{$B'$};
\foreach \x in {1.21,1.65,2.09}{\foreach \y in {1.25,1.7}{\fill[white](\x,\y)circle(1.6pt);}}
\draw[->,navy](2.25,1.18)--(4.35,.56)node[anchor=west]{$PQ'f$};
\node[sea]at(1.66,2.47){$Pf$};
\node[rust]at(3.23,1.5){$Q'f$};
\begin{scope}[shift={(6.64,.06)}]
\draw[ax](0,0)--(5.88,0)node[right]{$t$};
\draw[ax](0,0)--(0,3.15);
\draw[navy!40,dashed](2.2,0)node[below]{$s$}--(2.2,2.6);
\draw[sea,very thick,domain=0:5.6,samples=161] plot (\x,{2.45*exp(-1.1*abs(\x-2.2))});
\node[navy,anchor=west]at(2.6,2.59){$C D^3 e^{-c|s-t|}$};
\node[sea,anchor=west]at(2.88,1.68){$c=(1+\min(a,b))/r$};
\end{scope}
\end{tikzpicture}
\caption{The cross term uses values at a product of two sets of interpolation nodes. When the first two terms of \eqref{p19:both} are small, the smaller normalized slice measure decays exponentially in the distance between the two levels.}
\end{figure}

Put $l=1+\min(a,b)$. Discard zero values of $S_i$ and the levels where $pe^{-rs}>1/4$, and do the same for $j$ with $p'e^{-rt}$. At discarded levels
\[
 S_i(s)\le 4D_0^2 e^{-ls/r}.
\]
Indeed $S_i(s)^a<4D_0^r e^{-(r-a)s}$ in the second case. Raise the left side to order $r$ by multiplying by at most $D_0^{r-a}$, and use $r-a=b+1\ge l$. This also covers $a=0$.

For two retained levels \eqref{p19:both} implies
\[
 S_i(s)^a S_j(t)^b
 \le 2D_0^{2r}\exp\big(as+bt-r\max(s,t)\big)
 \le 2D_0^{2r}e^{-l|s-t|}.
\]
Since $a+b=r-1$, multiplying by the smaller value yields
\begin{equation}\label{p19:decay}
 \min(S_i(s),S_j(t))\le 2D_0^3 e^{-l|s-t|/r}.
\end{equation}
If both coordinates have retained levels, take a value at least half the supremum over the union of the two sets of values, say at $s$ for $i$. At every retained $t$ the minimum is at least $S_j(t)/2$. Integrate \eqref{p19:decay} in $t$ and add the discarded levels. If a coordinate has no retained level, just use its discarded bound. Finally the layer integral equals
$1+\int_0^\infty S_\nu(t)\dd t$ for the corresponding coordinate $\nu$.
\end{proof}

\section{The product estimate}\label{p19:sec3}
\begin{theorem}\label{p19:tensor}
Let $\HH\subset C(Q)$ satisfy the line bound \eqref{p19:norm} of order $r$ in every coordinate. In each pair of coordinates suppose every $f\in\HH$ admits the decomposition of Lemma~\ref{p19:two} with $1+\min(a,b)\ge l$. Assume the same hypotheses after freezing any coordinates. Then for nonzero $f\in\HH$ and $t>0$,
\[
 \prob\{|f|\le t\|f\|_\infty\}\le
 D(C D^3 r/l)^{d-1} t^{1/r}.
\]
For $d\ge2$ all but at most one of the normalized slice suprema have negative moment of order $1/r$ bounded by $C D^3 r/l$.
\end{theorem}
\begin{proof}\proofmark{tensor}
Normalize the supremum to one. Two exceptional coordinates would contradict Lemma~\ref{p19:two}. In dimension one the result follows from \eqref{p19:norm}. For $d\ge2$ fix a coordinate $i$ satisfying the moment bound. Condition on $x_i=u$ and use induction on the remaining coordinates with threshold $t/Z_i(u)$. The zero slices have measure zero by the moment bound. Integration gives the result.
\end{proof}

\section{Different degrees in every column}\label{p19:sec4}
\begin{proof}[Proof of Theorem~\ref{p19:sharp}]\proofmark{sharp}
In coordinate $j$, the terms indexed by a nonempty subset $I$ belong to a space of dimension at most $\sum_{i\in I}m_{ij}$, spanned by the functions $x^s\exp(\lambda_{ij}x)$ for $0\le s<m_{ij}$ and $i\in I$. The interval Tur\'an--Nazarov inequality gives \eqref{p19:norm} with order $\sum_{i\in I}m_{ij}-1$ and $D=C\exp(CB/r)$. Indeed replace all monomials multiplying a given exponential by finite differences using $m_{ij}$ nearby imaginary shifts in total and pass to the uniform limit. We may increase an order in \eqref{p19:norm}. Freezing coordinates preserves these bounds.

\paragraph{Choosing two columns.}
Call an entry large if it exceeds $2N/3$. There is at most one in each column. For a pair of columns $j,k$ we assign each row to one of them. Let $u,v$ be the sums of assigned entries in their respective columns. We need $u+v\le N$. We may then inflate $u,v$ to positive integers of sum $N$ and apply Lemma~\ref{p19:two} with the inflated values minus one. An empty part represents the zero function.

Unless both columns have a large entry in the same row, an assignment exists for which both inflated values are at least $N/3$. If both have large entries in different rows, assign each such row to the opposite column and distribute the other rows arbitrarily. In either column the assigned sum is at most $N/3$. If column $j$ has no large entry, pad its entries to sum $N$, keeping each at most $2N/3$. Real padding suffices. Divide the rows into two parts of padded mass between $N/3$ and $2N/3$ by isolating a term of mass at least $N/3$ if present, or accumulating terms until first reaching $N/3$. Of the two ways to assign the parts, one has padded total at most $N$ since the two totals add to at most $2N$. Its two sums are at most $2N/3$, also after removing the padding. In this argument when $N$ is not divisible by three both integer sums are at most $\lfloor2N/3\rfloor$, so inflation to two integers each at least $\lceil N/3\rceil$ is possible.

If both columns have large entries in the same row $i$, assign that row to the smaller of its two entries and all remaining rows to the other column. For example if $m_{ij}\le m_{ik}$, the sums are at most $m_{ij}$ and $N-m_{ik}$. Inflate to $m_{ij},N-m_{ij}$. The smaller inflated value is $\max(\delta_{ij},\delta_{ik})$.

\paragraph{Integrating the slices.}
As long as there is a pair of the first kind, apply Lemma~\ref{p19:two} to that pair. Use the better coordinate for the integration in Theorem~\ref{p19:tensor}. The cost is at most $C D^3$. Continue recursively on the remaining columns. The choice of which coordinate to remove can depend on the function on the current slice. All estimates below are uniform over those choices.

If at least two columns remain and every pair is of the second kind, one row $i$ has the large entry in all of them. At each step take a column of largest remaining $\delta_{ij}$ and pair it with any other remaining column. Removing the better coordinate costs at most
\[
                    C D^3\, r/\max_{j\ {\rm remaining}}\delta_{ij}.
\]
After $h$ removals the largest remaining deficit is at least the $(h+1)$st largest original deficit in this group of columns. Thus the product of these factors, apart from the $C D^3$ factors, is at most the product of $r/\delta_{ij}$ over the group with one smallest deficit omitted. This is at most $\mathcal A$, even if the smallest deficit of the full row was removed earlier. Use the interval bound on the final coordinate. The sublevel measure at normalized threshold $t$ is at most $D(C D^3)^{d-1}\mathcal A t^{1/r}$, giving \eqref{p19:main}.

\paragraph{Sharpness.}
Choose a column $j$ of mass $N$. Take the divided difference of order $r$ of $\exp(\gi \xi x_j)$ in $\xi$, at distinct nodes of multiplicities $m_{ij}$ tending to zero, where $\gi=\sqrt{-1}$. It belongs to \eqref{p19:class} by Hermite interpolation. After multiplication by $r!/\gi^r$ it tends uniformly to $x_j^r$ by Taylor expansion. Test on $x_j\le\beta$ to see that $r$ is necessary and the base is at least one.

For the dependence on the array, take a row realizing $\mathcal A$, relabel its largest entry as column one, and write $a_j=m_{ij}-1=r-\delta_{ij}$, $\delta_j=\delta_{ij}$. Use just the monomial $\prod_j x_j^{a_j}$. If $a_1\le r/2$ then $\mathcal A\le2^{d-1}$ and we are done. Otherwise let $Y_j=-\log x_j$ be independent exponentials of mean one. Set $L=\sum_{j>1}r/\delta_j$ and $U=\sum_{j>1}(a_j/r)Y_j$. At threshold $\exp(-rL)$ the volume times $\exp(L)$ is at least
\[
 e^L\,\E\!\left[\exp\big(-(r/a_1)(L-U)\big)
       \one_{\{Y_j\le r/\delta_j,\ j>1\}}\right].
\]
Indeed on this event $U\le L$ and we integrated the tail of $Y_1$. Now $(r/a_1-1)L\le2(d-1)$, since $\delta_1$ is smallest. The last display is bounded below by
\[
 e^{-2(d-1)}\prod_{j>1}\int_0^{r/\delta_j}
                  e^{-\delta_j y/r}\dd y
 =e^{-2(d-1)}(1-e^{-1})^{d-1}\mathcal A .
\]
This proves the lower bound.
\end{proof}

\begin{research}\label{question-1}
For $m_{ij}=a+1$ and purely imaginary exponents, what is the optimal dependence of the base on dimension, uniformly in $q$ and $a$? The product example forces exponential growth in $d$ when $q=2$ and $a$ is large, since at threshold $e^{-a(d-1)}$ the volume is at least $e^{-(d-1)}(d-1)^{d-1}/(d-1)!$ by the gamma tail.
\end{research}
\par\endgroup

\begingroup
\piece{III}{Decoding on continuous and integer boxes}{20}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p20:proof:#1]{\ref*{p20:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p20:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\boxn}[1]{[\,#1\,]_0}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\err}{\mathcal E}
\newcommand{\epsb}{2^{-b}}
\newcommand{\ph}{\mathrm e}
\newcommand{\gi}{\mathrm i}

\section{A continuous signal and its samples}\label{p20:sec1}
Write $\ph(t)=\exp(2\pi\gi t)$ and put $Q=[0,1]^d$. Consider
\begin{equation}\label{p20:continuous}
 f(x)=\sum_{i=1}^{k} A_i(x)\exp(b_i\cdot x)\,\ph(\xi_i\cdot x),
 \qquad x\in Q,\qquad \|\xi_i\|_\infty\le F .
\end{equation}
The complex polynomials $A_i$ have degree at most $a$ in each variable and the real vectors $b_i$ satisfy $\|b_i\|_\infty\le B$. Coefficients can be arbitrarily large. For example the two waves $h^{-1}(\ph((u+h)x)-\ph(ux))$ approach $2\pi\gi x\ph(ux)$ as $h\to0$. Recovering their separate amplitudes is ill-conditioned even when the sum is known to high accuracy.

On $s$ sites the data $y$ include a set $E$ of declared erasures. Write
\begin{equation}\label{p20:trim}
 \err_{\eta}(f;y)=\min_{2|T|+|E|\le\eta s}
                 \ \max_{j\notin E\cup T}|f(x_j)-y_j|.
\end{equation}
An empty minimum is infinite. Two competing explanations may discard different sets $T$. Their union with $E$ has size at most $\eta s$.

\begin{maintheorem}\label{p20:cube}
Fix $d,k,a,B$ and $0\le\eta<1$. For $F\ge1$ one can choose $O(\log(2+F))$ distinct rational sites in $Q$ deterministically. Given the record and $b\ge1$, a deterministic decoder returns a representation with
\[
       \|\widehat f-f\|_{\infty,Q}
          \le C\big(\err_\eta(f;y)+\epsb\big)
          \quad\text{for every } f\text{ in }\eqref{p20:continuous}.
\]
Construction, decoding and subsequent evaluation at a rational point to error $\epsb$ take polynomial bit time in $\log(2+F)$, $b$ and the input lengths. The order in $F$ and the limiting boundary $\eta=1$ are sharp.
\end{maintheorem}

\noindent Throughout, numerical inputs are rational, with an integer upper bound on bandwidth rounded up if necessary. The constants and polynomial exponents may depend on the fixed parameters. A rational larger margin parameter below the boundary suffices. We use a rational upper bound for $B$.

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p20:front-results}
\centering\small
\caption{Table of results. The numbers lead to the proofs.}\label{p20:tab:results}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.112\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Continuous cube & Logarithmic sampling and polynomial time in the bit model up to $2\tau+\sigma<1$. & \pfat{cube}\\
Continuous signals & Optimal power of the surviving fraction for polynomial amplitudes in every dimension. & \pfat{sharp}, \pfat{progression}\\
Integer box, allowed set $\Omega$ & Same complexity up to the periodic support boundary, equal to $1/(2k)$ on the full torus. & \pfat{box}, \pfat{period}\\
A positive fraction of a short grid & A small sum forces each slowly varying amplitude to be small unless frequencies differ by nearly rational vectors. & \pfat{positive}, \pfat{ode}\\
Moving frequencies & Every large group gives a bounded list of residues on a positive fraction of the grids. & \pfat{lift}, \pfat{lists}\\
Grid selection & Polynomial work per grid and logarithmic total size. & \pfat{thin}, \pfat{prime}\\
Unbounded coefficients & Bounded derivatives permit polynomial precision through collisions. & \pfat{jets}\\
\bottomrule
\end{tabularx}
\end{table}

For unknown corruption fraction $\tau$ and declared erasure fraction $\sigma$ we can take $\eta\ge2\tau+\sigma$. If the other readings have errors of absolute value at most $\eps$, the bound is $C(\eps+\epsb)$. With strict slack one can also use any mean power of the remaining errors. Indeed if $s^{-1}\sum_{\rm remaining}|e_j|^p\le u^p$ for $p>0$, discarding at most $\alpha s$ additional readings gives the bound with $\eps=u\alpha^{-1/p}$ whenever $2\tau+\sigma+2\alpha\le\eta$. One representation answers all point queries, including ones chosen after the data arrive.

\paragraph{Related problems.}
Chen, Kane, Price and Song \cite{b17-ckps} give randomized gap-free interpolation with polynomial dependence on sparsity in an $L^2$ model. Li, Song and Xie \cite{b17-lsx} give a deterministic algorithm with a frequency gap. Chen and De \cite[Section 8]{b20-cd} study adversarial outliers for periodic signals with granular coefficients. Here amplification may depend strongly on $k$. Even $f(t)=(1-\ph(t))^{k-1}$ loses a factor exponential in $k$ if one sees only a fixed short arc about zero. The sparse observation problem in \cite[Section 49]{b20-iv} motivated the use of quadratic arrays for sparse sampling. We change the sites to make both the exponents in each local fit and the number of fits polynomial in the length of the aperture written in binary.

\section{The threshold on the integer box}\label{p20:sec2}
Write $\boxn{N}=\{0,\ldots,N-1\}$, $\T=\R/\Z$, and use maximum distance on powers of $\T$. For a nonempty compact $\Omega\subset\T^d$ consider
\begin{equation}\label{p20:discrete}
 f[n]=\sum_{i=1}^{k} A_i(n/N)\exp(b_i\cdot n/N)\ph(\theta_i\cdot n),
 \quad n\in\boxn{N}^{\,d},\quad \theta_i\in\Omega .
\end{equation}
The bounds on $A_i,b_i$ are as before. For $l\ge1$ let $\delta_l(\Omega)$ be the infimum of
\begin{equation}\label{p20:density}
 \frac{1}{m^d}\#\left\{u\in(\Z/m)^d:
           \sum_{h\in S}c_h\ph(h\cdot u/m)\ne0\right\}
\end{equation}
over $m\ge1$, $S\subseteq(\Z/m)^d$ of size at most $l$, $c\ne0$, and translates $\theta+S/m\subseteq\Omega$. Here $\Z/m$ denotes $\Z/m\Z$. Only rational \emph{differences} matter.

\begin{maintheorem}\label{p20:box}
Put $\delta=\delta_{2k}(\Omega)$. For fixed $0\le\eta<\delta$ and all sufficiently large $N$, there is a deterministic design of $O(\log N)$ distinct sites for \eqref{p20:discrete} with
\[
 \max_{n\in\boxn{N}^{\,d}}|\widehat f[n]-f[n]|
                  \le C\big(\err_\eta(f;y)+\epsb\big)
\]
simultaneously for all $f$. For fixed closed semialgebraic $\Omega$ on the unit complex circles, defined over the real algebraic numbers, the bit bounds of Theorem~\ref{p20:cube} hold with $N$ in place of $F$. For general compact $\Omega$ they hold given the fixed constants and a test for proximity to $\Omega$ at scale $1/N$ as specified in Section~\ref{p20:sec:fit}.

If $2\tau+\sigma>\delta$, on every sequence of designs of growing size two signals can give identical data for all sufficiently large $N$, even with zero noise on the honest sites. Their distance can be arbitrarily large.
\end{maintheorem}

\begin{proposition}\label{p20:period}
One has $\delta_l\ge1/l$, with equality on $\T^d$. If $\Omega$ lies in a product of arcs of lengths $\beta_j<1$, then $\delta_l\ge1-\sum_j\beta_j$. If no two distinct elements have rational difference, $\delta_l=1$.
\end{proposition}
\begin{proof}\proofmark{period}
The squared maximum of the sum in \eqref{p20:density} is at most $l$ times its mean square by Cauchy--Schwarz and orthogonality. Summing all $l$ characters of the first coordinate modulo $l$ gives equality. In the box, translate the exponents coordinatewise so they run from zero to at most $\lfloor m\beta_j\rfloor$. The polynomial zero bound on a product of $m$-point sets gives the claim by induction on the variables, counting first where the leading coefficient vanishes. The last assertion follows from $|S|=1$.
\end{proof}

\paragraph{Proof of the obstruction in Theorem~\ref{p20:box}.}
Choose a pattern of density strictly below $2\tau+\sigma$. Shift its argument uniformly modulo $m$. Some shift has at most that density on the design. Modulate by the translating character and split the terms into a difference of two $k$-term lists. Erase up to $\lfloor\sigma s\rfloor$ disagreements and divide the rest between the two corruption budgets. Strict slack absorbs the rounding, and the full box contains every residue. A scalar multiple makes the discrepancy arbitrarily large.

\section{Two steps on each of many grids}\label{p20:sec3}\label{p20:sec:grid}
Let $P=C_0\lceil\log_2 N\rceil$ for a sufficiently large fixed integer $C_0$. Use the $J\asymp P/\log P$ primes $P\le p\le2P$. Write
\[
        N=pq_p+s_p,\qquad 0\le s_p<p .
\]
For each prime take the sites
\begin{equation}\label{p20:grid}
        n=t_p+r+q_p j,\qquad r,j\in\boxn{P}^{\,d}.
\end{equation}
The first step measures $\theta$, while the long step measures $q_p\theta$ modulo one. Together these determine $N\theta$ modulo $p$ to bounded error when both phases are known to order $1/P$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=west,navy] at (-.2,4.48) {$N=101,\quad p=7,\quad q_p=14,\quad s_p=3$};
\foreach \j in {0,...,6}{
 \foreach \r in {0,...,6}{
  \fill[navy!48] (1.95*\j+.13*\r,3.83) circle(1.33pt);}
 \node[below,navy] at (1.95*\j,3.7) {\scriptsize \the\numexpr14*\j\relax};}
\draw[<->,rust,thick] (0,4.04)--(.78,4.04)node[midway,above=-2pt]{$\scriptstyle r$};
\draw[<->,sea,thick] (1.95,4.04)--(3.90,4.04) node[midway,above=-2pt]{$\scriptstyle q_p$};
\draw[navy!28](-.12,3.05)--(12.8,3.05);
\node[anchor=west,navy] at (-.2,2.62) {$\theta_h=h/101$. The contributions add to the same residue at $p=7$.};
\foreach \row/\val/\col/\labelx in {1.76/11/sea/11,.76/18/rust/18}{
 \draw[navy!25] (0,\row)--(6.16,\row);
 \foreach \x in {0,...,7}{\draw[navy!45](.88*\x,\row-.065)--(.88*\x,\row+.065);}
 \pgfmathsetmacro{\aaX}{.88*(14*\val-101*floor(14*\val/101))*7/101}
 \pgfmathsetmacro{\bbX}{.88*3*\val/101}
 \draw[->,\col,very thick] (0,\row)--(\aaX,\row);
 \draw[->,\col,thick] (\aaX,\row)--(\aaX+\bbX,\row);
 \fill[\col] (\aaX+\bbX,\row) circle (2pt);
 \node[anchor=west,\col] at (6.52,\row) {$7\{14\theta_{\labelx}\}+3\theta_{\labelx}=4$};
 \node[below,\col]at(\aaX*.5,\row-.04){\scriptsize long step};
 \node[below,\col]at(3.66,\row-.04){\scriptsize short step};}
\draw[navy,densely dashed] (3.52,.51)--(3.52,2.05);
\draw[navy!25] (10.2,.4)--(10.2,2.14);
\node[anchor=west,navy]at(10.32,2.04){$p=11$};
\node[anchor=west,sea]at(10.32,1.49){$11\bmod 11=0$};
\node[anchor=west,rust]at(10.32,.83){$18\bmod 11=7$};
\end{tikzpicture}
\caption{A single grid before thinning, with $t_p=0$ and $P=7$. For $\theta_h=h/101$ the long step contributes $7\{14\theta_h\}$ and the short step adds $3\theta_h$. Both waves give residue 4. Their difference 7 can hide this way at only one prime. Braces denote fractional part.}
\end{figure}

Since $q_p\gg P^5$, the grid has distinct sites and leaves room for translations. To keep all grids disjoint it suffices to translate in the first coordinate. Earlier grids forbid at most $JP^4$ integers by comparing first coordinates. Take the first permitted integer in $[0,JP^4]$. Here and below implicit size requirements hold for sufficiently large $N$.

Choose rationals
\begin{equation}\label{p20:slack}
       \eta<\eta_1<\eta_2<\delta,\qquad
       0<\rho<1,\qquad \eta_2/(1-\rho)<\delta .
\end{equation}
Each grid will keep the same $m_0=O(\log P)$ pairs $(r,j)$. To specify them we allow a local model on $D=2d$ coordinates $u=(r,j)$,
\begin{equation}\label{p20:local}
     G(u)=\sum_{i=1}^{l} B_i(u/P)\prod_{\nu=1}^{D} z_{i\nu}^{u_\nu},
        \qquad l\le 2k .
\end{equation}
Here $B_i$ has degree at most $a$ in each variable. Allow independent complex $z_{i\nu}$ with
$(1+c/P)^{-1}\le |z_{i\nu}|\le1+c/P$
for a fixed rational $c$ large enough in terms of $B$. Indeed the moduli coming from \eqref{p20:grid} are $\exp(b_{i\nu}/N)$ and $\exp(q_p b_{i\nu}/N)$, using the corresponding original coordinate. Translation changes the coefficients.

\begin{lemma}\label{p20:thin}
One can choose the pairs deterministically in time polynomial in $P$ so that every set $\{|G|>v\}$ in \eqref{p20:local} has its fraction changed by at most $\eta_2-\eta_1$, simultaneously for all $v\ge0$.
\end{lemma}
\begin{proof}\proofmark{thin}
The $P^D$ comparisons after squaring are real polynomial sign tests of degree $O(P)$ in a fixed number of variables. Thus there are $P^{O(1)}$ ranges by sign bounds \cite{b20-sign}. List them by adjoining one polynomial at a time and testing the feasibility of each extended sign prefix \cite{b20-real}. Uniform draws without replacement miss the tolerance on any given range with probability at most $2\exp(-2m_0(\eta_2-\eta_1)^2)$ \cite{b20-hoeff}. Choose $m_0$ so the sum is below one. Minimize the conditional expected count of missed ranges at each draw, using the hypergeometric distribution of each remaining count. The comparisons are rational of polynomial bit length.
\end{proof}

We have used $Jm_0=O(P)$ sites. After any deletion of at most an $\eta$ fraction, at least $1-\eta/\eta_1$ of the grids have lost at most an $\eta_1$ fraction. The next two sections show what a fit on one of these grids tells us about the full signal.

\section{Small values on a positive fraction of a grid}\label{p20:sec4}
The difficulty is that the local fit has independent phases for the two steps. It can contain terms of arbitrary size that cancel on every surviving residue. We first separate terms whose phases differ by nearly rational vectors. Within each such group a finite Fourier matrix will test the cancellations.

Call $U$ on $[0,1]^D$ an amplitude of order $t$ and bound $W$ if, in each coordinate, it solves a monic homogeneous constant-coefficient differential equation of order at most $t$ with roots of modulus at most $W$. The equation in a coordinate is fixed on all its parallel lines. Polynomial times exponential sums with bounded exponents have this property. For example $l$ terms of coordinate degrees $a$ have order at most $l(a+1)$ by multiplying the $l$ operators $(\partial_\nu-\lambda_{i\nu})^{a+1}$.

\begin{lemma}\label{p20:ode}
For these amplitudes, every fixed mixed derivative is bounded by a computable multiple of $\|U\|_\infty$. For $\beta>0$ and any measurable subset $S$ of volume at least $\beta$,
\[
          \|U\|_\infty\le C(D,t,W,\beta)\sup_S|U|
\]
with computable constant.
\end{lemma}
\begin{proof}\proofmark{ode}
Pad the equation to order $t$ with zero roots. Its companion matrix on the derivative vector has maximum row sum at most $A=(1+W)^t+1$. In one variable, at any point take $t$ values spaced by $h$ toward the longer side. Taylor's formula through order $t-1$ has coefficient matrix $((\pm i)^j/j!)_{0\le i,j<t}$ on the jet with entries scaled by $h^j$. Write $K$ for the maximum inverse norm for the two signs. The remainder is bounded by $e^A A^t(th)^t/t!$ times the initial unscaled jet norm by the matrix exponential. Choose $th<1/2$ and $h$ small enough that $Kh^{1-t}$ times the remainder coefficient is below $1/2$. Thus every derivative of order $r$ is bounded by $2Kh^{1-t}A^r$ times the supremum. Apply one coordinate at a time for mixed derivatives.

Choose $r\ge2$ with $2Kh^{1-t}A^r/r!<1/2$. Interpolate at $r$ points of $S$ separated by $\beta/(2r)$, available by successive exclusions in dimension one. The remainder costs at most half the supremum, using the real interpolation bound on a rotated real part. The sum of the absolute interpolation weights is at most $r(2r/\beta)^{r-1}$. In higher dimensions a set of base points of measure at least $\beta/2$ has fibres of length at least $\beta/2$. Bound the whole of these fibres and apply induction to each transverse slice.
\end{proof}

In the next lemma the phases are in cycles per grid step. For a vector $z$, write $\|z\|_{\T}$ for maximum distance of its entries to integers.

\begin{lemma}\label{p20:positive}
Fix $D,t,W,s,m$ and $\rho>0$. There are computable constants $A,C$ such that the following holds for $P\ge A$. Suppose $\alpha_1,\ldots,\alpha_s\in\T^D$ satisfy
\begin{equation}\label{p20:nonres}
       P\|h(\alpha_i-\alpha_j)\|_{\T}>A
       \quad(i\ne j,\ 1\le h\le A,\ h\in\Z).
\end{equation}
On one residue class $u\equiv u_0\bmod m$ in $\boxn P^D$, suppose
\[
        \left|\sum_i\ph(\alpha_i\cdot u)U_i(u/P)\right|\le v
\]
on at least a $\rho$ fraction of that class. If the $U_i$ have order $t$ and bound $W$, then $\max_i\|U_i\|_\infty\le Cv$.
\end{lemma}
\begin{proof}\proofmark{positive}
Normalize the largest supremum to one and call its index 1. Let $L$ bound the Lipschitz constants in maximum distance by Lemma~\ref{p20:ode}. For $s=1$ partition the cube into nearest grid cells of the residue class. Each has volume at least $(m/(2P))^D$ for $P$ large, and the selected cells have volume at least $\rho/4^D$. On their union $|U_1|\le v+2Lm/P$. Lemma~\ref{p20:ode} gives the assertion after absorption.

For $s>1$ we subtract a nearby translate to remove the last phase. We need many good pairs and a shift that retains the first phase. Let $S$ denote the good points and $R$ the whole residue class. Choose $z,z'$ independently uniformly in $\boxn H^D$, where $H=\lfloor\lambda P/m\rfloor$ for a fixed small $\lambda<1/4$. With $w=m(z-z')$, Cauchy--Schwarz gives
\[
 \E|S\cap(S-w)|=\sum_x\Pr\{x+mz\in S\}^2
        \ge |S|^2/(3^D|R|)\ge c_1|R|,\qquad c_1=\rho^2/3^D.
\]
The enlarged residue box has at most $3^D|R|$ points. Thus overlap of at least $c_1|R|/2$ occurs with probability at least $c_1/2$.

Set $\alpha=\alpha_1-\alpha_s$. For an integer $K$ large in terms of $c_1$, consider
\[
     \E\left|K^{-1}\sum_{h=0}^{K-1}\ph(h\alpha\cdot w)\right|^2.
\]
The diagonal is $1/K$. Each off-diagonal expectation is a squared geometric average over $z$, at most $(2H\|hm\alpha\|_{\T})^{-2}$ for some $1\le h<K$. By \eqref{p20:nonres} this is at most $(m/(\lambda A))^2$ for large $P$ and $A\ge Km$. Choose $K$ first and then $A$ large enough that the total is below $c_1/8$. If $|1-\ph(\alpha\cdot w)|<1/(2K)$ the squared average inside the expectation exceeds $1/4$. Hence some shift with the stated overlap satisfies $|1-\ph(\alpha\cdot w)|\ge1/(2K)$.

At the common points subtract $\ph(\alpha_s\cdot w)$ times the original sum from its translate. Replacing translated amplitudes by the original ones costs at most $sL\lambda$. The remaining $s-1$ amplitudes are
\[
       \big(\ph(\alpha_i\cdot w)-\ph(\alpha_s\cdot w)\big)U_i .
\]
Induction with density $c_1/2$ gives $1/(2K)\le C'(2v+sL\lambda)$. Here $C'$ and the induction threshold are independent of $\lambda$. Choose $\lambda$ to absorb the last term and then enlarge $A$ as above and to cover the induction threshold. This proves the claim.
\end{proof}

\subsection*{Grouping nearly rational differences}
For phases $\alpha_i$ in \eqref{p20:local}, obtained by dividing the arguments of $z_{i\nu}$ by $2\pi$, the remaining drift in $u/P$ has modulus at most $c$ in each exponent coordinate. We give a uniform way to apply Lemma~\ref{p20:positive}. For an integer $R\ge1$ join $i,j$ when
\[
      P\|h(\alpha_i-\alpha_j)\|_{\T}\le R
                  \quad\text{for some }1\le h\le R .
\]
For the connected components choose one representative $\alpha_g$ each. With $m=\operatorname{lcm}(1,\ldots,R)$, addition along a path gives
\begin{equation}\label{p20:class}
    \alpha_i=\alpha_g+H_i/m+v_i/P\pmod1,\qquad
      H_i\in(\Z/m)^D,\quad \|v_i\|_\infty\le 2kR .
\end{equation}
On $u\equiv u_0\bmod m$ the amplitude of group $g$ is therefore
\begin{equation}\label{p20:ampl}
        \sum_{i\in g}\ph(H_i\cdot u_0/m) V_i(x),\quad
 V_i(x)=B_i(x)\exp\big((P\log|z_i|+2\pi\gi v_i)\cdot x\big),
 \qquad x=u/P .
\end{equation}
These amplitudes have order at most $2k(a+1)$ and root bound $c+4\pi kR$.

Start at $R=1$ and take the next scale larger than $R$ and every threshold in Lemma~\ref{p20:positive} for these bounds, $m,\rho$ and at most $2k$ groups. Repeat for $2k$ transitions. Some transition leaves the component partition unchanged. At its smaller scale the distinct representatives satisfy \eqref{p20:nonres} by the larger scale. The largest scales, moduli and bounds here are constants independent of $N$ and of the data.

If $|G|\le v$ outside a fraction $\eta_2$ of the full grid, call a residue good when at least fraction $\rho$ there satisfies the bound. Since $m$ is bounded, all residue sizes are $(1+O(m/P))(P/m)^D$. The fraction of bad residues is at most
\begin{equation}\label{p20:good}
       (1+O(m/P))\eta_2/(1-\rho)<\delta .
\end{equation}
On every good residue Lemma~\ref{p20:positive} bounds \emph{each} amplitude \eqref{p20:ampl} in supremum by $Cv$. The same good residues work for every group. No common normalization across residues is needed.

\section{Recovering large groups of waves}\label{p20:sec5}\label{p20:sec:recover}
For a genuine frequency $\theta$ write $\alpha_p(\theta)=(\theta,q_p\theta)$. A local fit need not have this form. Call a term genuine in this section if it came by restricting the original box sum to the grid. The sign of a coefficient is immaterial.

\begin{lemma}\label{p20:prime}
Fix positive constants $M,L$ and a list of at most $2k$ genuine frequencies. Outside an arbitrarily small fixed fraction of the primes, simultaneously for all differences $\Delta$ on that list and integers $1\le h\le M$,
\begin{equation}\label{p20:unalias}
       P\|\alpha_p(h\Delta)\|_{\T}\le L
                  \ \Longrightarrow\ N\|h\Delta\|_{\T}\le4L .
\end{equation}
It suffices to choose $C_0$ large enough in terms of the fixed parameters.
\end{lemma}
\begin{proof}\proofmark{prime}
In one coordinate let $u$ be a signed representative of $h\Delta$ nearest zero. The premise gives $|u|\le L/P$ and $|q_pu-v|\le L/P$ for some integer $v$. Hence $|Nu-pv|\le(p+s_p)L/P\le4L$. If $|Nu|>4L$, this prime divides a nonzero integer among at most $8L+2$ integers in a fixed interval about $Nu$. Each such integer has at most $\log(2N)/\log P$ distinct prime divisors of size at least $P$. Sum over the fixed list, coordinates and multipliers and use $J\gg P/\log P$. The exceptional fraction is $O(1/C_0)$.
\end{proof}

All prime counts can use effective bounds, for instance \cite{b17-rs}. The exceptional set may depend on the original frequencies. The algorithm will use every prime.

\begin{lemma}\label{p20:lift}
There are fixed integers $M,L,H$ and a constant $C$ with the following property. Group the genuine frequencies by joining pairs at distance at most $H/N$ and taking components. For each component remove one representative phase and use shortest lifts relative to it, obtaining an amplitude $F_g(x)$ on $Q$ with $x=n/N$. On a prime satisfying \eqref{p20:unalias}, suppose a sum of genuine terms and local terms as in \eqref{p20:local}, at most $2k$ altogether, has modulus at most $v$ outside a fraction $\eta_1$ of the retained sites. Then for each component either
\[
        \|F_g\|_{\infty,Q}\le Cv ,
\]
or some genuine member $\theta$ of that component and some local term of phase $\alpha$ satisfy
\begin{equation}\label{p20:near}
          P\|h(\alpha_p(\theta)-\alpha)\|_{\T}\le L
                        \quad\text{for some }1\le h\le M .
\end{equation}
The conclusion holds also if every genuine frequency lies within $K_0/N$ of $\Omega$, for any fixed $K_0$, once $N$ is sufficiently large.
\end{lemma}
\begin{proof}\proofmark{lift}
Apply Lemma~\ref{p20:thin} and the grouping \eqref{p20:class}--\eqref{p20:good}. Choose $M$ to cover every $m$, and $L$ at least $4kRm$ for every scale used. Thus any two terms in one local group satisfy the proximity test with multiplier $m$. Choose $H\ge4L$.

Consider a global component missing \eqref{p20:near}. Each local group meeting it contains only genuine terms. Taking a genuine reference in such a group, write the labels relative to it as $H_i=(h_i,h_i')$ for the short and long steps. For $\Delta_i$ the difference from the reference, \eqref{p20:unalias} and \eqref{p20:class} give
\[
   \Delta_i=h_i/m+O(1/N)\pmod1,\qquad
   h'_i=q_p h_i\pmod m .
\]
Indeed the first label picks the unique nearest $m$-division point for large $P$. Multiplication of its $O(1/N)$ error by $q_p$ costs only $O(1/P)$, so the second label is forced. Terms with the same first label differ by $O(1/N)$, and the pairwise bound \eqref{p20:unalias} gives distance at most $4L/N$ since the nearest rational difference is zero. Thus all terms of any one label belong to a single global component.

The distinct first labels admit a common translate in $\Omega$ after division by $m$. Otherwise the minimum over translations of the maximum distance to $\Omega$ would be positive by compactness, contradicting the $O(1/N)$ approximation. This is uniform since only finitely many patterns occur. For semialgebraic $\Omega$ the positive gaps can be bounded from below by real quantifier elimination using chordal distance and algebraic roots of unity.

Write $W_h(x)=\sum_{i:h_i=h}V_i(x)$ within this local group. At every $x$ we know
\[
       \left|\sum_h \ph\big(h\cdot(r_0+q_p j_0)/m\big) W_h(x)\right|
            \le Cv
       \quad\text{on the good residues }(r_0,j_0).
\]
The displayed matrix has full column rank. Every nonzero combination is nonzero on at least fraction $\delta$ of the rows before removal, because $r_0+q_p j_0$ is uniform modulo $m$. By \eqref{p20:good} fewer rows were removed. There are finitely many matrices, so each $\|W_h\|_\infty$ is bounded by a fixed multiple of $v$. This step explains why the allowed frequencies constrain only the genuine terms.

At every point of the full grid the corresponding subsum has modulus $|W_h(u/P)|$, since all terms of that label share the same phase factors outside $V_i$. Summing over these parts bounds the component by $C'v$ on the grid. For $r=0$, the points $(t_p+q_p j)/N$ form an $O(1/P)$-net of $[0,1/3]^d$ in the sense that every point of that cube is within $O(1/P)$ of a grid point in $Q$. After removal of the global representative the amplitude has order at most $2k(a+1)$ and root bound $B+4\pi kH$. Lemma~\ref{p20:ode} gives
\[
        \|F_g\|_\infty\le C''\big(C'v+O(1/P)\|F_g\|_\infty\big).
\]
Absorb the last term. All choices preceding the application of Lemma~\ref{p20:prime} are independent of $C_0$.
\end{proof}

\paragraph{Uniform stability on the chosen sites.}
Take $C_0$ so the exceptional fraction in Lemma~\ref{p20:prime} is less than $(1-\eta/\eta_1)/2$. For a sum of at most $2k$ genuine terms bounded by $v$ off at most fraction $\eta$ of all selected sites, at least one prime satisfies both \eqref{p20:unalias} and the local deletion budget. With no additional local terms, Lemma~\ref{p20:lift} bounds every global component, hence the entire box, by a constant times $v$. This applies to any difference of two candidates, including ones within $K_0/N$ of the allowed set. The argument is uniform over the candidates although the prime used in the proof can change.

\section{The decoder and its bit complexity}\label{p20:sec6}\label{p20:sec:fit}
Write $Y=1+\max_{j\notin E}(|\Re y_j|+|\Im y_j|)$, with empty maximum zero. If $|E|>\eta s$ return zero. On each thinned grid with $e_p$ flagged erasures and $e_p\le\eta_1m_0$, fit \eqref{p20:local} with at most $k$ terms by minimizing the largest residual after dropping
\[
            \left\lfloor(\eta_1 m_0-e_p)/2\right\rfloor
\]
additional sites. We need only a feasible radius within $\epsb$ of the infimum. Test radii by bisection in $[0,Y]$, keeping a feasible upper endpoint. Use the zero fit for grids with too many erasures. All tests have a fixed number of real variables and polynomial degrees $O(P)$, as in Lemma~\ref{p20:thin}. Sign enumeration counts the residuals, and a sample point in a feasible sign condition gives a real algebraic fit \cite{b20-real}. No boundedness of the coefficients is needed.

\begin{lemma}\label{p20:lists}
In polynomial bit time one obtains a list of vectors in $\boxn N^d$ of bounded size with the following property for every candidate \eqref{p20:discrete} with $v=\err_\eta(f;y)<\infty$. Every global component of the candidate either has amplitude at most $C(v+\epsb)$ or contains a frequency $\theta$ with $\lfloor N\theta\rfloor$ on the list, using representatives in $[0,1)^d$.
\end{lemma}
\begin{proof}\proofmark{lists}
Fix the candidate and a minimizing discarded set. On at least $1-\eta/\eta_1$ of the primes the weighted count of discards and erasures meets the local budget. On these grids the fitted radius is at most $v+\epsb$. The difference between candidate and fit is bounded by $2v+\epsb$ outside a fraction $\eta_1$ of the retained sites. At least a fraction $\kappa=(1-\eta/\eta_1)/2$ of all primes satisfy this and \eqref{p20:unalias}. For each large component Lemma~\ref{p20:lift} gives \eqref{p20:near} on every such prime.

For each local phase, include all shifts by rational vectors with common denominator at most $M$. Some shifted phase is within $L/P$ of $(\theta,q_p\theta)$. Approximate both coordinates of each pair of phases in cycles to error $1/P$ on the circle. This is a polynomial computation, for instance by comparing normalized algebraic roots with a rational approximation to a uniform circular mesh of spacing less than $1/(10P)$. For one original coordinate let the approximations be $u,w$ in $[0,1)$. Form
\begin{equation}\label{p20:read}
                     p w+s_p (u+e),\qquad e\in\{-1,0,1\}.
\end{equation}
For one choice this differs from $N\theta$ in that coordinate by at most $4(L+1)$ modulo $p$. An integer shift in $w$ costs a multiple of $p$. The three lifts of $u$ handle the endpoint of the circle. Include every integer within $4(L+1)+2$ of \eqref{p20:read}, reduced modulo $p$. The list size per prime per coordinate is bounded by a constant $D_0$ independent of $C_0,N$.

At least one member of the component works on $\kappa J/k$ primes. Pad the sorted lists to $D_0$ slots. In each coordinate some fixed slot agrees with the required integer on at least $\kappa J/(kD_0)$ primes. Use the Chinese remainder code list decoder of Goldreich, Ron and Sudan \cite[Proposition 10]{b20-grs} on each slot. To see the parameter choice, let $U$ be the product of all primes and $V$ the product of the shortest initial segment of the increasing list with product at least $N$. Thus $V\le 2PN$. For fixed list parameter $\ell$ that proposition includes all messages in $[0,V)$ whose product of agreeing moduli exceeds
\[
                  C_\ell U^{1/(\ell+1)}V^{(\ell+1)/2}
\]
in a list of size at most $\ell$ in polynomial time. Put $\omega=\kappa/(kD_0)$. The agreeing product is at least $P^{\omega J}$. Choose $\ell$ so $2/(\ell+1)<\omega/3$ and then $C_0$ large enough that $(\ell+1)\log(2PN)/2<\omega J\log P/3$. This suffices for large $N$. Retain messages below $N$ and take Cartesian products over the fixed $d$ coordinates. No coupling between the chosen slots is necessary.
\end{proof}

\subsection*{Fitting near the recovered integers}
For each list vector $h$ retain it if its center $h/N$ is near $\Omega$. The test must accept every center at distance at most $1/N$ and reject every center at distance greater than $4/N$. For semialgebraic $\Omega$ approximate each coordinate $\ph(h_j/N)$ to error $1/(10N)$ and test whether the maximum chordal distance to some point of $\Omega$ is at most $8/N$. This works because $4|s|\le|\ph(s)-1|\le2\pi|s|$ for $|s|\le1/2$. For general compact sets we count a proximity oracle call separately.

Enumerate selections of at most $k$ terms grouped at the retained centers. At center $h$ allow
\begin{equation}\label{p20:fit}
 \ph(h\cdot n/N)\,W(n/N),\qquad
 W(x)=\sum_{i=1}^{r}D_i(x)\exp(\lambda_i\cdot x),
 \qquad \|\Re\lambda_i\|_\infty\le B,\quad
        \|\Im\lambda_i\|_\infty\le K ,
\end{equation}
where $D_i$ has the original degree bounds and $K$ is an integer greater than $2\pi(2kH+2)$. A whole large component fits at its recovered center, using signed offsets modulo $N$. Conversely all such frequencies lie within $K_0/N$ of $\Omega$ for a fixed $K_0$. Include the zero signal.

\begin{lemma}\label{p20:jets}
There is a fixed $C_1$ such that imposing
\begin{equation}\label{p20:jet}
        |\partial^\nu W(0)|\le C_1Y,\qquad
             0\le\nu_j<r(a+1)\quad(1\le j\le d)
\end{equation}
on each group still allows trimmed residual at most $C(v+\epsb)$ for every comparator of residual $v$. On this parameter set values at the design sites have uniform polynomial approximations in the parameters with error at most $\epsb$ and degrees and construction time polynomial in $\log N,b$ and the data lengths.
\end{lemma}
\begin{proof}\proofmark{jets}
If $v\ge Y$, zero suffices. Otherwise the comparator has modulus at most $2Y$ on the common honest sites. Apply uniform stability to the comparator alone to bound each component by $CY$. Moving the representative to the recovered center changes its amplitude only by a modulation of bounded frequency. Lemma~\ref{p20:ode} now gives \eqref{p20:jet}. Dropping the small components costs $O(v+\epsb)$ on the entire box by Lemma~\ref{p20:lists}.

Keep the coefficients of $D_i$ as unrestricted existential variables. Introduce the mixed derivatives in \eqref{p20:jet} as additional variables with their polynomial defining equalities from \eqref{p20:fit}. This enforces a common list of exponent vectors in every coordinate. For $t=r(a+1)$ let $M_j$ be the companion matrix of $\prod_i(X-\lambda_{ij})^{a+1}$ acting on the $j$th tensor index of the initial derivative array. Then
\[
     W(x)=\left[\left(\prod_{j=1}^d \exp(x_j M_j)\right)
                         (\partial^\nu W(0))_\nu\right]_{\boldsymbol 0}.
\]
This follows by solving each scalar differential equation successively. Repeated roots are allowed. The matrices have bounded norm independently of the coefficients. Truncating the exponentials at degree $O(1+b+\log Y)$ gives the required accuracy with room for the bounded number of products and groups, since the error at matrix norm $A$ after degree $j$ is at most $e^A A^{j+1}/(j+1)!$. Approximate the carrier separately by reducing $h\cdot n$ modulo $N$ and evaluating a bounded-angle exponential to the same working precision. The resulting polynomials in the exponents and derivative variables have rational coefficients of polynomial bit length. The error is controlled by \eqref{p20:jet} even if the original coefficients are far larger.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p20:box}, recovery]\proofmark{box}
Fit the polynomial approximations of Lemma~\ref{p20:jets} with the global budget \eqref{p20:trim}, within $\epsb$ of their infimal radius. Use sign enumeration and bisection as for the local fits, with the additional constraints \eqref{p20:fit}--\eqref{p20:jet}. The number of variables is fixed for each choice. The algebraic sample point describes a sum \eqref{p20:fit} whose true trimmed residual is at most $C(v+\epsb)$ for every comparator. On all but fraction $\eta$ of the design the difference from that comparator is bounded by the same expression after increasing $C$. Uniform stability after Lemma~\ref{p20:lift} proves the bound. Evaluation at any later index uses the same bounded matrices and algebraic parameters to the desired accuracy.

The design takes polynomial time in $P$ and the bisections take $O(1+b+\log Y)$ iterations. Fixed-dimensional real algebraic computations have polynomial bit complexity in the numbers of tests, degrees and coefficient lengths \cite{b20-real}. All exponents in the local sign tests are $O(P)$, and those in the final tests have the polynomial bound of Lemma~\ref{p20:jets}. For fixed semialgebraic $\Omega$ and a promised strict inequality one can also find suitable slack constants without an oracle for $\delta$. Enumerate rational choices in \eqref{p20:slack} in parallel. For each, compute the finitely many moduli in the grouping argument and check that every realizable pattern on these moduli has support fraction above $\eta_2/(1-\rho)$. This is a finite rank test over roots of unity after testing translate feasibility. Those are the only support tests in the proof. Some choice succeeds by strictness. All sufficiently large size requirements have effective bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p20:cube}]\proofmark{cube}
Choose rational $0<\beta<1/2$ with $1-d\beta>\eta$. Use $\Omega=[-\beta/2,\beta/2]^d$ modulo one, a product of algebraic circular arcs. Take $N\ge2F/\beta$ above the fixed threshold, with $N=O(1+F)$. Sampling at $n/N$ implements \eqref{p20:discrete}. Choose the signed representative nearest zero for each retained center, with the same offsets in \eqref{p20:fit}. All original and fitted frequencies divided by $N$ lie strictly inside $(-1/2,1/2)^d$, with a fixed margin. Consequently the short lifts in every component of their difference agree with ordinary differences. Lemma~\ref{p20:lift} bounds each demodulated amplitude on the entire cube, which gives the continuous estimate. Reduce the argument of the carrier modulo one by rational arithmetic for any later query.

For the lower bound, even the $\lfloor F\rfloor+1$ waves $\ph(jx_1)$ have pairwise supremum distance two. Partition the unit circle into $L$ equal arcs with $2\pi/L$ smaller than a fixed sufficiently small error tolerance. On $s$ predetermined sites, if $L^s<\lfloor F\rfloor+1$, two waves have the same arc record. Rational readings within the tolerance of both contradict the assertion for sufficiently large $b$. On the full discrete torus use instead the $N$ integer characters of one coordinate, whose pairwise maximum distance is at least $\sqrt{3}$ by their cyclic orders. Finally above $2\tau+\sigma=1$ two different constants can share data by erasing and splitting disagreements. At equality rounding of the integer budgets can matter.
\end{proof}

\section{Sharp dependence on the surviving fraction}\label{p20:sec7}\label{p20:sec:sharp}
Write $\gamma=1-\eta$. A loss in powers of $\gamma$ can arise twice in the preceding argument. A wave may be invisible to the local fits, so we discard it at a cost. Fitting the remaining waves to the original data would then amplify this cost again. We will fit one auxiliary sum per grid to avoid the second loss.

\begin{maintheorem}\label{p20:sharp}
For \eqref{p20:continuous} the deterministic bit and sampling bounds of Theorem~\ref{p20:cube} hold with
\begin{equation}\label{p20:power}
       C=C_{d,k,a,B}\,\gamma^{-r},\qquad r=2k(da+1)-1 .
\end{equation}
For $a>0$ in higher dimensions, \eqref{p20:logpower} improves the power to $2k(a+1)-1$. This exponent is optimal in every dimension even on arbitrary predetermined designs with at least $1/\gamma$ sites. Site counts and time bounds here may depend on the fixed margin.
\end{maintheorem}

We separate constants in the proof. The notation $\lesssim$ in this section allows dependence on $d,k,a,B$ alone. All scale and size requirements on $P,N,C_0$ may depend on $\gamma$. Use $\eta_1=1-3\gamma/4$ and $\eta_2=1-\gamma/2$. In the local fits impose total polynomial degree at most $da$ as well as coordinate degrees at most $a$. The restriction of a true summand satisfies both conditions. We can take $N/F$ as large a constant as needed.

\begin{lemma}\label{p20:progression}
If \eqref{p20:local} with these degrees is bounded by $v$ on a fraction at least $\gamma/2$ of a full grid, there is a residue box $u=u_0+m z$ in that grid, with $1\le m\le M(\gamma)$, on which the sum is everywhere bounded by $C_{d,k,a,B}\gamma^{-r}v$. Here $z$ ranges over a product of full integer intervals. Each side has length $P/m+O(1)$.
\end{lemma}
\begin{proof}\proofmark{progression}
Choose $\zeta>0$ small in terms of $\gamma$ and the orders. By simultaneous Dirichlet approximation there is an integer $1\le m\le\lceil1/\zeta\rceil^{2kD}$ with $\|m\alpha_i\|_\T\le\zeta$ for all phases. Indeed two of the first $1+\lceil1/\zeta\rceil^{2kD}$ multiples, starting at zero, lie in the same small cube. One residue box has the required fraction of small values. On it interpolate in $z$ with the signed small representatives of these phases. If its side counts are $L_\nu$, rescale by $x_\nu=z_\nu/L_\nu$ to the unit cube. The interpolant $U$ has real exponent coordinates bounded by $2c$, imaginary parts bounded by $2\pi\zeta L_\nu$ and polynomial amplitudes of total degree at most $da$.

We give the measure comparison because a single dense set of grid points need not have positive volume. On any coordinate line the real function $|U|^2-v^2$ solves a real constant-coefficient equation of bounded order depending on $k,a,d$ with roots of imaginary parts bounded by $4\pi\zeta L_\nu$. Unless identically zero, it has $O_{k,a,d}(1+\zeta L_\nu)$ zeros there. To see this, partition the unit interval into intervals of length less than $\pi/(1+4\pi\zeta L_\nu)$. On each, a first-order real factor costs one zero by Rolle's theorem. For a conjugate pair remove its real part by an exponential and use
\[
           y''+\omega^2 y=w^{-1}\big(w^2(y/w)'\big)'
\]
with $w$ a positive translated cosine of frequency $|\omega|$ on the interval. This costs at most two zeros. If a factor annihilates the function, use the elementary one- or two-dimensional solution space of that factor. This proves the count by induction.

Consequently the uniform grid fraction of the sublevel set on a line differs from its length by $O_{k,a,d}(\zeta+1/L_\nu)$, including constant lines. Replace one grid average at a time by integration. Taking $\zeta$ small enough and then $P$ sufficiently large leaves volume at least $\gamma/4$ in $\{|U|\le v\}$.

From a maximum point of $|U|$ some radial segment in the cube meets this set in at least fraction $\gamma/(8D)$ of its length. This follows by polar integration, since the relative radial weight of a subset is at most $D$ times its relative length. On that segment apply the Tur\'an--Nazarov inequality \cite[Theorem 1.1]{b19-fy} in its length-one normalization. The real parts of the rescaled exponents are bounded by $2Dc$. A polynomial of degree at most $da$ multiplying one exponential is a uniform limit of combinations of $da+1$ exponentials with nearby imaginary parts, by finite differences. Thus at most $2k(da+1)$ terms suffice, giving
\[
               \|U\|_\infty\le e^{2Dc}(C D/\gamma)^r v .
\]
The constant $C$ here is absolute. This yields the result on the residue box.
\end{proof}

\subsection*{What one residue box determines}
We record two consequences with constants independent of $\gamma$. Take $M=M(\gamma)$ from Lemma~\ref{p20:progression}. Require all genuine frequencies, including those used in a global fit, to have signed representatives within $1/(8M)$ of zero. This holds if $N$ is large and $N/F$ is sufficiently large. Use \eqref{p20:unalias} for all $m\le M$ with $L=M L_*$, where $L_*$ below depends only on the orders and $B$.

Suppose the sum of at most $2k$ genuine and local terms is bounded by $w$ on one whole residue box of step $m\le M$. Set $T=P/m$. Group the local phases $\alpha_i$ by edges
\[
           T\|m(\alpha_i-\alpha_j)\|_{\T}\le R .
\]
There is a choice of $R$ in a fixed finite sequence, independent of $\gamma$, for which every group subsum has modulus $\lesssim w$ throughout that residue box. Use representatives of $m\alpha_i$ relative to a group member and factor out its character in $z$. In the variables $x_\nu=z_\nu/L_\nu$ the remaining amplitudes have order at most $2k(a+1)$ and root bound $2c+8\pi kR$. Normalize their largest supremum to one. By Lemma~\ref{p20:ode} their Lipschitz constants are bounded by a number $D_R$, so the grid mean square of the largest is at least $b_R>0$ for $T$ sufficiently large. Indeed it exceeds $1/2$ in modulus on the intersection with a cube of fixed radius about a maximum.

Take a next scale $R'$ much larger than $R$. At a transition with unchanged partition, two different representative phases after multiplication by $m$ differ by more than $R'/T$ in some coordinate. Partial summation of the geometric series in this coordinate bounds the cross average by $O((1+D_R)/R')$, since $L_\nu\ge T/2$. Choose $R'$ to make the sum of all such errors below $b_R/2$. As before $2k$ transitions suffice. The total mean square is at least $b_R/2$ after normalization, proving the asserted bound. Choose $L_*$ at least $2k$ times every scale used.

For two genuine terms in the same group, \eqref{p20:unalias} can be used with threshold $m L_*$ in place of $L$ by imposing the lemma separately at each of the finitely many thresholds. Since there is no wrapping of $m\Delta$, we obtain
\begin{equation}\label{p20:fine}
        N\|\Delta\|_\infty\le4L_* .
\end{equation}
Use $H=4L_*$ for the global grouping here. If a global component meets no local fitted term in its residue groups, the preceding estimate bounds its values by $\lesssim w$ on the residue box. Fix the short-step residue at its first point. The remaining long-step samples still form an $O(m/P)$-net of $[0,1/3]^d$. The argument of Lemma~\ref{p20:lift} with this $H$ bounds the component on the whole continuous cube by $\lesssim w$. In particular this holds for every component when all terms are genuine. Otherwise a meeting with a fitted term gives \eqref{p20:near} with $h=m$ and $L=M L_*$. These facts give both the residue lists and the final comparison with constants independent of the step.

\begin{proof}[Proof of Theorem~\ref{p20:sharp}]\proofmark{sharp}
Write $u=\epsb$. Use the first local fits as in Lemma~\ref{p20:lists}. On each prime satisfying its two budget and separation requirements, the difference from a comparator of residual $v$ has modulus at most $2v+u$ on at least $\gamma/2$ of the full grid by Lemma~\ref{p20:thin}. Lemma~\ref{p20:progression} and \eqref{p20:fine} with the residue argument give a list covering every component larger than $A(v+u)$, where $A=C_2\gamma^{-r}$ with $C_2$ independent of $\gamma$. The slot count and $C_0$ may grow with $1/\gamma$. Applying the same reasoning to the comparator alone when $v<Y$ gives derivative bounds \eqref{p20:jet} with $C_1\lesssim A$.

Use the same global choices of centers and exponents as in \eqref{p20:fit}. Denote their polynomial value approximations by $g_{\rm app}$, of error at most $u$ everywhere on the grids. For a trial radius $t$ impose the following conditions with auxiliary local sums $G_p$ of at most $k$ terms each:
\begin{align*}
 &\err_\eta((G_p)_p;y)\le t\qquad\text{on the retained sites},\\
 &|G_p(r,j)-g_{\rm app}(t_p+r+q_p j)|\le k A(t+u)+u
                   \qquad\text{on every full grid.}
\end{align*}
In the first line use the single global budget \eqref{p20:trim}. When $v<Y$, take each $G_p$ to be the original comparator on that grid. The global choice retaining its listed components is feasible at $t=v$ because the discarded components together cost at most $kA(v+u)$. Zero everywhere works at $Y$.

For each prime and each possible number of local residual failures, eliminate just that grid's auxiliary variables, retaining the common global parameters. Sign enumeration handles the count before elimination. The resulting polynomial descriptions have polynomial size because each elimination uses a fixed number of variables, including the retained ones. Enumerate the sign conditions of the combined descriptions in the global variables and sum the smallest feasible counts. Thus the use of one auxiliary sum per grid preserves the polynomial bit bound. Bisection produces a fit at $t\le v+u$ for every comparator.

Compare the auxiliary sums with any such comparator on a prime satisfying the deletion and separation requirements, this time for the combined list of the comparator and the global fit. The union of discards and erasures costs at most fraction $\eta$ overall. Lemma~\ref{p20:thin} and Lemma~\ref{p20:progression} bound the difference of the auxiliary sum and the comparator on one whole residue box by $\lesssim\gamma^{-r}(v+u)$. The second fitting condition then bounds the difference of the \emph{global} fit and comparator there by the same order. Both are genuine box sums. The estimate following \eqref{p20:fine} now extends this bound to $Q$ with no additional power of $\gamma$.

For the lower bound take $\sigma=0$, $\tau=(1-\gamma)/2$, $s\ge1/\gamma$ and $\gamma\le1/6$. Partition the first coordinate into $\lfloor1/(3\gamma)\rfloor$ equal intervals. One has length at most $6\gamma$ and contains at least $s-2\lfloor\tau s\rfloor$ sites, since
\[
              s-2\lfloor\tau s\rfloor\le\gamma s+2\le3\gamma s .
\]
Write $t_0$ for its midpoint, $r_0=2k(a+1)-1$. Let $\Xi$ consist of $2k$ distinct frequencies, each repeated $a+1$ times. By confluent interpolation, as these frequencies approach zero,
\[
 \frac{r_0!}{(2\pi\gi)^{r_0}}\,[\Xi]_\xi\ph(\xi(x_1-t_0))
                     \longrightarrow (x_1-t_0)^{r_0}
\]
uniformly. Each node contributes derivatives through order $a$, so the left side splits into a difference of two admissible signals. For sufficiently close nodes its norm is at least $2^{-r_0-1}$, but on the common interval it is at most $2(3\gamma)^{r_0}$. Use common midpoint readings there, divide the remaining sites between the two corruption budgets, and round the readings to arbitrarily high precision. Letting $b$ grow proves necessity.
\end{proof}

\paragraph{Coordinatewise improvement for polynomial amplitudes.}
For $a>0$ and $d>1$ one can use the smaller bound
\begin{equation}\label{p20:logpower}
      C_{d,k,a,B}\,\gamma^{-r_0},
               \qquad r_0=2k(a+1)-1 ,
\end{equation}
in Theorem~\ref{p20:sharp}. This bound follows by using one pair of grid variables for each coordinate.

To see this, return to $U$ in Lemma~\ref{p20:progression}. The oscillatory exponents may be large. We need a bound that sees the original polynomial degrees. Although the short and long steps make $2d$ coordinates, the local fits can be restricted to $B_i(u/P)$ that are polynomials of the $d$ forms $(r_\nu+q_p j_\nu)/N$, of degree at most $a$ in each form. Here $r_\nu,j_\nu$ denote the two grid indices in coordinate $\nu$. The genuine terms have this form after absorbing the translation. Impose it on the auxiliary sums too. This is only a linear restriction on the coefficients at each prime. The original thinning used the larger family and still applies.

Apply the product estimate in Theorem~\ref{p19:tensor} with each pair as one factor. To see why the proof applies to squares, fix all other pairs. For any subset of $l$ waves the resulting functions on a square lie in the span of the $l$ exponential factors times powers $0,\ldots,a$ of the same affine form. The dimension is at most $l(a+1)$. Restriction to radial segments as in Lemma~\ref{p20:progression} gives the required estimate of order $l(a+1)-1$ on every subset of positive area. For any two squares assign $k$ of the $2k$ waves to each, allowing zero terms. The two orders add to $r_0-1$. The proof in Part~II uses interpolation on compact positive-measure sets and integration in the other factors. Both work unchanged on a square. In particular the supremum on each square is taken over the entire pair of variables.

This gives \eqref{p20:logpower} in the progression estimate. The auxiliary fit uses this bound once and the lower bound in Theorem~\ref{p20:sharp} applies in every dimension. A different construction in Theorem~\ref{p18:main} gives a site count polynomial in the model orders and inverse margin, with bit time polynomial in the length of the bandwidth at fixed orders and drift.
\par\endgroup

\begingroup
\piece{IV}{Polynomial sample bounds in the model orders}{18}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p18:proof:#1]{\ref*{p18:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p18:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\ph}{\mathrm e}
\newcommand{\gi}{\mathrm i}
\newcommand{\err}{\mathcal E}
\newcommand{\boxn}[1]{[\,#1\,]_0}
\newcommand{\prm}{\mathcal P}

\section{Sampling a continuous signal}\label{p18:sec1}
Put $Q=[0,1]^d$ and $\ph(t)=\exp(2\pi\gi t)$. We observe
\begin{equation}\label{p18:model}
 f(x)=\sum_{i=1}^k A_i(x)\exp(b_i\cdot x)\ph(\xi_i\cdot x),
 \qquad \|b_i\|_\infty\le B,\qquad \|\xi_i\|_\infty\le F ,
\end{equation}
where the vectors are real and $A_i$ are complex polynomials of degree at most $a$ in each variable. Take integers $k,F\ge1$, $a,B\ge0$. There is no amplitude bound. If $E$ is the set of declared erasures in a record $y$ at $s$ sites $x_j$, put
\[
 \err(f;y)=\min_{2|T|+|E|\le(1-\gamma)s}
                   \ \max_{j\notin E\cup T}|f(x_j)-y_j|,\qquad 0<\gamma\le1 .
\]
An infeasible budget gives $+\infty$. The decoder knows the margin $\gamma$. It need not know the noise level or which surviving samples are corrupt.
The margin is exactly the information shared by two fits. If $T_f,T_g$ are their discarded sets and $J$ consists of the surviving sites accepted by both, then
\[
 |J|\ge s-|E|-|T_f|-|T_g|\ge\gamma s,\qquad
 \max_{j\in J}|f(x_j)-g(x_j)|\le\err(f;y)+\err(g;y)
\]
when the two sets attain the minima. Thus the relevant Remez inequality is for $2k$ frequencies. The same doubling is necessary in the lower bound.

For the sample and error bounds write
\[
 W=k(a+1)^d,\qquad K=k(a+1),\qquad
 L_0=\log(2+K(1+F+B)/\gamma).
\]
$W$ counts coefficients, whereas $K$ bounds the order of the ordinary differential equation on a coordinate line. We use $C_d$ for positive constants depending only on $d$, increasing them when required.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=.47cm,y=.43cm,font=\small]
\foreach \row/\tag in {1/{f},0/{g}}{
 \node[anchor=east,navy]at(-.28,\row+.38){Fit $\tag$};
 \foreach \i in {0,...,19}{
  \fill[ice] (\i,\row) rectangle +( .9,.78);
  \draw[navy!35] (\i,\row) rectangle +( .9,.78);
 }
 \foreach \i in {0,1,2}{\fill[gray!23](\i,\row)rectangle+(.9,.78);
 \draw[gray,thick](\i+.1,\row+.1)--+(.7,.58);}
 \foreach \i in {8,...,14}{\fill[sea!23](\i,\row)rectangle+(.9,.78);
 \fill[sea](\i+.45,\row+.39)circle(1.45pt);}
}
\foreach \i in {3,...,7}{\node[rust]at(\i+.45,1.39){$\times$};}
\foreach \i in {15,...,19}{\node[rust]at(\i+.45,.39){$\times$};}
\draw[sea,thick,<->](8,2.08)--(14.9,2.08)node[midway,above]{both fit};
\node[anchor=west,navy]at(21,1.4){$s=20,\quad |E|=3$};
\node[anchor=west,navy]at(21,.38){$\gamma=7/20$};
\end{tikzpicture}
\caption{The same record permits five outliers per fit. Slashes mark erasures and crosses mark discarded values. Even disjoint outliers leave seven common sites. The difference there has at most $2k$ terms, which gives the power $2k(a+1)-1$.}
\end{figure}

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p18:front-results}
\centering\small
\caption{Table of results. The numbers lead to the proofs.}\label{p18:tab:results}
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.11\linewidth}@{}}
\toprule
Question & Bound or construction & Proofs\\
\midrule
Bit complexity & $C_d k W\gamma^{-3} L_0$ sites, polynomial time in $\log(2+F)$ for fixed orders, drift and dimension. & \pfat{main}\\
Fewer sites & $C_d W\gamma^{-1} L_0$ sites with computation polynomial in $F$ at fixed orders, drift and dimension. & \pfat{direct}\\
Necessary loss & Lower bounds on the sample count and on the power of the surviving margin. & \pfat{necessary}\\
Thinning & A prescribed subset preserves all sufficiently frequent agreements. & \pfat{thin}\\
An unknown phase & Agreement on a fraction of a grid controls a whole arithmetic progression. & \pfat{progression}\\
Frequency collisions & Effective derivative bounds and separation of groups by mean squares. & \pfat{derivative}, \pfat{projection}\\
Aliasing & One common scale bounds the number of bad primes for each group. & \pfat{distinct}\\
Finding the centers & One fractional offset leaves at most one integer residue for each local term. & \pfat{centers}\\
Numerical accuracy & Bounded arrays of derivatives permit uniform approximation of all fitted values. & \pfat{jets}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{maintheorem}\label{p18:main}
Deterministically choose at most $C_d k W\gamma^{-3} L_0$ distinct rational sites in $Q$. Given a record there and a precision $b\ge1$, one can deterministically return a function $g$ such that simultaneously for every $f$ in \eqref{p18:model},
\begin{equation}\label{p18:bound}
 \|g-f\|_{\infty,Q}\le
 e^{C_d B}(C_d/\gamma)^{2K-1}\big(\err(f;y)+2^{-b}\big).
\end{equation}
For rational inputs the design, decoding and subsequent evaluation to $2^{-b}$ at a rational point each use at most
\begin{equation}\label{p18:time}
 \left[2^{1+B}(2+k+a+\gamma^{-1})(1+\log F+b+L)\right]^{(k+a+2)^{C_d}}
\end{equation}
bit operations, where $L$ includes the input lengths for that operation.
\end{maintheorem}

\begin{theorem}\label{p18:direct}
The same guarantee holds with at most $C_d W\gamma^{-1}L_0$ sites if $\log F$ in the time bound is replaced by $F$.
\end{theorem}

The dependence on sparsity in the running time comes in part from fitting several frequencies by real algebraic methods. The constants in the sample count and in the base of the noise factor depend only on dimension. The power $2k(a+1)-1$ in \eqref{p18:bound} is optimal in every dimension, including for polynomial amplitudes.

\paragraph{Prior work.}
Chen, Kane, Price and Song \cite{b17-ckps} obtain polynomial dependence on sparsity for randomized gap-free interpolation with $L^2$ error. Li, Song and Xie \cite{b17-lsx} give deterministic recovery with a frequency gap. Chen and De \cite[Section 8]{b20-cd} consider adversarial errors and granular periodic signals. The sparse observation problem in \cite[Section 49]{b20-iv} motivates the design. The construction in Part~III treats the continuous and integer domains and gives logarithmic sampling for fixed orders. The number of possible rational shifts in that construction enters the sample count. Here it enters the computation through the search for a common offset. The proof below is independent of the earlier construction.

\paragraph{Where sparsity enters.}
A grid of length $T$ represents a frequency $\xi$ by $\xi/T$ modulo one. If reliable readings happen to be on every $m$th site, they represent it only modulo $1/m$. A short progression argument gives an upper bound $M$ for the unknown $m$. Even for pure waves, $M$ can be exponential in $k$. We choose $T=pD$ with a common integer $D$ so large that distinct rational shifts of denominator at most $M$ can be distinguished. We can then read a list of at most $k$ residues at each prime $p$, once we know a fractional part to modest absolute accuracy. We enumerate possible fractional parts separately. A second use of the local fits in the final reconstruction keeps the power $2K-1$ from doubling.

\begin{proposition}\label{p18:necessary}
Uniform recovery with arbitrarily small additive tolerance and finite amplification requires $\lceil\gamma s\rceil\ge2W$. For pure waves with $k$ fixed and bounded amplification at fixed margin, $s\gtrsim\log(2+F)$ as $F$ grows. For all sufficiently small $\gamma$, amplification is at least $(c/\gamma)^{2k(a+1)-1}$ in any dimension, with an absolute $c>0$.
\end{proposition}
\begin{proof}\proofmark{necessary}
Erase down to $\lceil\gamma s\rceil$ sites. Take $2k$ distinct frequencies with distinct first coordinates only. Their polynomial multiples form a space of dimension $2W$ by univariate exponential independence followed by polynomial independence in the other coordinates. A nonzero sum vanishing on the retained sites splits into the difference of two possible signals. They have a common record to arbitrary precision. This proves the first bound.

For the second assertion take the $F+1$ waves with first frequencies $0,\ldots,F$. Their pairwise uniform distance is two. For an amplification bound $A$ fix an integer $L>4\pi(1+A)$ and partition each phase circle into $L$ equal arcs. If $F+1>L^s$, two waves have the same labels. Their common midpoint record, rounded to sufficiently high precision, has error at most $2\pi/L$ for each wave. The triangle inequality contradicts their distance for additive tolerance below $1/2$. Hence $s\ge\log(F+1)/\log L$.

For the last bound, a first-coordinate interval of length at most $4\gamma$ contains at least $\lceil\gamma s\rceil$ sites by partition into $\lfloor1/(2\gamma)\rfloor$ equal intervals. Erase the others. Let $t$ be the midpoint and $r=2k(a+1)-1$. The divided difference in $\xi$ of $\ph(\xi(x_1-t))$ at $2k$ distinct nodes of multiplicity $a+1$ each, multiplied by $r!/(2\pi\gi)^r$, tends uniformly to $(x_1-t)^r$ as the nodes approach zero. This follows by Taylor expansion, or the integral formula for divided differences. The expression is a difference of two signals with $k$ terms each. Its limiting supremum is at least $2^{-r}$, and on the interval at most $(2\gamma)^r$. Taking midpoint observations there, with rational approximation error tending to zero, proves the bound. For corruptions alone and $s\ge1/\gamma$, use an interval of length at most $6\gamma$ containing at least $s-2\lfloor(1-\gamma)s/2\rfloor\le3\gamma s$ sites. Partition into $\lfloor1/(3\gamma)\rfloor$ intervals to find it. Divide the sites outside between the two corruption budgets.
\end{proof}

\section{From a few readings to a progression}\label{p18:sec2}
Write $\boxn T=\{0,\ldots,T-1\}$. A grid is $t+j/T$ for $j\in\boxn T^d$, where $t\in[0,1/T)^d$. We allow local models
\begin{equation}\label{p18:local}
 U(j)=\sum_{i=1}^{q}D_i(j/T)\prod_{\nu=1}^d z_{i\nu}^{j_\nu},
 \qquad (1+2B/T)^{-1}\le |z_{i\nu}|\le 1+2B/T
\end{equation}
with the same coordinate degrees as before and $q\le2k$. All grids have $T\ge4(B+1)$, so restrictions of differences of signals belong to this family. Translation changes the polynomials and constants only.

\begin{lemma}\label{p18:thin}
From $\boxn T^d$ one may deterministically retain any prescribed number $n$ of sites between $C_d W\gamma^{-1}\log(2+T+K)$ and $T^d$, or the whole grid. For every \eqref{p18:local} and $v\ge0$, if $|U|\le v$ on a fraction at least $\gamma/2$ of the retained sites, it holds on at least $\gamma/4$ of the full grid. Construction takes $(2+T+K+L)^{(k+a+2)^{C_d}}$ bit operations.
\end{lemma}
\begin{proof}\proofmark{thin}
The conditions $|U(j)|^2\le v^2$ are polynomial tests of degree $O_d(1+T)$ in $O_d(W)$ real parameters. The sign bound of \cite{b20-sign} gives at most $(2+T+K)^{C_d W}$ distinct subsets. For a subset of density below $\gamma/4$ and a uniform sample without replacement, the count $X$ has $\E 2^X\le(1+\gamma/4)^n$ by Hoeffding's comparison \cite[Theorem 4]{b20-hoeff}. Thus $\Pr(X\ge n\gamma/2)\le e^{-c\gamma n}$. The expected number of violations is less than one.

Enumerate realizable sign vectors by successively extending prefixes and testing feasibility, keeping equality signs. The same count bounds each level. At each site decide whether to retain it so that the conditional expected number of violations does not increase. This uses hypergeometric counts on the remaining sites, with a common binomial denominator. At the end the number is zero. We use the fixed-block real decision and quantifier elimination bounds of \cite{b20-real}. For a fixed number of blocks and $N$ variables in total, the costs, output size and degrees are bounded by the combined test count, degree and coefficient length raised to $(N+1)^{O(1)}$. The rational numbers $(j/T)^\nu$ and the coefficients in real and imaginary parts of the powers in \eqref{p18:local} have polynomial length in $T+K+L$. This gives the claimed time.
\end{proof}

Two estimates for exponential polynomials will be useful. Suppose $V$ has the form \eqref{p18:model} with at most $2k$ terms, real parts bounded by $4B$ and arbitrary imaginary parts. If $|V|\le v$ on a measurable subset of volume $\beta>0$ in $Q$, then
\begin{equation}\label{p18:nazarov}
 \|V\|_\infty\le e^{C_d B}(C_d/\beta)^{2K-1}v .
\end{equation}
Apply the product estimate of Theorem~\ref{p19:sharp} with $2k$ multiplicities all equal to $a+1$, allowing zero terms. Its factor for unequal degrees is at most $2^{d-1}$. In dimension one this is just the interval Tur\'an--Nazarov estimate \cite[Theorem 1.1]{b19-fy} with repeated roots by finite differences. In particular, taking the set where $|V|\le\sqrt{2}\|V\|_2$ gives
\begin{equation}\label{p18:l2}
 \int_Q |V|^2\ge \delta\|V\|_\infty^2,\qquad
 \delta=\exp(-C_d(B+K)).
\end{equation}

Suppose the angular frequencies in coordinate $\nu$ are bounded by $U_\nu$ in radians. On a line parallel to this axis, $|V|^2-v^2$ satisfies a real constant-coefficient equation of order at most $C K^2$ whose roots have imaginary parts at most $2U_\nu$ in modulus. Use all products of one term and one conjugate with multiplicity $2a+1$, together with the constant root. Unless identically zero, the function has at most $C K^2(1+U_\nu)$ distinct zeros on the line. To see this, partition into intervals shorter than $\pi/(1+2U_\nu)$. A real first-order factor costs one zero by Rolle's theorem. For a conjugate pair, first remove the real exponential and use
\[
 y''+\omega^2 y=w^{-1}\big(w^2(y/w)'\big)'
\]
with a positive translate of the cosine on the interval. This costs at most two zeros. If a factor annihilates the current function, its nonzero solution has at most the order of the factor minus one zeros there. Induction proves the bound. Replacing the averages successively in each coordinate therefore gives
\begin{equation}\label{p18:discrep}
 \left|\Pr_{\rm grid}(|V|\le v)-\Pr_Q(|V|\le v)\right|
 \le C_d K^2\sum_{\nu=1}^d (1+U_\nu)/L_\nu
\end{equation}
on the product grid $j_\nu/L_\nu$, $j_\nu\in\boxn{L_\nu}$. A line identically at threshold gives zero discrepancy. Isolated equalities cost at most one grid atom each.

\begin{lemma}\label{p18:progression}
Put $\zeta=c_d\gamma/K^2$, $M=\lceil1/\zeta\rceil^{2kd}$, with $c_d>0$ sufficiently small. Let $T\ge C_d M K^2/\gamma$. If \eqref{p18:local} is bounded by $v$ on a fraction at least $\gamma/4$ of the grid, there is an $m\le M$ and a residue $j_0$ modulo $m$ on which
\[
 |U(j_0+m z)|\le A v,\qquad A=e^{C_d B}(C_d/\gamma)^{2K-1}
\]
throughout the part of that residue in the grid.
\end{lemma}
\begin{proof}\proofmark{progression}
Write $\alpha_{i\nu}$ for the phases of $z_{i\nu}$ in cycles modulo one. Partition the torus of the $qd$ phases into boxes of side at most $\zeta$. Two of the first $M+1$ multiples lie together, so for their positive index difference $m$, all $m\alpha_{i\nu}$ have signed representatives of modulus at most $\zeta$. A residue class retains density at least $\gamma/4$. Its side lengths $L_\nu$ in the variable $z$ differ from $T/m$ by at most one. Write $x_\nu=z_\nu/L_\nu$ and extend the sum on this class to the unit cube by using the signed representatives. The real exponents have modulus at most $2BmL_\nu/T\le4B$ and $U_\nu\le 2\pi\zeta L_\nu$. By \eqref{p18:discrep} the sublevel volume is at least $\gamma/8$. Apply \eqref{p18:nazarov}.
\end{proof}

\section{Separating oscillations on a progression}\label{p18:sec3}
When two frequencies nearly coincide, the individual coefficients may be much larger than the sum. We need a bound for the whole group, with explicit dependence on the size of the frequency interval.

\begin{lemma}\label{p18:derivative}
If $u$ on $[0,1]$ solves a constant-coefficient homogeneous equation of order $l\ge1$ with complex roots of modulus at most $U$, then for $0\le j<l$ and also for $j=1$,
\[
  \|u^{(j)}\|_\infty\le 2^{C(l+1)^6}(1+U)^j\|u\|_\infty .
\]
\end{lemma}
\begin{proof}\proofmark{derivative}
At any point take an interval of length $1/(2+2U)$ toward the longer side and rescale it from that point to $[0,1]$. The rescaled function $w$ has roots of modulus at most one. For $J_j=w^{(j)}/l^j$, $0\le j<l$, the companion matrix in these coordinates has row sums in absolute value at most $3l$, by the binomial bound $l((1+1/l)^l-1)$. Thus $\sup|w^{(l)}|\le(3l)^l e^{3l}\|J(0)\|_\infty$. For $r=0,\ldots,l-1$ write
\[
 w(rh/l)=\sum_{j=0}^{l-1}(r^j/j!)h^j J_j(0)+R_r,\qquad
 |R_r|\le (3l)^l e^{3l}h^l\|J(0)\|_\infty .
\]
The matrix $(r^j/j!)$ has determinant one by Vandermonde and inverse norm at most $2^{C(l+1)^3}$ by cofactors. Choose $h=2^{-C'(l+1)^3}$ so that the remainder after inversion and division by $h^{l-1}$ is at most $\|J(0)\|_\infty/2$. Solve for $J(0)$ and undo both scalings. Order one follows also directly from its equation.
\end{proof}

Let $S=T/m$ and use maximum distance on $\T^d=(\R/\Z)^d$. On a progression as above set
\[
 d_m(i,h)=S\|m(\alpha_i-\alpha_h)\|_{\T^d}.
\]
The next lemma works for every progression, including ones selected after seeing the sum.

\begin{lemma}\label{p18:projection}
There are integers $\Lambda,H$ with
$\log(\Lambda H)\le C_d(1+B)(K+1)^{C_d}$ such that if $S\ge\Lambda^{10}H$ and $|U|\le w$ on the progression, its terms can be partitioned into groups of $d_m$-diameter at most $H$, each with modulus at most $e^{C_d(B+K)} w$ everywhere on the progression.
\end{lemma}
\begin{proof}\proofmark{projection}
Use $\Lambda=2^{C_d(1+B)(K+1)^8}$, large enough to dominate $100k^2/\delta$ and the derivative constants below. At scales $R_j=\Lambda^{6j}$, $0\le j\le2k$, connect terms at distance at most $R_j$ and take connected components. At some consecutive pair the components agree, since there are at most $2k-1$ mergers. Put $R=R_j$ there, and $H=2kR_{2k}$. Different groups are separated by more than $\Lambda^6 R$ and every component has diameter at most $2kR$.

On writing $x_\nu=z_\nu/L_\nu$, remove the modulation $\ph(m\alpha_h\cdot z)$ of one representative $h$ from each group. Extend its remaining amplitude $V_h$ to $Q$ with the shortest signed phase differences. The angular frequencies are bounded by $Ck R$ and the real parts by $4B$. Normalize so the largest continuous supremum of these amplitudes is one, omitting the trivial zero case. By Lemma~\ref{p18:derivative} on coordinate lines,
$\|\partial_\nu V_h\|_\infty\le \Lambda R$, since the order is at most $2k(a+1)$.
For a maximizing amplitude the average of $|V_h|^2$ on the product grid is at least $\delta-C_d\Lambda R/S$ by \eqref{p18:l2} and integration over cells.

For two distinct representatives choose a coordinate for which the phase distance exceeds $\Lambda^6 R/S$. The partial sums of their relative modulation along this coordinate have modulus bounded by $C S/(\Lambda^6 R)$. The variation of the product of the two amplitudes along the line is at most $2\Lambda R$. Summation by parts and division by $L_\nu$ bound the cross average by $C\Lambda^{-5}$. Summing all cross terms and using the choice of $S$ gives a mean square at least $\delta/2$. Undoing the normalization bounds each amplitude by $\sqrt{2/\delta}\,w$.
\end{proof}

We shall also use the following observation. A group of at most $2k$ genuine waves of frequency diameter at most $2kH$ has, after removal of one carrier, coordinate derivatives bounded by $\Lambda H$ times its continuous supremum by Lemma~\ref{p18:derivative}. The points $t+(j_0+m z)/T$ form a net of mesh at most $2/S$ in $Q$. Thus the supremum on the cube is at most twice the supremum on this progression when $S\ge\Lambda^{10}H$. Enlarging $\Lambda$ in its initial definition suffices throughout.

\section{A common scale for the grids}\label{p18:sec4}
Choose the least integer $D$ exceeding
\[
 10^4 kH M^2 + 2M\Lambda^{10} H + C_d M K^2/\gamma + 4(B+1).
\]
In particular $\rho=4kH/D$ satisfies $4\rho<1/M^2$. We have
\begin{equation}\label{p18:costD}
 \log D\le C_d(1+B)(K+1)^{C_d}\log((2+K)/\gamma).
\end{equation}
Round the following $P$ up to an integer:
\[
 P=\left(C_d D k \lceil\log_2(4F)\rceil/\gamma\right)^4 .
\]
Use the construction of Theorem~\ref{p18:direct} if $F<P$. Until the last section suppose $F\ge P$. Take
\begin{equation}\label{p18:prim}
 J=\left\lceil C_* k\gamma^{-2}
       \left\lceil\log(4F)/\log P\right\rceil\right\rceil
\end{equation}
distinct primes in $[P,2P]$, where $C_*$ is sufficiently large depending only on $d$. Choose the constant in $P$ after $C_*$. The prime count \cite{b17-rs} gives enough choices, and a sieve finds them. Integer powers or binary length estimates with upward rounding within a constant factor suffice in \eqref{p18:prim}.

For prime $p$ of index $i=0,\ldots,J-1$, use length $T=pD$ with $t$ zero except for first coordinate $i/(10JDP^2)$. This keeps the points in $Q$. A nonzero difference between unshifted first coordinates is at least $1/(4DP^2)$, so all sites are distinct. Retain the same number
\[
 n=\left\lceil C_d W\gamma^{-1}\log(2+2PD+K)\right\rceil
\]
on each grid by Lemma~\ref{p18:thin}. The choice of $P$ ensures $n\le (PD)^d$. Since $J\log P\le C_d k\gamma^{-2}\log(4F)$, the total satisfies Theorem~\ref{p18:main}.

\begin{lemma}\label{p18:distinct}
For any collection of at most $2k$ waves with $\|\xi_i\|_\infty\le 4F$, connect frequencies at maximum distance at most $H$ and let $G$ be one component. Except at most $\gamma J/4$ primes, every member of $G$ has projected distance $d_m$ greater than $H$ from every wave outside $G$, simultaneously for $1\le m\le M$. Here the phases on a grid are $\xi_i/(pD)$ modulo one.
\end{lemma}
\begin{proof}\proofmark{distinct}
Fix the representative $\xi$ of $G$ and an outside frequency $\xi_i$. A collision with any $\xi'\in G$ requires
\[
 \|\xi'-\xi_i-pD v/m\|_\infty\le H,\qquad v\in\Z^d .
\]
Since $\xi'$ and $\xi_i$ are in different components, $v$ is nonzero. In a coordinate $\nu$ with $v_\nu\ne0$ the fixed number $(\xi_\nu-\xi_{i\nu})/D$ is within $\rho$ of the nonzero rational $p v_\nu/m$, because $G$ has diameter at most $2kH$. There is at most one such rational of denominator at most $M$, independently of $m,p,\xi'$. Its reduced numerator has modulus at most $M(8F/D+1)\le 10F$, and is divisible by $p$ since $p>M$. Hence at most $\log(10F)/\log P$ primes arise for this coordinate and outside frequency. Sum over the $d$ coordinates and at most $2k-1$ outside frequencies, and use \eqref{p18:prim}.
\end{proof}

This bound concerns one component at a time. A different prime may be used for each component. We record two consequences for any prime allowed by Lemma~\ref{p18:distinct}. If a genuine sum is bounded by $w$ on a whole progression, then its part in $G$ has supremum at most $e^{C_d(B+K)}w$ on $Q$. Indeed every group of Lemma~\ref{p18:projection} touching $G$ lies in $G$. Sum the bounds on the progression and use the net estimate. If a genuine sum of at most $k$ terms minus a local fit of at most $k$ terms is bounded by $w$, the same conclusion holds unless a fitted phase has $d_m$-distance at most $H$ from some member of $G$. In this second application define the genuine components using just the genuine sum.

\section{Locating all large groups}\label{p18:sec5}
Write $u=2^{-b}$ and $Y=1+\max_{j\notin E}(|\Re y_j|+|\Im y_j|)$, with empty maximum zero. Fit at most $k$ local terms \eqref{p18:local} on each retained grid, with the budget $2|T_{\rm bad}|+|E_p|\le(1-\gamma/2)n$ where $E_p$ denotes its erasures. Minimize the maximum remaining residual up to additive $u$ by bisection on $[0,Y]$. Keep an algebraic feasible witness, starting with zero at the upper endpoint. Use zero on a grid where erasures alone exceed the budget. These tests and witnesses use the sign enumeration of Lemma~\ref{p18:thin} and real algebraic sampling \cite{b20-real}. The trial variables include all coefficients, without bounds. The tests are polynomial even though the phases of the waves are unknown, since every power on a local grid is integral.

\begin{lemma}\label{p18:centers}
In the time \eqref{p18:time} one can construct a list of rational centers $h$ of maximum norm at most $2F$. For every signal $f$ in \eqref{p18:model} with $v=\err(f;y)<\infty$, each component $G$ of its frequencies as in Lemma~\ref{p18:distinct} satisfies at least one of the following:
\begin{enumerate}
\item Its sum has supremum on $Q$ at most $A_1(v+u)$, where $A_1=e^{C_d B}(C_d/\gamma)^{2K-1}$.
\item A center is within $4kH$ of its representative.
\end{enumerate}
\end{lemma}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ax] (0,.1)--(12.5,.1);
\foreach \x/\v in {1/{q_1},5.5/{q_2},10/{q_3}}{
\draw[navy,thick](\x,-.03)--(\x,.23)node[below=9pt]{$\v$};}
\draw[<->,navy](1,.78)--(5.5,.78)node[midway,above]{$\ge 1/M^2$};
\fill[sea!22,opacity=.66](4.52,.01) rectangle (6.06,.4);
\draw[sea,very thick](4.52,.26)--(6.06,.26);
\draw[rust,thick](5.29,.1)--(5.29,1.25)node[above]{$p\widetilde\phi-r$};
\draw[sea,->](8.9,1.15)node[right] {radius $2\rho$}--(6.06,.27);
\node[below,sea]at(5.5,-.63){$q_2=s-pv/m$};
\node[below,navy]at(5.5,-1.21){$q_2\bmod p=s\bmod p$};
\end{tikzpicture}
\caption{Once a common offset $r$ is chosen, each fitted phase gives at most one candidate residue, however large $M$ is. The ticks represent rationals with reduced denominator at most $M$. The offset may wrap at zero.}
\label{p18:fig:read}
\end{figure}
\begin{proof}\proofmark{centers}
Choose minimizing discards for $f$. At least $\gamma J/2$ grids meet the local budget, since the fraction failing is at most $(1-\gamma)/(1-\gamma/2)$. On these grids both the local fit and the comparator are reliable on a common fraction at least $\gamma/2$ of the retained sites. The difference there is bounded by $2v+u$. Lemmas~\ref{p18:thin} and \ref{p18:progression} give a progression on which the bound is $A(2v+u)$.

For the given $G$, at least $\gamma J/4$ of these primes also satisfy Lemma~\ref{p18:distinct}. If the first alternative fails, the second consequence of that lemma gives a fitted phase close to a member of $G$ for each such prime. Fix a coordinate, let $\xi$ now denote that coordinate of the representative, and write $y_*=\xi/D$. Approximate all fitted phases $\phi$ in cycles by rationals $\widetilde\phi$ to circle error $H/(pD)$. One can compare each normalized algebraic root to rational approximations of a uniform circle mesh of spacing $1/(100pD)$ and choose a nearest mesh point. The representative differs from the matched wave by at most $2kH$. Thus on each of these primes, for some fitted term and some integer $v'$,
\begin{equation}\label{p18:read}
 \left|y_*-p\widetilde\phi-pv'/m\right|\le\rho .
\end{equation}

Enumerate as offsets $r\in[0,1)$ the fractional parts of $p\widetilde\phi+pt/m$ over all primes, fitted terms, $1\le m\le M$ and $0\le t<m$. By one instance of \eqref{p18:read}, some offset satisfies $|y_*-s-r|\le\rho$ for an integer $s$. In particular $|s|\le 2F+2$. For this offset on every matching prime, $p\widetilde\phi-r$ is within $2\rho$ of $s-pv'/m$. Find the unique rational of denominator at most $M$ in this interval if one exists, by testing denominators. Reduce it modulo $p$ using the inverse of its denominator. We have obtained at most $k$ residues per prime, containing $s\bmod p$ at least $\gamma J/4$ times. Figure~\ref{p18:fig:read} explains why the many shifts need no separate residue slots.

\paragraph{Using all residues at once.}
We give the elementary list version of the polynomial interpolation step of Goldreich, Ron and Sudan \cite[Proposition 10]{b20-grs}. Set $X=2F+3$, $l=\lceil C k/\gamma\rceil$. On integer polynomials $Q_0$ of degree at most $l$ impose $Q_0(a)=0\bmod p$ for each listed residue $a$ at each prime $p$. The lattice of coefficients has index at most $\prod_p p^k$ since each congruence costs at most a factor $p$. Scale coordinate $j$ by $X^j$. The determinant is bounded above by
$X^{l(l+1)/2}(2P)^{kJ}$. Hermite normal form and the polynomial-time lattice basis reduction theorem \cite{b18-lll} give a nonzero vector of Euclidean norm at most $2^{l/4}$ times the $(l+1)$st root of this determinant. Accordingly, for all $|s|\le X$,
\[
 |Q_0(s)|\le \sqrt{l+1}\,2^{l/4} X^{l/2}(2P)^{kJ/(l+1)}
                    < P^{\gamma J/4}.
\]
Indeed take $C\ge 64$ so that the last power of $2P$ costs at most $\gamma J\log P/32$ in logarithm. Then increase $C_*$ in \eqref{p18:prim} to cover the first three factors using $\log X\le 2\log(4F)$. Every required $s$ is an integer root by divisibility. One can compute a basis by adjoining integer quotient variables to the linear congruences, taking the integral kernel and projecting to the coefficient coordinates. All dimensions and entry lengths are polynomial in $J,k,\gamma^{-1},\log F$. Integer roots are obtained in polynomial time by \cite{b18-lll}. This use of lists removes a factor $k$ in the number of primes compared with decoding one sorted slot at a time.

Use $D(s+r)$ as a possible center coordinate for each root in range, retaining absolute values at most $2F$. For the required $s$ the distance to $\xi$ is at most $D\rho=4kH$, so the center passes this filter. Take Cartesian products over the $d$ coordinates. The list has size at most $(Jk M^2 l)^d$ up to a constant depending on $d$. This and the local work satisfy \eqref{p18:time} by \eqref{p18:costD}.
\end{proof}

\section{Fitting a single signal}\label{p18:sec6}
A representation near centers $h$ consists of groups
\begin{equation}\label{p18:fit}
 \ph(h\cdot x)V(x),\qquad
 V(x)=\sum_{i=1}^{s_0} A_i(x)\exp(\lambda_i\cdot x),\qquad
 |\Re\lambda_{i\nu}|\le B,\quad |\Im\lambda_{i\nu}|\le U .
\end{equation}
We allow at most $k$ terms in total and include zero. Use $U=100kH$ in the prime construction. Since the centers have norm at most $2F$ and $F\ge P$, every fitted frequency has norm at most $4F$. A whole component satisfying the second alternative of Lemma~\ref{p18:centers} can be placed at its center in \eqref{p18:fit}. In the construction of Theorem~\ref{p18:direct} take only center zero and $U=7F$.

\begin{lemma}\label{p18:jets}
For $v=\err(f;y)<Y$ the prime construction can retain every component given a center by Lemma~\ref{p18:centers}, subject to the additional bounds
\[
 |\partial^\nu V(0)|\le C_1 Y,\qquad 0\le\nu_j<s_0(a+1)
\]
for each group, where $\log C_1\le (k+a+2)^{C_d}(1+B+\log(2+U)+\log(1/\gamma))$. In the direct construction the same holds for the whole comparator if it has supremum at most $2A Y$. On these parameter sets all values at rational sites admit polynomial approximations in the parameters to absolute error $u$ in the respective time bounds.
\end{lemma}
\begin{proof}\proofmark{jets}
On its reliable readings $|f|\le2Y$. For each component in the prime construction take a prime meeting the local budget and Lemma~\ref{p18:distinct}. The thinning and progression lemmas followed by the first consequence of Lemma~\ref{p18:distinct} bound the component on $Q$ by $2A_1 Y$, increasing the constant in $A_1$ if necessary. Modulation to the chosen center preserves its supremum. Apply Lemma~\ref{p18:derivative} successively in the $d$ coordinates, with order $l=s_0(a+1)$ and root bound $B+U$. This gives the stated size of $C_1$ in both cases. Use integer upper bounds for the constants.

Include the mixed derivatives as variables, imposing their polynomial identities from \eqref{p18:fit}. This retains the common list of exponent vectors and imposes no bound on the coefficients of the original polynomials. Scale the derivatives of multi-index $\nu$ by $R^{-|\nu|}$, where $R=l(1+B+U)$. In coordinate $j$ use the companion matrix $M_j$ of $\prod_i(X-\lambda_{ij})^{a+1}$ acting on the scaled derivatives in the $j$th tensor index. The binomial bound gives row sums in absolute value at most $3R$. Solving the equations successively gives
\[
 V(x)=\left[\left(\prod_{j=1}^d \exp(x_j M_j)\right)
                 (R^{-|\nu|}\partial^\nu V(0))_\nu\right]_{\boldsymbol0}.
\]
Truncate the exponential series at degree $C_d(R+b+\log(2+k C_1 Y))$. Indeed the error beyond degree $h'$ is at most $e^{3R}(3R)^{h'+1}/(h'+1)!$ for each matrix, while the other factors cost at most $e^{3dR}$. Approximate each carrier separately after reducing its rational argument modulo one. Using $C_d(R+b+\log(2+kC_1Y))$ bits after the point there gives total error at most $u$ including all groups. Expand in the real and imaginary parts of the parameters. The degree and coefficient lengths are polynomial in these truncation lengths, model orders and site lengths. Dense expansion in $(k+a+2)^{O_d(1)}$ variables fits the stated times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p18:direct}]\proofmark{direct}
Use the unshifted grid of length $T_0=\lceil C_d K^2(1+F+B)/\gamma\rceil$ thinned by Lemma~\ref{p18:thin}. The count is as asserted since $\log(2+T_0+K)\le C_d L_0$. For a difference of two sums with angular frequency bound $7F$, smallness on a fraction $\gamma/2$ of retained sites gives smallness on a fraction $\gamma/4$ of the grid. By \eqref{p18:discrep} it holds on volume at least $\gamma/8$ of the cube, hence \eqref{p18:nazarov} controls the supremum with factor $A$. In particular all comparators with $v<Y$ satisfy the condition of Lemma~\ref{p18:jets}.

Fit at center zero with the derivative bounds. For a trial $t$ require that the polynomial approximation to the fit have trimmed residual at most $t+u$. Zero works at $Y$ and the comparator works at $v<Y$. Bisection to precision $u$ gives a feasible $t\le v+u$ simultaneously for all finite $v$, using sign enumeration as in Lemma~\ref{p18:thin}. On at least a fraction $\gamma$ of the retained sites, the fitted signal and the comparator differ by at most $v+t+2u$ since the union of their discards with the erasures costs at most $(1-\gamma)s$. The supremum estimate proves \eqref{p18:bound}. The returned real algebraic parameters with the carrier description represent the function itself. Approximation at a query point uses the same evaluation with a few extra bits and algebraic comparisons for rounding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p18:main}]\proofmark{main}
If $F<P$, substitute the upper bound $P$ for the numerical bandwidth in the time estimate of Theorem~\ref{p18:direct}. Equations \eqref{p18:costD} and the definition of $P$ imply \eqref{p18:time}. Assume $F\ge P$. We have constructed the sites and found all the required centers.

Simply omitting the small components could cost us the factor $A_1$ twice. To avoid this, at trial $t$ use a separate sum $G_p$ of at most $k$ terms \eqref{p18:local} on each full grid in addition to the common fit $g$ of \eqref{p18:fit} with the derivative bounds. Write $g_{\rm app}$ for its polynomial approximation. Impose
\begin{align*}
 \err((G_p)_p;y)&\le t &&\text{on the retained sites},\\
 |G_p(j)-g_{\rm app}(t_p+j/T)|&\le k A_1(t+u)+u &&\text{on every full grid}.
\end{align*}
Here $t_p$ is the grid translation. Use one global budget in the first line and a rational upper bound of the same order for $A_1$. Zero works at $Y$. For $v<Y$ take the comparator for all $G_p$, and retain in $g$ its components with centers, dropping the others. Lemmas~\ref{p18:centers} and \ref{p18:jets} give feasibility at $t=v$.

Enumerate groupings and center choices. For each prime and each possible upper bound on the number of residual failures, enumerate the relevant signs and eliminate that prime's auxiliary variables, keeping the common variables. Enumerate realizable sign vectors of the resulting descriptions in the common variables, and sum the least feasible counts before checking the global budget. Choices of the auxiliaries at different primes are independent once the common parameters are fixed. Thus every real elimination or sampling uses at most $(k+a+2)^{O_d(1)}$ variables, regardless of $J$. There is a bounded number of successive elimination stages. The degrees, input bit lengths and counts before these stages are bounded by the time in \eqref{p18:time}, by \eqref{p18:costD}, $T\le2PD$, and the list and approximation bounds. The same is true afterwards by \cite{b20-real}, increasing $C_d$. Bisection to width $u$ gives a feasible fit at $t\le v+u$ for all comparators, with algebraic parameters and query evaluation as before.

Finally form the genuine sum $f-g$ for any such comparator. For each of its components choose a prime allowed by Lemma~\ref{p18:distinct} at which the union of the discards for the comparator and the auxiliaries with the erasures has fraction at most $1-\gamma/2$. There are at least $\gamma J/2$ primes meeting this last requirement by the single global budget. On a fraction at least $\gamma/2$ of that prime's retained sites $|f-G_p|\le v+t$. Lemmas~\ref{p18:thin} and \ref{p18:progression} give $|f-G_p|\le A(v+t)$ on a whole progression. The second fitting constraint gives there
\[
                 |f-g|\le A(v+t)+k A_1(t+u)+2u .
\]
Only the projection and net estimates are now needed. They cost $e^{C_d(B+K)}$ independently of $\gamma$. Sum over the at most $2k$ components. Since $K=k(a+1)$, all these factors are absorbed in \eqref{p18:bound}.
\end{proof}

\begin{research}\label{question-2}
For pure waves on an interval, can construction and decoding both take bit time polynomial in $k,\gamma^{-1},\log(2+F),b,L$ while retaining polynomial sample size in $k,\gamma^{-1}$ times $\log(2+F)$ and amplification $(C/\gamma)^{O(k)}$?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{V}{Quadratic sampling and arbitrary erasures}{23}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p23:proof:#1]{\ref*{p23:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p23:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\section{Sparse sampling with arbitrary errors}\label{p23:sec1}

Write $e(x)=e^{2\pi ix}$ and $\T=\R/\Z$. Fix a nonempty closed set $\Omega\subset\T$, integers $k\ge1$, $d\ge0$, and $B<\infty$ nonnegative. For each odd prime $p$ take
\[
 J_p=\{n_j=2pj+[j^2]_p:0\le j<p\},\qquad
 I_p=\{0,\ldots,2p^2-1\},
\]
where the bracket is the least nonnegative residue. We observe a sum
\begin{equation}\label{p23:signals}
 f(n)=\sum_{\ell=1}^{k}P_\ell(n/p^2)\exp(b_\ell n/p^2)e(\theta_\ell n),
 \qquad \theta_\ell\in\Omega,\quad |b_\ell|\le B,\quad \deg P_\ell\le d .
\end{equation}
Coefficients and drifts may be complex and may vary with $p$. There is no spacing condition. The question concerns the entire discrete record, including times between observations. Unknown shifts of the block origin that have been fixed before observing it are absorbed into the coefficients and polynomials.

\begin{table}[H]\centering\small
\pdfbookmark[1]{Table of results}{p23:front-results}
\caption{Table of results. Each entry in the last column leads to the argument.}
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.155\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Closed frequency set & A finite cyclic minimum gives the sharp erasure threshold on both the full interval and a quadratic Sidon set. & \pfat{sidon}\\
Unknown corruptions & Two fits cost twice the corruption fraction and once the erasure fraction. & \pfat{robust}\\
Drifting phases & A limiting character determines which cancellations persist. & \pfat{gauss}\\
Strict margin & A random logarithmic subset controls every signal. & \pfat{thin}\\
Damped transients & A matrix game attains the noise level at the shortest possible horizon. & \pfat{offset}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.112cm,y=.78cm]
\foreach \j in {0,...,6}{
\pgfmathtruncatemacro{\n}{14*\j+mod(\j*\j,7)}
\fill[ice] (14*\j,1.92) rectangle (14*\j+7,3.05);
\draw[navy!45] (14*\j,1.92)--(14*\j,3.04);
\draw[sig] (\n,1.92)--(\n,2.53);
\fill[sea] (\n,2.53) circle(2.2pt);
\node[above,sea] at (\n,2.55) {\n};}
\draw[ax] (0,1.92)--(99,1.92) node[right] {$n$};
\node[anchor=west,navy] at (0,3.66) {$p=7$\qquad One sample in each block of $14$ integers};
\begin{scope}[x=.39cm,xshift=0cm]
\foreach \a in {0,...,23}{\pgfmathtruncatemacro{\b}{mod(\a,4)}
\ifnum\b=0\relax
\draw[rust,thick] (\a,0)--(\a,.69);\fill[rust] (\a,.69) circle(2.4pt);
\else\fill[navy!75] (\a,0) circle(1.3pt);\fi}
\draw[ax] (0,0)--(26,0) node[right] {$n$};
\node[anchor=west,navy] at (0,1.19) {$1+i^n+(-1)^n+(-i)^n=4\,\mathbf1_{\{4\mid n\}}$};
\end{scope}
\end{tikzpicture}
\caption{The sampling gaps grow with the aperture. The lower signal is a difference of two two-frequency signals. Its support occupies a quarter of the samples asymptotically. Splitting this support between two error sets makes an eighth the limiting correction threshold.}
\end{figure}

\subsection{The threshold}
For $q\ge1$, $\alpha\in\T$ and a nonempty subset $D\subset\Z/q\Z$ with $|D|\le k$ and $\alpha+D/q\subset\Omega$, take a nonzero coefficient vector $c$ on $D$. Define
\[
 \delta_k(\Omega)=\inf_{q,\alpha,D,c}
 \frac1q\#\left\{a\bmod q:\sum_{h\in D}c_h e(ah/q)\ne0\right\}.
\]
Orthogonality and Cauchy--Schwarz give $\delta_k\ge1/k$. Equality holds on $\T$ by taking $q=k$ and all coefficients one. If no two distinct allowed frequencies differ by a rational number then $\delta_k=1$. For a closed arc of normalized length $\beta<1$ we have $\delta_k\ge1-\beta$ by rotating the exponents into an integer interval of length at most $q\beta$ and counting polynomial zeros.

\begin{maintheorem}\label{p23:sidon}
For every $0\le\eta<\delta_k(\Omega)$ there are $c>0$ and $p_0$ depending only on $k,d,B,\Omega,\eta$ such that for $p\ge p_0$ and any $E\subset J_p$ with $|E|\le\eta p$,
\begin{equation}\label{p23:frame}
 \frac1p\sum_{n\in J_p\setminus E}|f(n)|^2
 \ \ge\ c\,\max_{n\in I_p}|f(n)|^2.
\end{equation}
For every $\eta\ge\delta_k(\Omega)$ the assertion fails, even for constant coefficients and zero drift. The infimum defining $\delta_k$ is attained. It equals $1/k$ precisely when $\Omega$ contains a translate of the subgroup of order $k$. The same assertions hold for sampling all of $I_p$ with denominator and erasure budget adjusted to $|I_p|$.
\end{maintheorem}

The sample set is the Erd\H{o}s--Tur\'an Sidon construction \cite{b23-et}. Its use in \cite[\S49]{b20-iv} gives recovery by successive limits with $o(p)$ corruptions for a fixed discrete pole spectrum. Uniformity over moving spectra changes the proof. Even the difference $1/(2p)$ produces a phase which varies with the second coordinate $[j^2]_p/p$. We retain that coordinate in the limiting law. This is a stability result at fixed sparsity. Chen, Kane, Price and Song \cite{b23-gap} recover whole signals without a gap in continuous time under $L^2$ noise. Other models include random phases with separation \cite{b23-demix} and the uncertainty obstruction and outlier models in \cite{b20-cd}.

\begin{corollary}\label{p23:robust}
If at most $\tau p$ samples have arbitrary errors and the rest have errors bounded by $\eps$, any two fits of the form \eqref{p23:signals} satisfying these bounds differ by at most $2\eps/\sqrt c$ on $I_p$, provided $2\tau<\delta_{2k}(\Omega)$. The bound holds for all large $p$ with $c$ from \eqref{p23:frame} at $2k,2\tau$. For $2\tau>\delta_{2k}(\Omega)$ even noiseless agreement off the error sets cannot guarantee identification. The same holds with a further known erasure fraction $\sigma$ and $2\tau+\sigma$ in place of $2\tau$. On the full circle with no known erasures, failure occurs already at $\tau=1/(4k)$ for infinitely many primes.
\end{corollary}
\begin{proof}\proofmark{robust}
Subtract the fits and discard the union of the bad sets. For the converse split a periodic example into two lists of at most $k$ terms, negating the second list. A shift by a uniform residue averages the number of disagreements to the support fraction times $p$. Choose a shift attaining at most the mean. Remove up to $\lfloor\sigma p\rfloor$ disagreements and divide the rest between the two candidate error sets. The strict inequality absorbs rounding. For the endpoint take primes $p\equiv1\bmod 4k$, infinite by Dirichlet's theorem. A least occupied residue modulo $2k$ contains at most $(p-1)/(2k)=2\lfloor p/(4k)\rfloor$ samples. Its indicator is a sum of $2k$ characters.
\end{proof}

\subsection{What remains of a moving phase}\proofmark{sidon}
Set $x_j=j/p$ and $y_j=[j^2]_p/p$. For a real number $a$ write $\|a\|$ for its distance to $\Z$.

\begin{lemma}\label{p23:gauss}
For any continuous $\psi$ on $[0,1]^2$, the average of $\psi(x_j,y_j)e(n_j\alpha_p)$ tends to zero if $p\|\alpha_p\|\to\infty$. When $\alpha_p$ is represented near zero and $p\alpha_p$ stays bounded, the same conclusion holds if $p\|2p\alpha_p\|\to\infty$. If instead
\[
 2p\alpha_p=q+v/p+o(1/p),\qquad q\in\Z,
\]
the limit is $\int_{[0,1]^2}\psi(x,y)e(vx+qy/2)\dd x\dd y$.
\end{lemma}
\begin{proof}\proofmark{gauss}
Test first by $\psi=e(hx+ly)$ for fixed integers $h,l$. Expand the two functions of $j$ and $[j^2]_p$ with frequencies $2p\alpha_p+h/p$ and $\alpha_p+l/p$ in discrete Fourier series modulo $p$. Each coefficient list has $\ell^1$ norm $O(\log p)$, since the coefficient at $m$ for frequency $a$ is at most $\min(1,1/(2p\|a-m/p\|))$ by a geometric sum. A nonzero quadratic frequency has normalized Gauss sum of modulus $p^{-1/2}$, by squaring and summing over differences. At zero quadratic frequency only the zero linear frequency survives. The constant coefficient of the second list goes to zero in the first case and that of the first list in the second case. The error is $O(p^{-1/2}\log^2p)$. At $\alpha_p=0$ the same computation gives uniform distribution on the square, first on its torus and then on the square since the boundary has zero area. This also allows continuous tests by cutting off near the boundary. In the last case the phase is uniformly $e(vx_j+qy_j/2)+o(1)$.
\end{proof}

\subsection{Collisions and the limiting distribution}
Suppose \eqref{p23:frame} fails along primes tending to infinity, with the ratio of the left side to the squared maximum tending to zero. Pass to a subsequence on which each $p^2\|\theta_i-\theta_j\|$ is bounded or tends to infinity. Group the bounded pairs into equivalence classes. With one representative $\alpha_g$ per class, write
\[
 f(n)=\sum_{g=1}^m e(n\alpha_g) F_{g,p}(n/p^2).
\]
The functions $F_{g,p}$ are sums of polynomial multiples of exponentials with bounded exponents, including the rescaled offsets. Normalize so $\sum_g\|F_{g,p}\|_{\infty,[0,2]}^2=1$. The record maximum is at most $\sqrt m$.

Each group solves a monic constant-coefficient differential equation of order at most $k(d+1)$ with bounded coefficients, by multiplying its first-order annihilators with multiplicities. Pad with derivatives if necessary. Its initial jet of that order is bounded. Otherwise divide by the jet norm and pass to a converging subsequence of the companion matrices and normalized jets. Continuity of the matrix exponential would give the zero function with nonzero initial jet. Consequently the groups converge along a subsequence, uniformly on compact sets, to entire functions $F_g$, at least one nonzero.

For every $l\in\Z^m$ simultaneously take a further diagonal subsequence. Either the average in Lemma~\ref{p23:gauss} vanishes for $\alpha_p=l\cdot\alpha$ by one of its first two tests, or modulo one
\[
 l\cdot\alpha=\frac{q_l}{2p}+\frac{v_l}{2p^2}+o(p^{-2}).
\]
The latter indices form a subgroup $L$ and the two coefficients are additive. Extend them to real linear functionals on $\R^m$ with vectors $a$ and $b'$ respectively, so $l\cdot a=q_l$, $l\cdot b'=v_l$. This is possible by a basis of the integer subgroup, which is real-linearly independent. Put
\[
 K=\{z\in\T^m:l\cdot z=0\bmod1\text{ for all }l\in L\}.
\]
The triples $(x_j,y_j,n_j\alpha)$ converge in empirical distribution to
\[
 (x,y,b'x+ay/2+z),
\]
where $x,y$ are independent uniforms on $[0,1]$ and $z$ has independent Haar law on $K$. Indeed the character averages are precisely those in the lemma. The characters trivial on $K$ are $L$ by the Smith normal form, and products of continuous tests with characters determine the law. Since $n_j/p^2=2x_j+O(p^{-1})$, the limiting sampled value is
\begin{equation}\label{p23:limit}
 \sum_g F_g(2x)e(b'_g x+a_g y/2+z_g).
\end{equation}

\subsection{All persistent cancellations are periodic}
Let $K^0$ be the identity component. The group $K/K^0$ is finite, and the characters trivial on $K^0$ form the saturation $L^{\rm sat}=\{l:Dl\in L\text{ for some integer }D\ge1\}$. Both statements follow from the same Smith form. Group the terms of \eqref{p23:limit} by their character on $K^0$ and by equality of $a_g$. Within a group, relative to a chosen index $h$,
\[
 \alpha_g-\alpha_h=r_g+(b'_g-b'_h)/(2p^2)+o(p^{-2})\pmod1
\]
for some $r_g\in\mathbb Q/\Z$. Indeed a common positive multiple of the difference of coordinate characters belongs to $L$, with $q_l=0$. Take a subsequence to fix the rational choices. The $r_g$ within the group are distinct by the original grouping at scale $p^{-2}$. Taking limits of $\alpha_h$ shows the translated pattern lies in $\Omega$.

For uniform $z$ in $K$, the vector of differences $z_g-z_h$ in this group has the law of $(A r_g)_g$ for $A$ uniform modulo a common denominator. To verify it, an integer combination of the differences gives a character $l$. Its mean is one exactly when $l\in L$, equivalently when the corresponding combination of the $r_g$ vanishes modulo one. Otherwise the mean is zero. This proves the law by finite Fourier inversion.

Choose a group containing a nonzero $F_g$. For almost every $x$ its coefficient list $F_g(2x)e(b'_g x)$ is nonzero. By the definition of $\delta_k$ the group sum after removing its common character and $y$ phase is nonzero on at least that proportion of components of $K$. On each such component the full function of $y$ and the connected torus variable cannot vanish identically, by independence of distinct characters and distinct real exponential frequencies. Its zero set has measure zero, by successive one-variable analytic uniqueness or the real analytic zero set theorem. The probability that \eqref{p23:limit} is nonzero is therefore at least $\delta_k$.

The assumed failure, by the squared mean bound on retained samples, makes the limiting probability of $|f|>\eps$ at most $\eta$ for every $\eps>0$ (the open set inequality for weak convergence). This is a contradiction. For the full grid set $x=n/(2p^2)$, omit $y$ and take $L$ defined by $l\cdot\alpha=v_l/(2p^2)+o(p^{-2})$ modulo one. Geometric summation with continuous weights gives the identical argument with $a=0$.

\paragraph{Attainment and the endpoint.}
Take a minimizing sequence of periodic patterns with a fixed number of terms and unit coefficient vectors converging to $c$. Write $\xi$ for the varying vector of rational frequencies after removing the common translation. For a uniform residue $A$ pass to a subsequence along which each integer relation $l\cdot\xi=0\bmod1$ eventually holds or eventually fails. As above $A\xi$ converges in law to Haar measure on $K$, now defined by the eventual relations. Group indices by equality of their characters on $K^0$. Within a group the differences of frequencies have bounded denominators by saturation. Pass to a subsequence on which these differences are fixed. Choose a group with some $c_g\ne0$. The fraction of components where its sum is nonzero is the support fraction of this fixed pattern with the limiting coefficients. The pattern occurs up to translation in $\Omega$ since it occurs in each sufficiently late list. On those components the full sum is almost surely nonzero by independence of characters. By the open set inequality its nonzero probability is at most the limiting support fraction $\delta_k$. This proves attainment. Shifting a minimizer as in the corollary erases it at the endpoint on any sampling set, once the full record contains a period.

Equality in the orthogonality bound requires $k$ terms and equality in Cauchy--Schwarz at every nonzero residue. Thus on the support all pairwise phase ratios are constant. The support lies in a coset of the annihilator of the subgroup generated by frequency differences. That subgroup contains at least $k$ points and its annihilator has density at least $1/k$, so its order is exactly $k$. The converse follows by summing its characters. This completes the proof of Theorem~\ref{p23:sidon}.

\paragraph{Information after fitting nuisance parameters.}
The retained squared mean, full-grid squared mean and maximum squared are uniformly comparable by the theorem. Thus for any fixed design with columns in the same span the corresponding Gram matrices are comparable in positive semidefinite order. Taking infima over nuisance coefficients preserves both inequalities, including at rank loss. Derivatives with respect to the frequencies add polynomial factors. This transfers full-grid information bounds to the sparse observations with arbitrary erasures below threshold. The estimate preserves orders of degeneration and gives no uniform bound on the inverse map from a signal to its individual nodes.

\subsection{How few observations suffice?}
The aperture in this section has $N=2p^2$ sites. The logarithmic order below concerns the number of samples. The constants may depend on the fixed model parameters and on the distance to the threshold.

\begin{corollary}\label{p23:thin}
For $\eta<\delta_k(\Omega)$, a uniform subset of $J_p$ of size $m=\lceil C\log N\rceil$ satisfies \eqref{p23:frame} with $m$ in place of $p$ in the average and erasure budget, with probability tending to one for sufficiently large $C$. The subset works simultaneously for every signal and erasure set. Thus Corollary~\ref{p23:robust} holds on these subsets with the same strict thresholds. On the full circle if $k\ge2$, every design satisfying the uncorrupted lower bound with a constant independent of $N$ needs at least $c_0\log N$ samples for some $c_0>0$.
\end{corollary}
\begin{proof}\proofmark{thin}
Normalize the maximum on the full grid to one. Choose $\eta<\eta'<\delta_k$. Theorem~\ref{p23:sidon} at $\eta'$ gives a fixed $t>0$ such that more than $\eta'p$ samples have modulus at least $2t$, since otherwise deleting those samples leaves average at most $4t^2$.

The normalized records admit a $t$-net in maximum norm with at most $N^{C_0}$ members from the class. To see this, let $S$ denote the backward shift with zero past. The polynomial
\[
 H(S)=\prod_{\ell=1}^k (1-z_\ell S)^{d+1},
 \qquad z_\ell=\exp(b_\ell/p^2)e(\theta_\ell),
\]
has degree $D=k(d+1)$ and bounded coefficients. The sequence $H(S)f$ vanishes from position $D$ onwards. If two such polynomials and their records' initial $D$ samples differ coordinatewise by at most $\rho$, then $\|H(S)(f-f')\|_\infty\le C_1\rho$, by using the second recurrence and $\|f'\|_\infty=1$. Up to position $N-1$ the absolute coefficients of $1/H$ are bounded by $e^{2B}\binom{n+D-1}{D-1}$. Hence the records differ by at most $C_2 N^D\rho$. Partition the bounded parameter box into cells at this precision, taking $\rho=t/(C_2 N^D)$, and choose one record per occupied cell.

Sample $m$ times independently from the array. For each net record the probability of seeing fewer than $(\eta+\eta')m/2$ large values is at most $\exp(-m(\eta'-\eta)^2/2)$ by the bounded-variable tail inequality. A union bound suffices, and the probability of any repeat is $O(m^2/p)$. Conditioning on distinctness gives the uniform subset. Every normalized record retains at least $(\eta'-\eta)m/2$ samples of modulus at least $t$ after erasures.

Conversely, for any $m$ sites partition the circle into $M$ equal arcs and record the arc of each character $e(hn/N)$ at every site, $0\le h<N$. If $M^m<N$, two characters have identical lists. Their difference has sample maximum at most $2\pi/M$ and full-grid mean square two by orthogonality. A fixed sufficiently large $M$ contradicts the desired bound. The same argument applies to predicting single-frequency signals by taking their differences.
\end{proof}

\subsection{An optimal estimator of a constant in a transient record}
The preceding proof bounds the diameter of a set of fits. There is a different problem for which one can compute an optimal answer without finding a fit. Suppose
\[
 y_n=\theta+\Re\sum_j P_j(n)z_j^n+e_n,\quad 0\le n\le N,\qquad |e_n|\le\eps,
\]
where the readings and $\theta$ are real, $0<|z_j|\le1$, $\alpha\le|\arg z_j|\le\pi$, $0<\alpha\le\pi$, and $\sum_j(1+\deg P_j)\le k$ over nonzero terms. The amplitudes have no upper bound. Frequencies, radii and multiplicities are unknown.

\begin{maintheorem}\label{p23:offset}
Put $L=k\lceil\pi/\alpha\rceil$ and take $\eps>0$. The minimax absolute error for $\theta$ equals $\eps$ precisely for $N\ge 2L$. At that horizon an optimal estimator is the value of the matrix game
\[
 \max_{u\in\Delta_L}\min_{v\in\Delta_L}
      \sum_{a,b=0}^L u_a v_b y_{a+b},\qquad
 \Delta_L=\{u\ge0:\sum_{a=0}^L u_a=1\}.
\]
It is a linear program. The sharp horizon is unchanged if all radii are required to be strictly below one.
\end{maintheorem}
\begin{proof}\proofmark{offset}
Let $q=\lceil\pi/\alpha\rceil$. For a single node $z$, the directions of $1,z,\ldots,z^{\lceil\pi/|\arg z|\rceil}$ have no circular gap exceeding $\pi$. They do not fit in an open semicircle. The origin therefore belongs to the convex hull of these powers, giving a polynomial with nonnegative coefficients summing to one, of degree at most $q$, vanishing at $z$. This positive multiple argument is classical \cite{b23-kk}. Multiply the factors with their required multiplicities to get a vector $w\in\Delta_L$. The identities obtained by differentiating at each root show that
$\sum_a w_a P_j(a+b)z_j^{a+b}=0$ for all $b$. Either player can play $w$. The resulting average differs from $\theta$ by at most $\eps$ against every opponent, as in the two-polynomial argument in \cite[\S48]{b20-iv}. Maximizing a lower bound on the $L+1$ column payoffs gives the linear program. Constant signals alone force error at least $\eps$.

For the converse consider $2k$ distinct nodes at angle $\alpha$ and radii $r_j=\lambda^{2k+1-j}$ for $0<\lambda<1$. Suppose arbitrarily small $\lambda$ admit a probability vector $w$ on $0,\ldots,N$ annihilating all these nodes. Normalize the lists $(w_n r_j^n)_n$ separately to probabilities $p_j(n)$ and take simultaneous subsequential limits. Each limit has support of width at least $q$, since a narrower interval of indices gives phases in an open semicircle. The supports are ordered. Indeed for $j<l$ and $a>b$,
\[
 p_j(a)p_l(b)=(r_j/r_l)^{a-b}p_j(b)p_l(a)\longrightarrow0 .
\]
Thus $N\ge2kq$. For a shorter record fix a small $\lambda$ where no annihilator exists. The origin lies outside the convex hull of the vectors $(z_j^n)_{j=1}^{2k}$ for $0\le n\le N$, regarded as real vectors. Strict separation yields a real sum $g_n=\Re\sum c_j z_j^n$ positive at every time. Scale it so $0<g_n<2$ everywhere. Then $\|1-g\|_\infty<1$. Split the $2k$ nodes into two groups of $k$, so $1-g$ is a difference of admissible records with offsets differing by one. Multiplying by a factor strictly greater than $2\eps$ but with scaled difference of norm at most $2\eps$ makes their midpoint consistent with both. Every estimator has error strictly greater than $\eps$ on one of them.
\end{proof}

For example two unknown simple modes outside the open right half-plane need nine samples. Arbitrarily close radii are permitted. The difficult configurations for the lower bound have widely differing radii. The value of the game estimates the offset under bounded errors even when a fit for the individual transients is unstable.

\paragraph{Five samples and four.}
Take $k=1$, $\alpha=\pi/2$. The samples of $3+2\Re(i/2)^n$ are $(5,3,5/2,3,25/8)$ for $0\le n\le4$. Against every column the probabilities $(1,0,4)/5$ give payoff $3$. The middle column caps every row payoff at $3$. On only four samples,
\[
 \Re\big((2-3i)(i/4)^n+(-1+i)(i/2)^n\big)
     =(1,1/4,1/8,5/64)_n,\qquad 0\le n\le3 .
\]
The difference from one has maximum norm $59/64$. In the midpoint argument this gives minimax error at least $64\eps/59$. For numerical use, any row and column probabilities give a lower and upper bound on the game by taking the worst pure reply. Enlarge this interval by $\eps$ at each end to cover the offset.
\par\endgroup

\begingroup
\piece{VI}{One design for simultaneous estimation}{24}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p24:proof:#1]{\ref*{p24:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p24:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Risk}{\mathcal R}
\newcommand{\sig}{\mathcal S}
\newcommand{\N}{\mathbb N}

\section{Which states can share the same data?}\label{p24:sec1}
A state $x$ in an arbitrary set $\mathcal X$ gives a set $Y_j(x,\eps)$ of admissible readings at site $j$ at noise level $\eps$. For example this may be the closed disk of radius $\eps$ about a complex prediction. On a finite nonempty design $P$ an adversary erases at most $\lfloor\sigma |P|\rfloor$ sites, declaring their locations, and changes at most $\lfloor\tau |P|\rfloor$ further readings arbitrarily. Both fractions are relative to the original design. We allow $\tau,\sigma\ge0$ throughout.

For a query $T:\mathcal X\to\R^b$ let $\Risk_P(T;\tau,\sigma,\eps)$ be the infimum over all decoders of the worst Euclidean error. The decoder sees the erasures and surviving data. It may estimate the target directly. In particular the estimate need not itself be a state. The design will be chosen without knowing $T$. A list of targets with maximum loss across the list is equivalent to its worst member when coordinates can be estimated separately.

Call a tuple of states compatible if a single observation with the same declared erasures is possible under each of them, allowing different corruptions. For $z_1,\ldots,z_d\in\R^b$ write $\rad(z_1,\ldots,z_d)$ for the radius of their smallest enclosing ball.

\begin{maintheorem}\label{p24:radius}
For $d=b+1$,
\[
 \Risk_P(T;\tau,\sigma,\eps)=
     \sup_{(x_1,\ldots,x_d)\ {\rm compatible}}
                \rad(T(x_1),\ldots,T(x_d)).
\]
Repetitions are allowed. The formula includes infinite risk. For finite risk, returning the center of the smallest enclosing ball of the feasible target set at the observed data is optimal.
\end{maintheorem}
\begin{proof}\proofmark{radius}
At a fixed observation every feasible target must be covered. A ball of radius $r$ covers a set of points exactly when the closed balls of radius $r$ centered at these points have a common point. By Helly's theorem this holds for a finite family if every $b+1$ intersect. The infinite case follows by compactness inside one of the balls. Take the supremum over observations. A finite optimal radius at fixed data is attained by closedness and boundedness, with arbitrary output on impossible data.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(1.9,1.85)}]
\draw[navy!40,fill=ice] (0,0)circle(1.62);
\coordinate (a) at (90:1.62);\coordinate(b)at(210:1.62);\coordinate(c)at(330:1.62);
\draw[navy,thick](a)--(b)--(c)--cycle;
\draw[rust,very thick] (b)--(c);
\draw[sig](0,0)--(a);
\fill[sea](0,0)circle(2pt);
\foreach \q/\name/\pos in {a/1/above,b/2/below left,c/3/below right}
 \fill[navy] (\q)circle(2.5pt)node[\pos]{$z_{\name}$};
\node[right,sea]at(0,.64){$r$};
\node[below,rust]at(0,-.83){$\sqrt3\,r$};
\end{scope}
\begin{scope}[shift={(5.15,0)}]
\node[anchor=west,navy]at(0,3.52){Possible honest sets at one site};
\foreach \x/\co/\lab in {1.06/navy/1,2.6/sea/2,4.14/rust/3}
 {\draw[\co,thick,fill=\co,fill opacity=.08](\x,1.98)circle(1.05);
  \fill[\co] (\x,1.98)circle(2pt)node[above]{$x_{\lab}$};}
\node[navy]at(2.6,.44){Maximal sets $\{1,2\}$ and $\{2,3\}$};
\end{scope}
\end{tikzpicture}
\caption{A complex estimate may require three candidates. On the right, a reading in the first overlap serves states 1 and 2, charging state 3 one corruption. The design uses which overlaps are present. The locations of the disks are unnecessary once those sets are known.}
\end{figure}

\paragraph{Why pairs can miss the sharp error.}
Observe a vector in the plane $x_1+x_2+x_3=0$ with coordinate errors at most one. Estimate the vector in the Euclidean metric on that plane. Every difference of feasible vectors lies in the plane section of $[-2,2]^3$, with vertices the permutations of $(2,0,-2)$. The largest pair distance is $2\sqrt2$. At observation $(1/3,1/3,1/3)$ the residuals include all permutations of $(1,1,-1)$, an equilateral triangle of side $2\sqrt2$. The risk is $\sqrt{8/3}$, since a planar set of diameter $D$ has radius at most $D/\sqrt3$ by the theorem applied to triples and the elementary triangle circumradius bound. Thus even for a linear model the ratio to half the diameter can reach $2/\sqrt3$.

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p24:front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{p24:tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Any target in $\R^b$ & Minimax risk from tuples of at most $b+1$ possible states. & \pfat{radius}\\
Finite menu of sites & One subset works for every subsequent target of fixed dimension, with explicit changes to the error budgets. & \pfat{thin}\\
Semialgebraic models & Polynomial-time design and minimax decoding in fixed dimension. & \pfat{algorithm}\\
Sparse exponential sums & Deterministic logarithmic sampling at every strict margin below the limiting corruption threshold. & \pfat{sidon}\\
Full circle & Computable constants depending on the margin, degree, sparsity and drift. & \pfat{effective}\\
\bottomrule
\end{tabularx}
\end{table}

\section{A design independent of the target}\label{p24:sec2}
For each tuple of length $d=b+1$ and each noise level, label site $j$ by
\[
    \sig_j=\left\{G\subseteq[d]:\bigcap_{\ell\in G}Y_j(x_\ell,\eps)\ne\varnothing\right\},
\]
including the empty set by convention. Reading spaces are nonempty. Each label gives exactly the possible sets of states to count as honest. Alternatively the site can be erased. A tuple is compatible precisely when one can assign such choices to sites within every budget. Indeed each honest intersection provides its reading independently of the other sites.

Let $L$ bound the number of labels, for example $2^{2^d}$, and let $C=2^d+1$. A range consists of all sites with a specified label for one tuple and one noise level. Write $H$ for the number of distinct ranges, including the empty range. This counts all noise levels and tuples together.

\begin{maintheorem}\label{p24:thin}
Fix $0<\gamma<1$. For a design $P$ of size $n$, set
\[
   m_0=\left\lceil\max\left\{2LC/\gamma,\,
             2L^2\gamma^{-2}\log(4H)\right\}\right\rceil.
\]
For every $\min(n,m_0)\le m\le n$ one can choose $D\subseteq P$ of size $m$ such that simultaneously for every $T,\tau,\sigma,\eps$,
\begin{align*}
 \Risk_D(T;\tau,\sigma,\eps)&\le \Risk_P(T;\tau+\gamma,\sigma,\eps),\\
 \Risk_P(T;\tau,\sigma,\eps)&\le \Risk_D(T;\tau+\gamma,\sigma,\eps).
\end{align*}
Given the range incidence lists, a deterministic construction uses polynomial time in their size. The same comparisons hold after restricting the state space to any subset.
\end{maintheorem}
\begin{proof}\proofmark{thin}
Taking $D=P$ is immediate. Otherwise choose $m$ distinct sites so that the fractions of each range in the two designs differ by at most $\gamma/(2L)$. Uniform sampling without replacement achieves this with positive probability by Hoeffding's bound \cite{b20-hoeff} and the union bound, since the expected number of failed ranges is at most $2H\exp(-m\gamma^2/(2L^2))\le1/2$. At each draw minimize the conditional expected number of failures over the available sites. For a given range the remaining count is hypergeometric, so all comparisons use ratios of integers with polynomial bit length for rational $\gamma$. The final number of failures is zero.

Transfer a compatible tuple from either design to the other. Within each label take the fractions of \emph{all} sites assigned each choice, including erasure. Multiply by the destination size $s$ and round down. If this exceeds the available count of that label, discard the excess assignments. The total fraction of unassigned sites is at most
\[
                LC/s+\sum_U(p_U-p'_U)_+\le \gamma,
\]
where $p_U,p'_U$ are the two label frequencies. Each assigned count is at most its proportional share from the source. Charge every unassigned site as corrupt for all states. The erasure fraction has not increased, and each corruption fraction has increased by at most $\gamma$. Since counts are integers the floor conventions follow. Theorem~\ref{p24:radius} proves both bounds. The tuple argument also applies after arbitrary restriction.
\end{proof}

\paragraph{Consequences for later questions.}
The design works for a subsequent nonlinear target even when the target is selected after seeing the record. More precisely, at any record and for any target the enclosing ball gives the stated error bound with the full-design worst-case risk of that target at the enlarged budget. The comparison concerns deterministic worst-case error. It does not construct a random full observation with a prescribed joint law.

\section{Finite computation}\label{p24:sec3}
We use the following finite input model. A state has a fixed number of real parameters and belongs to a semialgebraic set. The common noise parameter and each reading have bounded dimension. The admissibility conditions and the query for evaluation are given by polynomial sign tests with rational coefficients, with a fixed number of real variables per site and polynomial degrees and formula lengths bounded by a polynomial in the input size. We count degrees explicitly, as for dense input. State spaces may be unbounded. The dimension $b$ is fixed.

\begin{theorem}\label{p24:algorithm}
For fixed rational $\gamma$ in this model one can construct the subset of Theorem~\ref{p24:thin} with $O_\gamma(\log(2+M))$ sites, where $M$ is the input size including the site descriptions. One can compute the minimax risk on any given design, detect infinite risk and, at rational data or data in one explicit real algebraic field of polynomial representation size, compute a minimax estimate when finite. All these tasks take polynomial bit time for the fixed dimensions, including on the original full design. Finite numerical outputs may be given as real algebraic numbers.
\end{theorem}
\begin{proof}\proofmark{algorithm}
Use fixed-dimensional real quantifier elimination \cite{b20-real}. Eliminate a single reading locally for each site and each of the constantly many honest sets. The remaining tests involve only the tuple and the noise parameter. Their total number and degrees are polynomial. Bounds for realizable sign conditions \cite{b20-sign} give polynomially many joint sign patterns. They can be listed by adjoining one polynomial at a time, retaining a sign prefix if and only if its feasibility test succeeds. This enumerates the range incidence lists. To avoid exact logarithm comparisons in the sample count one may round the logarithm up using binary length.

At specified rational budgets and algebraic noise level use the same enumeration with that noise fixed. On each resulting region the labels are constant. Process sites in order, keeping the reachable integer vectors of the erasure count and the $d$ corruption counts, dropping vectors outside the budgets. There are at most $(n+1)^{d+1}$ vectors. This decides compatibility for the entire region. For each compatible region project the condition that there is a tuple there whose targets admit no enclosing ball of radius $r$. This uses a fixed number of real variables, including one prospective center. The supremum is read from univariate semialgebraic sets in $r\ge0$, taking zero when all radii vanish. Strict inequalities and unboundedness are permitted.

At specified data classify a single state by the polynomial signs of its admissibility tests on the unerased sites. Keep the regions with at most the permitted number of failures. Quantifier elimination gives the least radius covering their target images and a center attaining it, by the same fixed-dimensional computation. Empty feasible sets may be reported explicitly. Algebraic constants can be handled in the usual fixed-degree setting. For a list of unrelated algebraic data of unbounded joint field degree the polynomial bit claim is restricted to a common explicit real algebraic field of polynomial representation size.
\end{proof}

\section{Exponential sums with moving frequencies}\label{p24:sec4}
Write $e(x)=\exp(2\pi i x)$, $\T=\R/\Z$. For $p$ an odd prime put $N=2p^2$ and
\[
 I=\{0,\ldots,N-1\},\qquad J=\{2pj+[j^2]_p:0\le j<p\},
\]
where brackets denote the least nonnegative residue. Consider
\begin{equation}\label{p24:model}
     f(n)=\sum_{\ell=1}^k P_\ell(n/N)z_\ell^n,\qquad
     z_\ell=e(\theta_\ell)\exp(b_\ell/N),\quad
     |b_\ell|\le B,\quad \theta_\ell\in\Omega .
\end{equation}
Here $\Omega$ is a nonempty closed subset of $\T$, the drifts $b_\ell$ are real, $B\ge0$, and the complex polynomials have degree at most $a$. Nodes may coincide. Admissible readings are the complex numbers within $\eps$ of $f(n)$. We estimate the entire record in maximum norm.

For $l\ge1$ define $\delta_l(\Omega)$ by taking the infimum over integers $q\ge1$ and sets $E\subseteq\Z/q\Z$ of size at most $l$ with some translate of $E/q$ in $\Omega$, of
\[
          q^{-1}\#\{j\bmod q:\sum_{h\in E} c_h e(jh/q)\ne0\},
          \qquad (c_h)_{h\in E}\ne0,
\]
also optimizing the coefficients. For the full circle this equals $1/l$ by orthogonality, Cauchy--Schwarz and the sum of all $l$ characters of $\Z/l\Z$.

\begin{theorem}\label{p24:sidon}
Fix $k,a,B$ and a strict margin $2\tau+\sigma<\delta_{2k}(\Omega)$. For all sufficiently large $p$ there exist deterministic subsets of $J$ of size $O(\log N)$ on which the whole record can be estimated with error $O(\eps)$ under the stated corruptions and erasures. The sites can be constructed and the record decoded in polynomial time in $N$ and the input bit length when the allowed phases on the unit circle form a fixed semialgebraic set over real algebraic numbers and the drift bound is given by a fixed rational upper bound. One may use an enclosing algebraic annulus. With algebraic radial bounds the minimax error on the design can also be computed exactly.

For $2\tau+\sigma>\delta_{2k}(\Omega)$ no growing designs achieve identification in general. On the full circle logarithmic size is necessary even with no corruption, and the limiting threshold with no erasures is $1/(4k)$.
\end{theorem}
\begin{proof}\proofmark{sidon}
The full-array estimate proved in Theorem~\ref{p23:sidon} says that for $l$ terms and any $\eta<\delta_l(\Omega)$, uniformly for large primes and $|E|\le\eta p$,
\[
   p^{-1}\sum_{n\in J\setminus E}|f(n)|^2\ge c\max_{n\in I}|f(n)|^2
\]
for some $c>0$. The change of variable between $n/p^2$ and $n/N$ only rescales $P_\ell,b_\ell$. The proof below independently gives effective constants for $\eta<1/l$.

Choose a fixed rational $\gamma>0$ with $2(\tau+\gamma)+\sigma<\delta_{2k}(\Omega)$. Two compatible records on $J$ at this enlarged budget differ by at most $2\eps/\sqrt c$ on $I$ by subtraction and the full-array estimate. Apply Theorem~\ref{p24:thin} for $b=2$ with queries $f(n)$ for all $n\in I$. In fact any two compatible states on the subset transfer to a compatible pair on $J$, by repeating one of them. Hence any feasible fit on the subset also achieves error at most $2\eps/\sqrt c$.

For $N\ge2B$ the annulus
\[
               (1+2B/N)^{-1}\le |z|\le 1+2B/N
\]
contains the original model and has scaled log drift at most $2B$. The stability result applies with that enlarged bound. Powers up to $N-1$ have polynomial degree and bit complexity in the fixed number of real node and coefficient variables. Theorem~\ref{p24:algorithm} therefore applies. For arbitrary $\Omega$ construct the same sites using all phases, whose labels include the restricted ones, then transfer tuples within the desired class. Existence in that case does not require an effective membership test.

For the converse take a periodic pattern of support fraction below $2\tau+\sigma$. Some translate has at most that fraction of disagreements on any choice of sites, by averaging over translations. Split the terms with opposite signs into two lists of size at most $k$. After erasing as many disagreements as needed and allowed, divide the others between their two corruption sets. The strict margin absorbs integer rounding. The full grid eventually contains a period. At equality on the full circle the same obstruction applies whenever $2\lfloor m/(4k)\rfloor\ge\lfloor m/(2k)\rfloor$ for $m$ sites and no erasures, by the least occupied residue modulo $2k$. This includes all multiples of $4k$.

Finally, partition the circle into $M$ equal arcs. If $M^m<N$, two characters $e(hn/N)$, $0\le h<N$, have the same arc at every site. Their sample distance is at most $2\pi/M$ but their root mean square distance on $I$ is $\sqrt2$. A common midpoint observation rules out any fixed stability constant by taking $M$ sufficiently large. This proves the logarithmic lower bound.
\end{proof}

\paragraph{An exact finite diagnostic.}
For any design $D$ with $m$ sites put $s=2\lfloor\tau m\rfloor+\lfloor\sigma m\rfloor$. Let $\lambda$ be the infimum over nonzero differences on $I$ of the $(s+1)$st largest sample magnitude divided by the maximum magnitude on $I$, setting the order statistic to zero for $s\ge m$. At $\eps>0$ the largest possible diameter in maximum norm, interpreted as a supremum, is exactly $2\eps/\lambda$. Indeed, delete the $s$ largest differences, divide the deleted sites among the three budgets and take midpoints elsewhere, scaling the pair by homogeneity. The reverse bound follows by subtraction. Zero $\lambda$ gives infinite risk at positive noise. The complex minimax risk lies between $\eps/\lambda$ and $2\eps/(\sqrt3\lambda)$ by Theorem~\ref{p24:radius}. For algebraic constraints, the same sign enumeration computes $\lambda$, including at a nonattained infimum. The triple computation gives the precise risk.

\section{Effective stability on the quadratic array}\label{p24:sec5}
The following proof needs only pairwise character estimates. A moving resonance can have slow dependence on both the scaled time and the quadratic residue. We keep these as two independent coordinates until evaluating each summand.

\begin{theorem}\label{p24:effective}
Given rational $\eta<1/l$, $0\le\eta$, a rational bound $B\ge0$ and integers $l\ge1,a\ge0$, one can compute $p_0$ and $c>0$ in the full-array estimate of Theorem~\ref{p24:sidon} for $l$ terms, uniformly in all phases. The construction below requires no search over signals.
\end{theorem}

\subsection*{Two elementary estimates}
For $\alpha\in\T$ define
\[
 d_p(\alpha)=\min_{q,m\in\Z}\max\{|q|,\ |2p^2(\alpha-m)-pq|\}.
\]
It is symmetric and subadditive. Put $r_j=[j^2]_p$, $n_j=2pj+r_j$, $X_j=j/p$, $Y_j=r_j/p$. For a half-open rectangle $U$ in the unit square and $R\ge1$, if $d_p(\alpha)>R$ then
\begin{equation}\label{p24:rect}
 \left|p^{-1}\sum_{j=0}^{p-1}\one_U(X_j,Y_j)e(\alpha n_j)\right|
       \le 2/R+64(1+\log p)^2/\sqrt p .
\end{equation}
For $\alpha=0$ subtract the area of $U$ inside the absolute value and replace $2/R$ by $4/p$.

Indeed, expand the interval-truncated functions $e(2p\alpha j)$ and $e(\alpha r)$ in normalized discrete Fourier series modulo $p$. The sum of the absolute coefficients of each is at most $8(1+\log p)$. The geometric sum bounds each coefficient at frequency $h$ by $\min(1,(2p\|\beta-h/p\|_{\T})^{-1})$ for the corresponding phase $\beta$, and grouping by distance in successive bands of width $1/p$ proves the estimate. Every nonzero quadratic frequency contributes a normalized Gauss sum of modulus $p^{-1/2}$, by squaring and summing over differences. At zero quadratic frequency only the zero linear term survives. If $\|\alpha\|_{\T}>R/(4p)$ its coefficient product is at most $2/R$. Otherwise take $m$ nearest to $\alpha$ and $q$ nearest to $2p(\alpha-m)$, so $|q|\le R/2+1/2\le R$. Then $\|2p\alpha\|_{\T}>R/p$ by the distance condition, giving the required bound. For the untwisted case the product of interval fractions differs from area by at most $4/p$.

We also need an effective sublevel estimate for solutions of a scalar constant-coefficient differential equation of order $D$, with all characteristic roots bounded in modulus by $W$. On $[0,L]$ with $1\le L\le2$, set $A=(1+W)^D$. The companion matrix for the jet through order $D-1$ has maximum row sum at most $A$. Write $K$ for the maximum row-sum norm of the inverse of $(i^j/j!)_{0\le i,j<D}$. Choose rational $h>0$ with $Dh\le1/2$ and
\[
                 K A^D e^{2A} D^D h/D!\le1/2 .
\]
At any point evaluate the function at steps $0,h,\ldots,(D-1)h$ toward the longer side. Taylor expansion, with alternating column signs for negative steps, recovers the jet with its $j$th entry scaled by $h^j$. The remainder is bounded by $A^D e^{2A}(Dh)^D/D!$ times the unscaled jet norm there, by the matrix exponential bound. Multiplying by $Kh^{1-D}$ absorbs this error. Consequently with $C_0=2Kh^{1-D}$,
\[
     \|u^{(r)}\|_\infty\le C_0 A^r\|u\|_\infty,\qquad r\ge0 .
\]
For $0<\beta\le1$ choose $r\ge2$ such that $C_0(2A)^r/r!\le1/2$. On any measurable $E\subseteq[0,1]$ of length at least $\beta$,
\begin{equation}\label{p24:remez}
        \|u\|_{\infty,[0,L]}\le C_\beta\sup_E|u|,
        \qquad C_\beta=2r(4r/\beta)^{r-1}.
\end{equation}
Choose $r$ points of $E$ separated by $\beta/(2r)$, greedily excluding intervals of total length less than $\beta$. Interpolate at those points. The sum of absolute Lagrange weights is at most $r(4r/\beta)^{r-1}$. The divided difference of order $r$ is bounded by $\|u^{(r)}\|_\infty/r!$ also for complex functions, by rotating the difference to the real axis and applying the real bound to the corresponding real part. Thus the remainder costs at most half the maximum, proving \eqref{p24:remez}.

\subsection*{Choice of scales and proof}
\begin{proof}[Proof of Theorem~\ref{p24:effective}]\proofmark{effective}
Let $\rho=(1-l\eta)/4$. Start at $R_0=1$. Given $R=R_i$ choose a much larger integer $R'=R_{i+1}$ as specified below. Do this for $l$ consecutive steps. For the given phases connect two when $d_p$ of their difference is at most the scale. In some step the connected components do not change, because there are at most $l-1$ mergers. Within a component choose one representative $\theta_g$. By subadditivity every phase there equals
\[
             \theta_g+q/(2p)+v/(2p^2)\pmod1,
             \qquad |q|,|v|\le lR,\quad q\in\Z .
\]
Distinct representatives have distance greater than $R'$. For $x=n/N$ and $y=(n\bmod 2p)/p$, write the contribution of component $g$ as $e(\theta_g n)F_g(x,y)$, where
\[
       F_g(x,y)=\sum_{\ell\in g}
          P_\ell(x)\exp((b_\ell+2\pi i v_\ell)x)e(q_\ell y/2).
\]
Normalize the largest envelope maximum on $[0,1]\times[0,2]$ to one. If all vanish the claim is trivial. Then $\max_I |f|\le l$. In either variable every envelope satisfies an equation as above with $D=l(a+1)$ and $W=B+7lR$, padding by zero roots. Its partial derivatives are bounded by $C_0 A$.

Take $t=1/(2C_{\rho/2}^2)$. The envelope with maximum one has modulus at least $t$ on a subset of the unit square of area at least $1-\rho$. Otherwise on a set of first coordinates of length at least $\rho/2$ the small-value slices have length at least $\rho/2$. Applying \eqref{p24:remez} first in the second variable and then in the first would bound its full maximum by $1/2$.

Let $V=\sum_g|F_g|^2$, $\psi=1/\max(t^2,V)$ and $H_{gh}=\psi F_g\overline{F_h}$. Then $|H_{gh}|\le1$, and each is Lipschitz in the sum metric with constant at most
\[
               L_0=2C_0 A(t^{-2}+l t^{-4}).
\]
At a sample $n_j$ the first coordinate differs from $X_j$ by at most $1/p$, while the second equals $Y_j$. Approximate each $H_{gh}$ by its corner values on a square mesh of side $1/M$. By \eqref{p24:rect} the error between its twisted sample average at the true coordinates and the diagonal integral for $g=h$, or zero for $g\ne h$, is at most
\[
  L_0/p+4L_0/M+ M^2\left(2/R'+4/p+64(1+\log p)^2/\sqrt p\right).
\]
Choose $M$, then $R'$, then a lower bound on $p$ to make this strictly less than $\rho/l^2$. This specifies all scale choices without reference to the phases. Take the largest prime threshold required by the finitely many steps and use the smallest of their $t$ for the final bound. The decaying logarithmic term decreases for $p>e^3$, so rational overestimates suffice throughout.

Summing the twisted averages gives the sample mean of $\psi|f|^2$ at least $\int\psi V-\rho\ge1-2\rho$. Pointwise this weighted energy is at most $l$ by Cauchy--Schwarz. Deleting an $\eta$ fraction therefore leaves at least $1-2\rho-l\eta=2\rho$. As $\psi\le t^{-2}$, the required constant is $2\rho t^2/l^2$ after undoing normalization.
\end{proof}

\paragraph{Context.}
The Sidon array is due to Erd\H{o}s and Tur\'an \cite{b23-et}. Its use for corrupted spectral data in \cite[\S49]{b20-iv} leads to the threshold and random thinning in Part~V. Earlier work on Fourier outliers includes \cite{b20-cd}. Our finite computation allows polynomial dependence on aperture for fixed sparsity. The scale recursion is intended to prove effectiveness. At a specified aperture the order statistic and tuple tests give direct certificates.

\begin{research}\label{question-3}
For the prescribed quadratic array in Theorem~\ref{p24:sidon}, can one construct a subset of logarithmic size and decode any requested single value in time polynomial in $\log N$ and the input and output precisions, at every fixed strict margin below the limiting threshold?
\end{research}
\par\endgroup

\begingroup
\piece{VII}{Effective thresholds for restricted frequencies}{21}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p21:proof:#1]{\ref*{p21:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p21:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\tht}{\vartheta}

\section{Which periods have to be tested?}\label{p21:sec1}
Write $\T=\R/\Z$, $e(t)=\exp(2\pi it)$, and let $\Omega\subseteq\T$ be nonempty and closed. Semialgebraic conditions refer to $e(\Omega)$ on the unit circle, with real algebraic coefficients. For distinct rational offsets $\xi_i\in\mathbb Q/\Z$ put
\[
     u(j)=\sum_{i=1}^s c_i e(j\xi_i),\qquad 1\le s\le l,\quad c_i\ne0.
\]
Admissibility means $\alpha+\xi_i\in\Omega$ for all $i$ and some common $\alpha$. Write $\delta_l(\Omega)$ for the infimum over admissible lists of the fraction of a period on which $u$ is nonzero. A common frequency shift does not affect support. Orthogonality and Cauchy--Schwarz imply $\delta_l\ge1/l$. On the whole circle equality follows by summing the characters of order dividing $l$. For comparison, Tao \cite{b21-tao} proves the sharp additive uncertainty inequality on a cyclic group of prime order. Here the period can be arbitrarily composite and the geometry of the allowed frequencies is fixed.

\begin{maintheorem}\label{p21:period}
For semialgebraic $\Omega$, one can compute an integer $Q$ such that $\delta_l(\Omega)$ is attained with period at most $Q$. Both the exact rational value and a minimizing polynomial are computable.
\end{maintheorem}

The compactness argument in Theorem~\ref{p23:sidon} proves attainment for every closed $\Omega$. It does not specify when enumeration may stop. The issue is that several groups of frequencies can have very large relative orders, and even one extra cancellation might lower the answer. When two groups are active on the same residue, a single controlled cancellation at a bounded period suffices to exclude this possibility.

\begin{lemma}\label{p21:rare}
Suppose each difference between two of at most $s$ distinct frequencies has order greater than $R\ge1$. For a nonempty sum with nonzero coefficients the zero fraction is at most $b_s(R)$, where
\[
        b_1(R)=0,\qquad b_s(R)=\sqrt{R^{-1}+b_{s-1}(R)} .
\]
In particular this tends effectively to zero for fixed $s$.
\end{lemma}
\begin{proof}\proofmark{rare}
Work in a common cyclic period. For zero set $Z$, the average over shifts $h$ of the fraction in $Z\cap(Z-h)$ is $\dens(Z)^2$. The difference
\[
                    u(j+h)- e(h\xi_s)u(j)
\]
vanishes there and has one fewer term. It is identically zero on at most a fraction $1/R$ of shifts, since already $h(\xi_1-\xi_s)=0$ is required. On the other shifts use induction, deleting zero coefficients. The bound is increasing in $s$, so this also handles shorter sums.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.91cm,y=.80cm]
\foreach \x in {0,...,11}{
 \node[navy]at(\x+.43,3.68){\x};
 \foreach \y in {0,1.25,2.5}{\fill[ice] (\x,\y)rectangle+(.86,.82);}}
\foreach \x in {0,1,3,4,6,7,9,10}
 \fill[sea](\x,2.5)rectangle+(.86,.82);
\foreach \x in {1,2,4,5,7,8,10,11}
 \fill[navy](\x,1.25)rectangle+(.86,.82);
\foreach \x in {0,2,3,4,5,6,8,9,10,11}
 \fill[sea!50!navy](\x,0)rectangle+(.86,.82);
\foreach \x in {1,7}{
 \draw[rust,very thick](\x+.12,.10)--(\x+.74,.72) (\x+.12,.72)--(\x+.74,.10);
 \draw[rust,thick,dotted](\x+.43,.83)--(\x+.43,3.32);}
\node[left,sea]at(0,2.91){$u$};
\node[left,navy]at(0,1.66){$v$};
\node[left,navy]at(0,.41){sum};
\end{tikzpicture}
\caption{Two supports modulo three, repeated over twelve readings. The second sum is shifted in frequency by $1/2$. A scalar chosen to cancel at residue 1 repeats the cancellation at 7, giving period six. The proof only needs one such cancellation per common period.}
\end{figure}

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p21:front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{p21:tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Closed semialgebraic spectrum & A finite period search computes the minimum support fraction. & \pfat{period}, \pfat{rare}\\
Rational bands & Polynomial time in the numerical denominator for fixed sparsity. & \pfat{rational}\\
Two or three terms & Closed formulas from the first admissible cyclic patterns. & \pfat{small}\\
Single band & The accumulation sets reach $\{0\}$ after $\lfloor\log_2 l\rfloor$ steps for $l\ge2$. A formula holds near a regular polygon. & \pfat{band}, \pfat{stairs}\\
Moving nodes & Computable stability constants at every strict margin, including colliding nodes. & \pfat{effect}\\
Corrupted observations & Computable limiting threshold and constructive sparse design. & \pfat{use}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{proof}[Proof of Theorem~\ref{p21:period}]\proofmark{period}
For each list length $s\le l$ start with $s$ singleton blocks. Each block records its internal rational offsets relative to one member. The translations of different blocks remain unspecified. At a node let $M$ be the least common multiple of the internal denominators, using one for the empty list. A single block terminates the branch with period bound $M$.

For each pair of blocks $A,B$ decide whether some rational shift $t$ makes $A$ and $t+B$ disjoint and jointly admissible. If so choose one such shift and record the period $L=\operatorname{lcm}(M,\ord(t))$. Let $L_*$ be the maximum of $M$ and these periods. This is an effective operation. Indeed eliminating the common rotation gives a semialgebraic set of possible relative rotations. Any nonempty arc contains a root of unity, found by enumeration. For a finite set of algebraic points of degree at most $d$ over $\mathbb Q$, the order of a root of unity is at most $2d^2$ since $\varphi(n)\ge\sqrt{n/2}$. The latter inequality follows by multiplying $\varphi(p^a)^2/p^a$ over the prime powers, with only $2^1$ contributing less than one. Use the degree of the complex point, or an upper bound from its two coordinates.

Choose an integer $R$ with $b_s(R)<1/L_*$. Enumerate all mergers of two blocks for which some cross difference has order at most $MR$. There are only finitely many possible relative shifts, found by choosing the two members and the difference. Keep the disjoint admissible mergers and recurse. Each step reduces the block count. Take $Q$ to be the largest of all recorded bounds, including $L_*$ at every node.

To prove sufficiency, follow an admissible list down this tree as long as an indicated merger is possible. If several blocks remain, every cross difference has order greater than $MR$. On a residue $j=r+Mn$ the sum in each block becomes a constant amplitude times a character in $n$. Different active blocks have frequency differences of order greater than $R$, since multiplication by $M$ reduces order by at most $M$. Let $U$ be the union of the active residue sets modulo $M$. Lemma~\ref{p21:rare} bounds the total support fraction below by
\[
                |U|/M-b_s(R)>|U|/M-1/L_* .
\]
If these residue sets are disjoint the support equals $|U|/M$ and a single block does at least as well. Otherwise take two blocks sharing a residue $r$ and realize them using the recorded shift. Their individual supports are unchanged. Multiply the second by a nonzero scalar so the two terms cancel at $j=r$. The union gives a nonzero polynomial because the frequencies are disjoint, and the support fraction is at most
\[
                    |U|/M-1/L\le |U|/M-1/L_* .
\]
Thus every admissible sum has a substitute of bounded period with no larger support and at most as many terms. This last permission to drop blocks is essential.

For each period through $Q$, test the possible offset sets for a common rotation by real algebraic elimination. For each putative set of zero rows test the corresponding Fourier submatrix for a nontrivial kernel over the cyclotomic field. Zero coefficients can be deleted. Keeping the smallest support gives the answer.
\end{proof}

\begin{corollary}\label{p21:rational}
Suppose $\Omega$ is a union of closed arcs and points with endpoints on the $b$-grid of the circle. For fixed $l$ the period bound and the time to compute the exact threshold are polynomial in the \emph{numerical value} of $b$.
\end{corollary}
\begin{proof}\proofmark{rational}
At a node with denominator $M$, the rotations placing each block in $\Omega$ form a union of closed arcs and points with endpoints on the $bM$-grid. The difference set for two such rotation sets has the same property. Disjointness excludes only points on the $M$-grid. Thus whenever possible a relative shift on the $2bM$-grid suffices, using the midpoint of a grid interval if necessary. We may take $L_*=2bM$.

For $R\ge1$, induction gives $b_s(R)\le2R^{-1/2^{s-1}}$. Take $R=(4bM+1)^{2^{l-1}}$. Each new internal denominator is at most $M^2 R$, since one added cross difference has order at most $MR$. Starting at one, at most $l-1$ iterations give a polynomial bound for fixed $l$. Use twice $b$ times the last bound to include every replacement period. This also works when some arcs degenerate to points.

At period $q$, enumerate the at most $l$ columns and at most $l-1$ zero rows spanning the zero-row space of a minimizing vector. For each such row set of rank less than the number of columns, count how many Fourier rows lie in its span. A generic kernel vector vanishes precisely on those rows, since the remaining rows exclude only finitely many proper subspaces. Thus no enumeration of arbitrary row subsets is needed. Rank tests use minors of order at most $l$, sums of at most $l!$ signed powers of a primitive $q$th root. Reducing their exponents modulo $q$ and checking divisibility by the cyclotomic polynomial takes polynomial bit time in $q$ for fixed $l$. For example the coefficients of each cyclotomic factor have at most $O(q)$ bits by the root bound, and monic division over the integers gives a direct calculation. The rotation tests are intersections of unions of rational arcs. This proves the stated time bound.
\end{proof}

\section{Two and three frequencies}\label{p21:sec2}
For $j=2,3$ let $q_j$ be the least $q$ for which a translate of the subgroup of order $q$ meets $\Omega$ in at least $j$ points, with $1/\infty=0$.

\begin{theorem}\label{p21:small}
For any $\Omega$,
\[
 \delta_2=1-1/q_2,\qquad
 \delta_3=1-\max\{1/q_2,2/q_3\}.
\]
For a closed arc of normalized length $0<\beta<1$ one has $q_j=\lceil(j-1)/\beta\rceil$.
\end{theorem}
\begin{proof}\proofmark{small}
Remove the common phase and use the least period of all differences. Two nonzero terms cancel on at most one residue, and one cancellation is attainable. For three terms write $c_1+c_2 z+c_3 w=0$ with $|z|=|w|=1$. There are at most two solutions since $c_2 z$ lies on two circles with distinct centers. The map from residues to $(z,w)$ is injective by minimality of the period. Conversely two rows on three columns always have a nonzero kernel. If some coefficient vanishes the resulting shorter pattern is permitted. For an arc the shortest span of $j$ distinct points of a rotated $q$-grid is $(j-1)/q$.
\end{proof}

For example an arc of length $2/5$ gives $\delta_2=2/3$ and $\delta_3=3/5$. These values concern erasures of a difference signal. Correcting unknown errors in two candidate $k$-term signals uses $l=2k$.

\section{How a band changes the threshold}\label{p21:sec3}
Write $d_l(\beta)$ for $\delta_l$ on a closed arc of length $\beta\in[0,1]$, normalized to circumference one. A polynomial with exponents in that arc on a rotated $q$-grid becomes a polynomial of degree at most $\lfloor q\beta\rfloor$ after removing a phase. Counting its zeros gives
\begin{equation}\label{p21:degree}
                       d_l(\beta)\ge 1-\beta .
\end{equation}
The endpoints follow directly. Attainment for arbitrary arc lengths follows also by using the finite choices in Theorem~\ref{p21:period} without requiring an algorithm for those choices. Let $J_l$ be the set of points where $d_l$ is not locally constant, in the relative topology of $[0,1]$. For a set $J$ let $J'$ denote its accumulation points, and $J^{(0)}=J$, $J^{(r+1)}=(J^{(r)})'$.

\begin{maintheorem}\label{p21:band}
The function $d_l$ is right continuous, and $J_l$ is a closed set of rational numbers. For $l\ge2$,
\[
  J_l'=\{\beta<1:d_l(\beta)=d_{\lfloor l/2\rfloor}(\beta)\}
       \ \subseteq\ J_{\lfloor l/2\rfloor}\cup\{0\}.
\]
If $r=\lfloor\log_2 l\rfloor\ge1$, then
\[
                 J_l^{(r)}=\{0\},\qquad J_l^{(r+1)}=\varnothing .
\]
The Cantor--Bendixson rank of $J_l$ is therefore $1+\lfloor\log_2 l\rfloor$ for $l\ge2$.
\end{maintheorem}

\begin{proof}\proofmark{band}
Fix $\beta_0<1$. Use the merger tree in Theorem~\ref{p21:period} with one change. At a node of internal denominator $M$, choose $R$ so that $b_l(R)<\epsilon$, and allow all mergers of cross order at most $MR$, ignoring admissibility. This is still a finite tree. Among its finitely many blocks, any that can fit an arc of length $\beta_0+t$ for sufficiently small positive $t$ already fit one of length $\beta_0$. Indeed the minimal span of a fixed block is one minus its largest circular gap.

Follow a minimizing list to the end of the available mergers. A single remaining block gives support at least $d_l(\beta_0)$. With several blocks, the union of their active residue sets has density at least $d_{\lfloor l/2\rfloor}(\beta_0)$, using the smallest block. Accidental cancellations remove at most $\epsilon$ by Lemma~\ref{p21:rare}. This proves right continuity, and if $d_l(\beta_0)<d_{\lfloor l/2\rfloor}(\beta_0)$ it proves right constancy by choosing $\epsilon$ less than the gap.

Conversely suppose the two values agree. Duplicate a minimizing smaller list by a sufficiently small positive rational shift, keeping all frequencies disjoint. The copies fit every prescribed larger width. Choose their relative scalar to cancel at an active residue. Support strictly decreases. Thus the function drops in every right neighborhood. By right continuity it cannot be constant on a punctured right neighborhood. Hence there are points of $J_l$ arbitrarily close on the right.

For the left side, a minimizing list at $\beta_0$ already fits any slightly smaller width if its minimal span is less than $\beta_0$. Thus a left jump must occur at a rational span. We show that the function is always constant on some interval immediately to the left of any positive $\beta_0$. Let $d_-$ be its left limit.

For $l=1$ left constancy is immediate. Induct on $l$. On a left neighborhood the smaller function $d_{\lfloor l/2\rfloor}$ has a constant value $a$ by induction. In that neighborhood take a minimizing smaller pattern at one interior width and duplicate it within another width still below $\beta_0$. This proves $d_-<a$, whether or not a jump occurs at $\beta_0$. Choose the tree error less than $a-d_-$. Then near $\beta_0$ from below every minimizing list terminates in a single block, since otherwise the lower bound is $a-\epsilon>d_-$. There are finitely many such blocks and each has finitely many possible support fractions. Monotonicity proves left constancy.

Equality with the smaller function at a positive $\beta_0$ forces a left jump of that smaller function. Otherwise the same duplication below $\beta_0$ gives a contradiction. At zero there is no left side. Thus the inclusion for derived sets is $J_l'\subseteq J_{\lfloor l/2\rfloor}\cup\{0\}$. All points of $J_l$ are rational, since a left jump must be a rational span and a right accumulation away from zero forces such a jump at smaller sparsity. Closedness follows from the definition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=14cm,y=1cm]
\foreach \a/\y in {2/2.72,3/1.91,4/1.10}{
 \fill[ice] ({1/\a},\y-.25)rectangle({1.5/\a},\y+.25);
 \draw[navy!40] (0,\y)--(.782,\y);
 \foreach \b in {2,...,18}{
   \fill[sea] ({(1+1/\b)/\a},\y) circle(1.65pt);}
 \fill[rust] ({1/\a},\y)circle(2.5pt);
 \node[anchor=east,navy] at(-.009,\y){$a=\a$};
 \node[anchor=east,rust] at ({1/\a-.009},\y){$1/\a$};
 \node[above,navy] at({1.5/\a},\y+.015){$\frac{3}{2\cdot\a}$};
}
\draw[ax] (0,.18)--(.8,.18) node[right]{$\beta$};
\foreach \a in {2,...,80}{\draw[rust,thick] ({1/\a},.09)--({1/\a},.27);}
\fill[navy](0,.18)circle(2.5pt);
\node[below]at(0,.08){$0$};
\node[below]at(.5,.08){$1/2$};
\node[below]at(.75,.08){$3/4$};
\end{tikzpicture}
\caption{Two levels of accumulation for four terms. The green widths $(1+1/b)/a$ approach $1/a$ for fixed $a$. Each is a point of change since $(1-e(n/a))(1-e((n-1)/(ab)))$ attains the degree bound there. The red widths $1/a$ approach zero. The construction exhibits a subset of the exceptional widths.}
\end{figure}

To check the exact index, $J_1$ is empty. Iteration gives $J_l^{(r)}\subseteq\{0\}$ and $J_l^{(r+1)}=\varnothing$. For the converse start with width zero and the constant polynomial. From any product of $j$ binomials with support density $1-\beta>0$ at span $\beta$, choose arbitrarily large multiples $q$ of the current period, with $1/q$ smaller than any nonzero existing frequency gap and $\beta+1/q<1$. Multiply by
\[
                         1-e((n-a)/q)
\]
where $a$ is an active residue. This removes exactly one residue per $q$ and doubles the number of terms, attaining \eqref{p21:degree} at $\beta+1/q$. The empty product starts this construction. At depth $r$ every resulting positive width belongs to $J_l$ because \eqref{p21:degree} is strictly larger at every smaller width. Each node at smaller depth is a limit of its children. Thus $0\in J_l^{(r)}$.
\end{proof}

In particular, listed in decreasing order for $l\ge2$, the exceptional widths have ordinal type $\omega^r+1$, where $\omega$ is the order of the nonnegative integers. Indeed the left gaps proved above preclude increasing sequences, so decreasing order is a well-order. Compactness makes its order topology agree with the subspace topology. To see the count directly, the unique point of the $r$th derivative has, on its upper side, a sequence of points of the $(r-1)$st derivative descending to it. For $J_l$ this last point is zero. Partition the preceding set into consecutive blocks ending at successive such points, taking all points of that derivative before zero. Each block is compact, since the preceding endpoint has a left gap. For $r=1$ these are singleton blocks. Inductively for $r>1$ each has order $\omega^{r-1}+1$ by the same argument, as it has a unique point in its $(r-1)$st derivative, at its end. Their countable concatenation has order $\omega^r$, followed by zero.

\begin{theorem}\label{p21:stairs}
Fix an integer $s\ge1$ and put $\beta_0=1-1/s$. For sufficiently small $t>0$,
\[
 d_l(\beta_0+t)=
 \begin{cases}
  1/s,&s\le l<2s,\\[2pt]
  \ds\frac1s\left(1-\frac1{\lceil1/(st)\rceil}\right),&l=2s.
 \end{cases}
\]
The neighborhood is computable. At $l=2s$ every minimizer there consists of two rotated regular $s$-gons. The least possible period of the frequency differences is $s\lceil1/(st)\rceil$. For every $l\ge2s$ the right derivative at $\beta_0$ equals $-1$.
\end{theorem}
\begin{proof}\proofmark{stairs}
An $s$-gon attains $1/s$ at $\beta_0$. Use the finite merger tree again, at each node taking $b_l(R)<1/(sM)$. If $M_*$ is the largest internal denominator, take $0<t<1/(sM_*)$ and $st<1/2$. Every terminal block fits width $\beta_0$ because its span is a multiple of $1/M$. Hence each support density is at least $1/s$. If their union has strictly larger density it exceeds $1/s$ by at least $1/(sM)$, too much to be canceled. To improve on $1/s$ there must therefore be several blocks, all with the same support of density $1/s$. Orthogonality requires at least $s$ terms per block. With $l=2s$ exactly two blocks of $s$ terms are possible.

Equality in Cauchy--Schwarz forces the phases of every pair of terms to have constant ratio on the support. That support is contained in a coset of the annihilator of the frequency differences. Their generated subgroup has order at least $s$ and the coset has density at least $1/s$, so the order is $s$. Each block is an $s$-gon, active on the same single residue modulo $s$. Align each by its first point in the arc. The two first points differ by some $0<u\le t$. On the active progression cancellation is possible on at most one residue modulo $\ord(su)\ge\lceil1/(st)\rceil$. With $q=\lceil1/(st)\rceil$ take $u=1/(sq)$ and use the polynomial
\[
                   (1-e(un))\sum_{h=0}^{s-1} e(hn/s).
\]
It attains the bound. The difference group has order $s\,\ord(su)$, proving the period claim. Finally the bound $1/s-t$ from \eqref{p21:degree} and the two-block construction differ by $O_s(t^2)$, giving the right derivative for all larger $l$.
\end{proof}

\section{Effective stability for moving frequencies}\label{p21:sec4}
The array used in \cite[\S49]{b20-iv} has one sample per block. For an odd prime $p$ put $N=2p^2$, $I=\{0,\ldots,N-1\}$ and $n_j=2pj+[j^2]_p$ for $0\le j<p$, where brackets denote the least nonnegative residue. Put $J=\{n_j:0\le j<p\}$. Consider
\[
      f(n)=\sum_{i=1}^l P_i(n/N)\exp(b_i n/N)e(n\theta_i),
      \qquad \theta_i\in\Omega,\quad |b_i|\le B,\quad \deg P_i\le a .
\]
The parameters may all vary with $p$. The $P_i,b_i$ may be complex.

\begin{theorem}\label{p21:effect}
For semialgebraic $\Omega$, rational $B\ge0$ and rational $0\le\eta<\delta_l(\Omega)$ one can compute $p_0$ and rational $c>0$ such that for all primes $p\ge p_0$ and all $E\subseteq J$ of size at most $\eta p$,
\[
              p^{-1}\sum_{n\in J\setminus E}|f(n)|^2
                     \ge c\max_{n\in I}|f(n)|^2 .
\]
For $\eta\ge\delta_l(\Omega)$ no such positive constant exists.
\end{theorem}

\paragraph{Strategy.}
For margins below $1/l$ the pairwise argument of Theorem~\ref{p24:effective} gives a direct recursion. The improvement for a restricted frequency set comes from relations between several phases. We test finitely many Fourier moments at a time and increase the number until a finite obstruction to small energy is found. The principal difficulty is to exclude spurious cancellation between two limiting phases that coincide. The test on multiples of their difference below enforces precisely the needed separation.

\subsection*{Bounded envelopes}
Form clusters by connecting frequencies whose distance in $\T$ is at most $R/N$. Start at $R=1$, put $W=B+7lR$ and take the next scale $R'$ an integer greater than $4(W+1)$. Among $l$ successive steps there is one where no components merge. Treat each step and each possible number $m\le l$ of components separately. With $\theta_g$ chosen in component $g$,
\[
          f(n)=\sum_{g=1}^m e(n\theta_g)F_g(n/N),\qquad
          N\|\theta_g-\theta_h\|_{\T}>R'\quad(g\ne h).
\]
Each $F_g$ solves a monic differential equation of order $D=l(a+1)$ with roots of modulus at most $W$. This follows by absorbing the scaled offsets into the exponents and padding the annihilator with derivative factors.

Normalize the largest absolute component of the initial jets through order $D-1$ to one, ignoring the identically zero record if all jets vanish. Enlarge the parameter space to all such equations with roots bounded by $W$ and all these normalized jets. This is a compact semialgebraic parameter set. Writing each envelope by its companion matrix exponential gives computable uniform bounds $U$ for the value and first derivative on $[0,1]$, for example an integer greater than $(1+W)^D\exp((1+W)^D)$. The record maximum is at most $mU$ in these units.

\subsection*{A finite system of tests}
Let $x_j=j/p$, $y_j=[j^2]_p/p$ and $z_j=n_j\theta\in\T^m$, where $\theta=(\theta_1,\ldots,\theta_m)$. Write $\lambda$ for a candidate probability law on $[0,1]^2\times\T^m$. For $u\in\Z^m$ and a polynomial $P$ define
\[
        M_u(P)=\int P(x,y)e(u\cdot z)\,d\lambda,\qquad
        J_{q,v}(P)=\int_{[0,1]^2}P(x,y)e(vx+qy/2)\,dx\,dy .
\]
At stage $h\ge1$ test $\|u\|_\infty\le h$ and monomials $P=x^i y^j$, $0\le i,j\le h$. Set $\xi=(\delta_l-\eta)/4$. The unknowns include $\theta\in\Omega^m$, the envelope parameters and $\lambda$. Require the following closed constraints.
\begin{enumerate}
\item For $u=0$ require $|M_0(P)-J_{0,0}(P)|\le1/h$.
\item For each nonzero $u$ either $|M_u(P)|\le1/h$ for every tested $P$, or there are a common integer $q$ and real $v$ with $|q|,|v|\le T_h$ satisfying
\[
       |e(u\cdot\theta)-1|\le1/h,\qquad
       |M_u(P)-J_{q,v}(P)|\le1/h
\]
for every tested $P$. When $u=t(e_g-e_{g'})$ for distinct standard basis vectors and $t\ge1$, the second alternative with $q=0$ additionally requires
\begin{equation}\label{p21:multiple}
  |e(\theta_g-\theta_{g'})-1|\ge 1/t
                \quad\hbox{or}\quad |v|\ge tR'.
\end{equation}
\item For $A(x,z)=\sum_g e(z_g)F_g(x)$ require
\[
        \int\min(1,h|A(x,z)|^2)\,d\lambda\le \eta+2\xi .
\]
\end{enumerate}
Here $T_h$ is a computable positive integer chosen next. We will search for a stage at which these constraints are infeasible.

\subsection*{Why large arrays pass the moment tests}
For a phase $\alpha=u\cdot\theta$ use the distance
\[
    d_p(\alpha)=\min_{q,r\in\Z}\max(|q|,|N(\alpha-r)-pq|).
\]
The rectangle bound of Section~\ref{p24:sec5} gives
\[
 \left|p^{-1}\sum_{j=0}^{p-1}\one_V(x_j,y_j)e(n_j\alpha)\right|
 \le 2/T+64(1+\log p)^2/\sqrt p
\]
for rectangles $V$ if $d_p(\alpha)>T$. For $\alpha=0$, subtract the area and use $4/p$ in place of $2/T$. These estimates follow by Fourier expansion of the two truncated geometric sums and the quadratic Gauss sum. For the finite monomial list choose a square mesh so the oscillation in each square is below $1/(8h)$, then $T=T_h$ so $2/T$ times the number of squares is below $1/(8h)$. For sufficiently large computable $p$ this verifies the first alternative for every phase of distance greater than $T_h$, as well as the untwisted test.

Otherwise $\alpha=r+q/(2p)+v/N$ with the indicated bounds. The exact phase is $e(qy_j/2+v n_j/N)$. Replacing $n_j/N$ by $x_j$ costs at most $2\pi T_h/p$. Use a second mesh for $P e(qy/2+vx)$, with oscillation below $1/(8h)$ uniformly for these parameters. The untwisted rectangle bound proves the second alternative for large computable $p$. The rotation constraint follows from $|\alpha-r|\le T_h/(2p)+T_h/N$.

For the multiple test with $q=0$, $t(\theta_g-\theta_{g'})$ differs from an integer by $v/N$. If that integer is a multiple of $t$, the cluster gap gives $|v|>tR'$ for large $p$. Otherwise the difference is close to a nontrivial $t$th root angle and the chord length is at least $1/t$ for large computable $p$, since $2\sin(\pi/t)\ge4/t$ for $t\ge2$. This proves \eqref{p21:multiple}. All lower bounds on $p$ here are uniform in the unknown parameters and can be found by the displayed estimates, taking $p>e^3$ for monotone decay of the logarithmic term.

\subsection*{Termination}
\begin{proof}[Proof of Theorem~\ref{p21:effect}]\proofmark{effect}
Suppose stages of arbitrarily large index were feasible. Pass to limits of laws, frequencies and envelope parameters by compactness. Denote the limits by the same letters. The first test gives uniform area measure in $(x,y)$. For each fixed $u$, the conditional expectation of $e(u\cdot z)$ given $(x,y)$ is either zero or has the form $e(v_u x+q_u y/2)$ with $q_u\in\Z$ and $u\cdot\theta=0$ in $\T$. Indeed pass to a diagonal subsequence on the alternatives. Unbounded modulation tending to infinity gives zero against all fixed monomials by integration by parts or the Riemann--Lebesgue lemma. Otherwise use a convergent subsequence with fixed integer $q$. Density of polynomials identifies the conditional expectation. In the nonzero case its modulus is one, so the character itself equals that function almost surely. The multiple condition persists in every nonzero case with $q=0$.

The indices in the nonzero case form a subgroup $L\le\Z^m$. Both $u\mapsto q_u$ and $u\mapsto v_u$ are additive by multiplying characters and using uniqueness on a square of positive area. Extend them to linear functionals represented by $a',b'\in\R^m$, respectively. Define
\[
     K=\{w\in\T^m:u\cdot w=0\pmod1\text{ for every }u\in L\}.
\]
Then $\theta\in K$, and the conditional distribution of $z$ equals that of $w+b'x+a'y/2$ with $w$ Haar on $K$. This follows by testing all characters, using the elementary annihilator identity $K^\perp=L$ from integer normal form. The identity component $K^0$ is a torus and $K/K^0$ is finite.

Group indices $g$ whose coordinate characters on $K^0$ agree and whose $a'_g$ agree. Choose one group with a nonzero envelope. For $g,g'$ in it, some positive multiple $t(e_g-e_{g'})$ lies in $L$, so $\theta_g-\theta_{g'}$ is rational. If the two phases coincide in $\T$, then \eqref{p21:multiple} gives
\[
                 |b'_g-b'_{g'}|\ge R'.
\]
Consequently in this group the functions $F_g(x)e(b'_g x)$ belonging to one common phase have disjoint exponent sets, since each original exponent has modulus at most $W$ and $2\pi R'>2W$. Their sum with arbitrary nonzero constant weights cannot vanish identically if one of them is nonzero, by independence of polynomial exponentials.

Partition the finite set of components into orbits under translation by $\theta$. Choose a representative $w_0$ for one such orbit. On the components represented by $w_0+j\theta$, the chosen group's coefficient after factoring out its common connected character and $y$-phase is
\[
                  \sum_{g\ {\rm in\ group}}
                  e((w_0)_g)F_g(x)e(b'_g x)e(j\theta_g).
\]
After collecting identical frequencies at least one coefficient is nonzero for almost every $x$, by analytic uniqueness and the preceding separation. All differences of frequencies here have periods dividing the orbit length, since the corresponding character ratios are trivial on $K^0$. Thus the coefficient is nonzero on at least a fraction $\delta_l(\Omega)$ of this orbit for almost every $x$. On each such component the whole sum cannot vanish identically as a function of the connected torus variable and $y$, by independence of the distinct character and exponential pairs. Its zero set there has measure zero, by one-variable analytic uniqueness iterated in coordinates. Integrating proves
\[
                         \lambda\{A\ne0\}\ge\delta_l(\Omega).
\]
But the third test at any fixed cutoff $h_0$ follows from all stages $h\ge h_0$ by monotonicity. Passing to limits and then letting $h_0$ grow gives $\lambda\{A\ne0\}\le\eta+2\xi$, a contradiction.

\paragraph{Finding an empty stage.}
For a fixed stage the number of real integrals tested is finite. By Carath\'eodory's theorem their vector is realized by a probability measure with at most one more atom than that number, since the domain is compact. The constraints can therefore be tested for emptiness by a terminating search whenever they are empty. Indeed split the finite disjunctions and integer choices, leaving compact boxes with rational bounds. Semialgebraic membership, including $\Omega$, can be tested on each closed subbox by real quantifier elimination. All other functions have uniformly computable enclosures with errors tending to zero under refinement, by Taylor expansion for the matrix exponential and ordinary exponential on bounded arguments. The integrals $J_{q,v}$ can equivalently be enclosed by Riemann sums with derivative bounds. Use circle coordinates for $e(\theta_g)$ so the character tests are polynomial there. Discard boxes disjoint from the semialgebraic constraints or violating a closed analytic inequality by a certified positive margin. If arbitrarily fine boxes survived, a convergent subsequence would give a feasible point by closedness. Run these searches in parallel over stages until one certifies emptiness. Exact decisions about equality of transcendental quantities are unnecessary.

For that stage $h$, take $p$ beyond the effective moment bounds and large enough that replacing $x_j$ by $n_j/N$ in the last test changes its average by at most $\xi$, using $2hm^2U^2/p\le\xi$. The weighted average using the true samples is then greater than $\eta+\xi$. Erasing $\eta p$ terms leaves more than $\xi$. Since $\min(1,h|f|^2)\le h|f|^2$, the required constant can be taken as $\xi/(hm^2U^2)$ in this case. Minimize the constants and maximize the prime bounds over the finitely many scales and component counts.

Finally Theorem~\ref{p21:period} gives a minimizing periodic pattern. Shift the time index so at most a fraction $\delta_l(\Omega)$ of the samples lie in its support, by averaging over a period. Erasing these kills the signal on $J$ while the full grid eventually contains a whole period. This proves sharpness.
\end{proof}

\begin{corollary}\label{p21:use}
For $k$-term fits with allowed set $\Omega$ as above, the sharp limiting condition for unknown corruption fraction $\tau$ and declared erasure fraction $\sigma$ is the strict region
\[
                       2\tau+\sigma<\delta_{2k}(\Omega).
\]
Every rational point there has computable stability constants and admits deterministic subsets of $O(\log N)$ sites on the quadratic array for estimation in maximum norm. For real radial drift the sites and a stable decoder can be computed in polynomial time in $N$ and data size for fixed parameters. Strictly beyond the boundary identification fails for growing designs.
\end{corollary}
\begin{proof}\proofmark{use}
Choose rational $\gamma>0$ preserving strictness with $\tau+\gamma$. Subtract two fits on the full design and apply Theorem~\ref{p21:effect} to their difference, deleting the union of bad sites. Use the tuple transfer of Theorems~\ref{p24:thin}, \ref{p24:algorithm} and~\ref{p24:sidon} for the smaller design. Real radial drift fits inside the algebraic annulus there. For complex drift, existence of a logarithmic design follows by using the range family of the larger unrestricted algebraic annulus to select sites, while transferring tuples only in the given class. For the converse split the minimizing pattern into two lists, erase the allowed disagreements and divide the remaining discrepancies between two corruption sets. Strict inequality absorbs the rounding of counts. At equality finite integer budgets can matter.
\end{proof}
\par\endgroup

\begingroup
\piece{VIII}{Right derivatives and accumulation of band edges}{22}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[p22:proof:#1]{\ref*{p22:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{p22:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\dens}{\operatorname{dens}}
\newcommand{\ord}{\operatorname{ord}}

\section{A derivative at every width}\label{p22:sec1}
How many samples of a periodic signal can vanish in one period? To hide a nonzero signal, the erased set must contain every index at which the signal survives. Thus a lower bound for the support gives a threshold for erasures. We ask how this fraction changes when the allowed frequency band widens.

Set $e(x)=\exp(2\pi i x)$. A sum has the form
\[
          P(n)=\sum_{i=1}^k a_i e(n\theta_i),\qquad 1\le k\le l ,
\]
with nonzero coefficients and distinct rational frequencies modulo one in a common closed arc of length $\beta$. Common shifts of frequency leave the support unchanged. Write $\dens$ for the fraction in a period, and $d_l(\beta)$ for the minimum of $\dens\{P\ne0\}$. We prove attainment below. The degree bound $d_l(\beta)\ge1-\beta$ follows by rotating the frequencies to a grid starting at zero and counting roots of a polynomial of degree at most $\lfloor M\beta\rfloor$ on the grid of order $M$.

\begin{maintheorem}[Right derivative]\label{p22:der}
Fix $0\le\beta<1$ and set $d=d_l(\beta)$. If $l=1$ or $d<d_{\lfloor l/2\rfloor}(\beta)$, the function is constant on a right neighborhood. In every other case for all sufficiently small $t>0$,
\[
                  d-t\le d_l(\beta+t)\le d-t+O_{\beta,l}(t^2).
\]
Consequently $d_l'(\beta+)$ is zero in the first case and $-1$ in the second.
\end{maintheorem}

Let $k_0$ be the least number of terms attaining $d$ at $\beta$. We say that $m$ copies fit when $mk_0\le l$. If two copies fit, one can subtract a modulation of a minimizer from itself. The resulting binomial factor kills a whole residue class. Theorem~\ref{p22:fac} explains why every minimizer just to the right of $\beta$ comes from translated copies. With four copies we may do this twice.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.42cm,y=.36cm,every node/.style={font=\normalsize}]
\foreach \i in {0,...,11}{
 \foreach \j in {0,...,11}{
    \fill[navy!13] (\i,\j)rectangle+(.90,.90);}
 \fill[sea!85] (1,\i)rectangle+(.90,.90);
 \draw[white,line width=.65pt](1.18,\i+.45)--(1.72,\i+.45);}
\fill[rust](0,0)rectangle+(.9,.9);
\draw[white,line width=.75pt](.19,.19)--(.71,.71)(.19,.71)--(.71,.19);
\foreach \i in {0,1,5,11}{\node[below]at(\i+.45,-.1){\small $\i$};}
\foreach \i in {0,5,11}{\node[left]at(-.12,\i+.45){\small $\i$};}
\node at(6,-1.9){$r$};
\node at(-1.95,6){$a$};
\node at (5.95,13.25){$n=12a+r$};
\begin{scope}[xshift=6.72cm]
\node[sea] at(7.5,13.25){$1-e((n-1)/12)$};
\node[rust] at(7.5,9.3){$1-e(n/144)$};
\draw[sea,thick,->](1.2,12.25) -| (-14.55,11.4);
\node[anchor=west,sea,fill=white,inner sep=1pt] at(1,11.43){$r=1\quad(12\text{ zeros})$};
\draw[rust,thick,->](.6,8.44)--(-3.1,8.44)--(-15.55,.45);
\node[anchor=west,rust]at(1,7.56){$a=r=0\quad(1\text{ zero})$};
\node at (7.5,4.75){Frequencies in units of $1/144$};
\draw[ax](0,2.65)--(15,2.65);
\foreach \x in {0,1,12,13}{
\fill[navy](.5+\x,2.65)circle(2.4pt);
}
\foreach \x/\labelx in {.25/0,1.7/1,12.17/12,13.86/13}
\node[below]at(\x,2.49){\small $\labelx$};
\node at (7.4,-1.42){$d_4(13/144)=1-13/144$};
\end{scope}
\end{tikzpicture}
\caption{Four frequencies attain the degree bound. Multiply the two binomials at right. The first removes a column of the period, the second one further cell. They have no common zero. The product has degree thirteen in $e(n/144)$, so no other zero is possible.}\label{p22:fig:period}
\end{figure}

The right accumulation criterion and the derivative at $\beta=1-1/s$ for $l\ge2s$ are in Theorems~\ref{p21:band} and~\ref{p21:stairs}. The new point in the general case is a lower bound relative to $d$, even when the degree bound at $\beta$ alone leaves a gap. We use the frequency grouping behind the residue calculation of \cite[\S49]{b20-iv} and the finite argument of \hyperref[part:21]{Part~VII}.

\begin{table}[H]
\pdfbookmark[1]{Table of results}{p22:front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{p22:tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
Every $0\le\beta<1$ & The right derivative is zero or $-1$. In the former case the threshold is locally constant on the right. & \pfat{der}\\
At least two copies & Every nearby minimizer factors. A finite list determines the factor at the old width. & \pfat{fac}\\
Four or five copies & Two forms of zero sets suffice. The quartic error has an interval of normalized limits $[0,C_4]$ with $0<C_4<\infty$. & \pfat{four}, \pfat{sharp}\\
Two or three copies & Divisibility tests give the local formula. The quadratic error has an interval of normalized limits with a computable rational endpoint. & \pfat{two}, \pfat{osc}\\
At least $2^j$ copies, $j\ge1$ & Successive binomial factors bound the error by $O_{\beta,l}(t^{2^j})$. & \pfat{poly}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Why there is a minimum.}
We give the finite argument also for irrational $\beta$. For a sum of $j$ characters with all difference orders greater than $R$ the zero density is at most $B_j(R)$, where
\[
          B_1=0,\qquad B_j=(R^{-1}+B_{j-1})^{1/2}.
\]
Subtract from a translate the original sum times the translation phase of one term. The difference loses that term. On fewer than $1/R$ of translates it vanishes identically, since the phase of another term must agree. Average the density of the intersection of the zeros with a translate. This gives the square of the zero density, proving the recursion by induction.

Start with a singleton block for each frequency. At each node record relative rational offsets inside each block, with common denominator $M$. For every pair admitting a rational relative shift making the two blocks disjoint and jointly admissible, record one such shift and the least common multiple of its order with $M$. Write $L$ for the maximum of $M$ and these integers. For rational $\beta$ such shifts are found by testing finitely many linear conditions, choosing which point starts the arc and which offsets wrap around. For irrational $\beta$ only existence is needed. Choose $R$ with $B_l(R)<1/L$. Branch on all mergers where a cross difference has order at most $MR$. This fixes the relative shift up to finitely many choices. The tree is finite since each step reduces the block count.

Follow a given list as long as a merger is possible. If more than one block remains, let $U$ be the union of the active residue sets modulo $M$. On each residue the active terms from different blocks now give characters with difference orders above $R$. Hence support density exceeds $|U|/M-1/L$. If the blocks have disjoint supports, keep any one. Otherwise choose two sharing an active residue and use the recorded shift. Rescale one to force cancellation at this residue in the resulting period, which is at most $L$. This gives a nonzero sum of density at most $|U|/M-1/L$. A final single block already has period at most $M$ up to modulation. Thus a bounded period always suffices. One checks any prescribed zeros by a Fourier submatrix kernel over a cyclotomic field, discarding zero coefficients. This proves attainment and gives an effective calculation for rational $\beta$.

\section{Factorization near an accumulation point}\label{p22:sec2}
Write $Z(P)$ for the zero set, and $|P|_0$ for the number of frequencies with nonzero coefficients.

\begin{theorem}[Factorization]\label{p22:fac}
If $2k_0\le l$, then $\beta$ is rational. There is a finite computable list $\mathcal P$ of sums at width $\beta$ with density of support $d$, each using both endpoints $0,\beta$ (one point if $\beta=0$). For all sufficiently small $t>0$, every minimizer at $\beta+t$ has, up to common modulation, the form
\[
 P(n)Q(n),\quad P\in\mathcal P,\quad
 Q(n)=\sum_{j=1}^m b_j e(nu_j),\quad 0=u_1<\cdots<u_m\le t,
 \quad 2\le m\le\left\lfloor l/|P|_0\right\rfloor .
\]
Conversely every such product with rational $u_j$ and nonzero $b_j$ is admissible and uses exactly $m|P|_0$ terms. The threshold is $d$ minus the maximum of $\dens(\supp P\cap Z(Q))$ over these products. The right neighborhood is computable from $\beta,l$.
\end{theorem}

\begin{proof}\proofmark{fac}
A minimizer with $k_0$ terms must have span $\beta$. Otherwise multiply it by $1-e((n-r)u)$ for a sufficiently small positive rational $u$, where $r$ is an active index. This gives a nonzero sum with at most $2k_0$ terms at the same width and strictly smaller support. The span is one minus a largest circular gap and is rational. Write $b$ for the denominator of $\beta$ and $a$ for that of $d$. Use the preceding finite argument to compute $d$.

Start with singleton blocks of the frequencies, recording only the relative positions inside each block. At a node of common internal denominator $M$, choose $R$ so large that $B_l(R)<1/(aM)$. Allow any merger of two blocks with a cross difference of order at most $MR$, recording all possible relative shifts arising in this way. Keep distinct frequencies. The tree is finite because there are finitely many choices at each of at most $l-1$ mergers. Let $M_*$ be the largest internal denominator on the tree. Choose $0<t<1/(bM_*)$ with $\beta+t<1$.

Take a minimizing list at the larger width. Keep merging while possible, then rotate each remaining block separately to start at zero using the order in the enclosing arc. Its length is a multiple of $1/M$ at the terminal node, hence at most $\beta$. Its support density is at least $d$. Let $U$ be the union of the active index sets modulo $M$. Along any progression $n=r+Mj$ the active blocks contribute single characters in $j$ whose difference orders exceed $R$. Their cancellations therefore remove less than $1/(aM)$ from the density $|U|/M$.

Duplicating a $k_0$-term minimizer with an arbitrarily small shift now gives strict improvement at $\beta+t$. Thus at least two blocks remain. If $|U|/M>d$ the excess is at least $1/(aM)$, impossible. Every block therefore has precisely the same support $U$ and density $d$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm]
\foreach \a/\b/\c/\y in {0/2.3/8/2.6,.75/3.05/8.75/1.38,1.28/3.58/9.28/.16}{
\draw[navy!40] (0,\y)--(9.68,\y);
\draw[very thick,sea] (\a,\y)--(\c,\y);
\foreach \x in {\a,\b,\c}\fill[navy](\x,\y)circle(2.7pt);}
\draw[rust,<->,thick] (0,3.22)--(8,3.22)node[midway,above]{$\beta$};
\draw[rust,<->,thick] (8,3.22)--(9.68,3.22)node[midway,above]{$t$};
\draw[dotted](8,0)--(8,3.2);
\draw[dotted](9.68,0)--(9.68,3.2);
\foreach \y/\textt in {2.6/0,1.38/u_2,.16/u_3}\node[anchor=west]at(9.93,\y){$\textt$};
\end{tikzpicture}
\caption{After moving each first frequency to zero, two blocks with the same active indices must be proportional. Otherwise their difference, scaled to cancel at one active index, already improves the threshold at width $\beta$. The right-hand labels are the first frequencies before alignment.}
\end{figure}

Align any two blocks at zero. If they are not proportional, a linear combination killing one active residue is nonzero, still fits $[0,\beta]$, and uses no more than the sum of their numbers of terms. It strictly improves $d$. Hence all aligned blocks are scalar multiples of one sum $P$. Its span must equal $\beta$, by the duplication argument since at least two copies fit. Their first frequencies therefore lie in an interval of length $t$. This proves the factorization.

To obtain the finite list, retain every aligned block in the tree with width $\beta$, at most $l/2$ terms and support density $d$. For each prescribed support modulo its denominator, the space annihilating the other rows has dimension at most one if such a sum exists. Otherwise one further active row could be killed. Normalize one coefficient to one and solve over a cyclotomic field. All rotations determined by possible first frequencies are included. The bound on $t$ keeps different translates disjoint, since positive internal gaps are at least $1/M_*$. This proves the converse and the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p22:der}]\proofmark{der}
For $l=1$ the density is identically one. When $2k_0>l\ge2$, right constancy follows by taking the finite tree error less than $d_{\lfloor l/2\rfloor}(\beta)-d$ and shrinking $t$ so every remaining internal block already fits at $\beta$. Two blocks would include one with at most $\lfloor l/2\rfloor$ terms and could not attain the minimum.

Otherwise the degree bound applied to $Q$ limits the additional zero density to $t$. Conversely choose a $k_0$-term minimizer at $\beta$ of period $M$, take $q=M\lceil1/(Mt)\rceil$, and multiply by $1-e((n-r)/q)$ at an active $r$. The product loses exactly $1/q\ge t-Mt^2$ in support. This gives the two bounds.
\end{proof}

\section{Explicit consequences}\label{p22:sec3}
\begin{corollary}\label{p22:poly}
If $2^j k_0\le l$ and $j\ge1$, then
\[
            0\le d_l(\beta+t)-d+t=O_{\beta,l}(t^{2^j}).
\]
In particular the error is $O(t^4)$ as soon as four copies fit.
\end{corollary}
\begin{proof}\proofmark{poly}
Choose a $k_0$-term minimizer of period $M$. Put $D=jM$ and take distinct active residues $r_1,\ldots,r_j$ modulo $D$, available by lifting one active residue modulo $M$. Start with $t_0=t$. As long as $t_{i-1}>0$, take
\[
             q_i=D\left\lceil\frac1{D t_{i-1}}\right\rceil,\qquad
             t_i=t_{i-1}-1/q_i .
\]
Multiply by $1-e((n-r_i)/q_i)$ and stop at zero remainder or after $j$ steps. Each removed progression lies inside the original support. They are disjoint because their residues modulo $D$ differ. The number of terms at most doubles per step, the total increase in width is at most $t$, and the remaining error is at most $t_j$ or zero. Since $t_i\le D t_{i-1}^2$, iteration gives the assertion. The lower bound is Theorem~\ref{p22:der}.
\end{proof}

To state a formula beyond the derivative, take $M_P$ to be an internal period for a block $P\in\mathcal P$ and write $S_P$ for its active residues. For a positive integer $q$ a progression modulo $q$ lies inside $\supp P$ precisely when some entire residue class modulo $\gcd(q,M_P)$ is in $S_P$, by the Chinese remainder theorem. For $b=1,2$ let $\mathcal D_b$ consist of the divisors $g$ of some $M_P$ for which
\[
    (b+1)|P|_0\le l,\qquad
    S_P\text{ contains a full residue class modulo }g.
\]
These are finite, and one can delete any element divisible by another in the same list. For each nonempty list define
\[
              Q_b(t)=\min_{g\in\mathcal D_b}g\left\lceil\frac b{gt}\right\rceil .
\]

\begin{maintheorem}\label{p22:two}
If $2k_0\le l<4k_0$, then for all sufficiently small $t>0$,
\[
        d_l(\beta+t)=d-
               \max_{b=1,2\st\mathcal D_b\ne\varnothing}\frac{b}{Q_b(t)} .
\]
With $\beta,l$ fixed, the local calculation at a rational increment takes polynomial time in its bit length, including the output of a minimizing frequency list.
\end{maintheorem}
\begin{proof}\proofmark{two}
Use Theorem~\ref{p22:fac}. The second factor has $b+1=2$ or $3$ terms. Its least difference period $q$ satisfies $q\ge b/t$ by the spacing of a $q$-grid. It has at most $b$ zero residues modulo $q$. For three terms, normalize the first phase to one. In an equation $a_1+a_2 u+a_3 v=0$ with both phases on the unit circle, $a_2u$ lies on two circles with distinct centers. There are at most two solutions, and phase pairs separate the residues by minimality of $q$.

If any of the $b$ available residues is absent or only partially active on $P$, the density removed is at most $(b-1/M_P)/q\le t(1-1/(bM_P))$. This loses to the bound $t-O(t^2)$ for small $t$, uniformly over the finite list. Otherwise $q$ is a multiple of an element of $\mathcal D_b$ and $q\ge Q_b(t)$. Conversely take $q=Q_b(t)$ and a corresponding $P,g$. Choose $b$ distinct residues modulo $q$ in the full active class modulo $g$, possible for small $t$. A polynomial in $e(n/q)$ with these $b$ roots uses at most $b+1$ terms and spans width $b/q$. It removes exactly $b/q$. All tests after the fixed precomputation involve finitely many integer operations on numbers of the indicated bit size, with coefficients expressible as sums of roots of unity.
\end{proof}

\begin{corollary}\label{p22:osc}
Under the hypotheses of Theorem~\ref{p22:two} the quadratic order cannot be improved uniformly. In fact the set of subsequential limits of
\[
                      \frac{d_l(\beta+t)-d+t}{t^2}
\]
is a closed interval $[0,C]$ with a computable positive rational endpoint.
\end{corollary}
\begin{proof}\proofmark{osc}
Write $y=1/t$. For each available pair $b,g$ the next possible value of $q/b$ is
$y+u_{b,g}(y)=(g/b)\lceil by/g\rceil$. Set $u(y)=\min u_{b,g}(y)$. Then the quotient in the statement is $u(y)/(1+u(y)/y)$. The union of the lattices $(g/b)\Z$ repeats with a common integer period. The values of $u$ on any gap of this union run from arbitrarily near the gap length to zero. Its largest gap $C$ gives exactly the claimed interval of limits.
\end{proof}

\paragraph{Regular polygons.}
Let $s\ge2$ be an integer. At $\beta=1-1/s$, the degree bound gives $d\ge1/s$. Orthogonality and Cauchy--Schwarz force $k_0\ge s$ and an $s$-gon gives equality. When $l=2s$ or $2s+1$, every block in Theorem~\ref{p22:fac} has $s$ terms. Equality in the elementary support bound forces the relative phases of all terms to agree up to fixed factors on the support. Thus the group generated by their frequency differences has order at most $s$, and hence exactly $s$. Only one residue modulo $s$ is active. It follows that
\[
  d_l(1-1/s+t)=\frac1s-\frac1{s\lceil1/(st)\rceil},
       \qquad l=2s,\ 2s+1.
\]
For $s=1$ the formula with $l=2$ still holds, while Theorem~\ref{p22:two} gives $d_3(t)=1-2/\lceil2/t\rceil$ near zero. For arbitrary $l\ge 2s$ the factorization also gives a useful comparison. With $m=\lfloor l/s\rfloor$,
\[
         \frac1s-1+d_m(t)\ \le\ d_l(1-1/s+t)\
                          \le\frac1s\, d_m(st).
\]
Indeed the extra zeros have density at most $1-d_m(t)$. For the upper bound multiply an $s$-gon active on $0\bmod s$ by a minimizer at width $st$ with its frequencies divided by $s$. On the active progression this reproduces the narrower problem.

\section{Four and five translated copies}\label{p22:sec4}

Continue to assume $2k_0\le l$ and fix a common multiple $M$ of the internal periods of the finite list $\mathcal P$, including the period of a shortest minimizer. We may enlarge $M$ in what follows. A class is called active for $P$ when it is contained in $\supp P$. The period of $Q$ below means the least common denominator of its frequency differences. The next theorem replaces a search over arbitrarily large periods by two explicit forms.

\begin{theorem}[Four or five copies]\label{p22:four}
If $4k_0\le l<6k_0$, there is a computable integer $C$ depending only on $\beta,l$ such that the following calculation gives $d-d_l(\beta+t)$ for all sufficiently small $t>0$. For each $P\in\mathcal P$ put $m=\lfloor l/|P|_0\rfloor$. Take the largest of the following admissible numbers over the list.
\begin{enumerate}
\item Take $b/q$ for positive integers $b\le C$ and
\[
               b/t\le q\le b/(t-Mt^2)
\]
if a degree $b$ polynomial with at most $m$ nonzero coefficients has $b$ distinct roots $e(a/q)$ with all corresponding classes $a\bmod q$ active for $P$.
\item When $m\ge4$, take the density of a union of two active classes $a\bmod q,c\bmod r$ with $1/q+1/r\le t$.
\end{enumerate}
For fixed $\beta,l$ and rational $t$ the first calculation takes polynomial time in the bit length of $t$. The second uses $O(t^{-1}\log(2/t))$ integer operations on numbers of bit length $O_{\beta,l}(1+\log(1/t))$ including a divisor sieve.
\end{theorem}

\begin{proof}\proofmark{four}
Both constructions work. Figure~\ref{p22:fig:period} gives an example where the second reaches the degree bound. In the first, substitute $e(n/q)$ in the polynomial. In the second, multiply $P$ by
\[
               (1-e((n-a)/q))(1-e((n-c)/r)).
\]
For necessity, take a maximizing $P Q$ in Theorem~\ref{p22:fac}, with $Q$ having $s\le5$ terms. Its zeros remove at least $t-Mt^2$ of the original support by the one-binomial construction. Denote its period by $Q_0$.

\paragraph{How the zeros split.}
At a zero partition the $s$ terms into minimal vanishing subsums. For each block normalize by one term. The other phases are roots of unity satisfying an inhomogeneous linear equation with fixed nonzero complex coefficients and no vanishing subsum. The rank-zero case of Evertse, Schlickewei and Schmidt \cite[Theorem 1.1]{b22-ess} bounds the number of these phase tuples by a computable constant depending only on $s$. A two-term block has only one ratio. Thus the entire zero set is a union of at most $N$ classes, with $N$ an absolute effective constant for $s\le5$. For a given partition $\pi$ each such class has modulus
\[
 q_\pi=\operatorname{lcm}\{\ord(u_i-u_j):i,j
                 \text{ in the same block of }\pi\}.
\]
This follows by fixing all within-block ratios. Each modulus is at least $1/t$ because each nonzero difference has magnitude at most $t$. A one-block partition has modulus $Q_0$.

\paragraph{Two partitions of small modulus.}
Choose $L>8N^2+4N$ and call a modulus small if it is at most $L/t$. Suppose $Q_0>2L^2/t$. Two distinct contributing partitions of small modulus must each have two blocks, of sizes $2+2$ or $2+3$. Their union as equivalence relations generates the full relation, since two distinct bipartitions have no common proper coarsening. Consequently $\operatorname{lcm}(q_\pi,q_{\pi'})=Q_0$. If the partitions share a pair within a block, their moduli have gcd at least $1/t$, a contradiction. Such a pair always exists at size five by placing the five indices in the four intersection cells.

This leaves two distinct matchings on four indices. Label the frequencies $u_{ij}$ for $i,j\in\{0,1\}$ so that one matching pairs rows and the other pairs columns. Then
\[
                u_{00}-u_{01}-u_{10}+u_{11}
\]
belongs to both $(1/q_\pi)\Z$ and $(1/q_{\pi'})\Z$. If nonzero, its magnitude at most $2t$ forces $\gcd(q_\pi,q_{\pi'})\ge1/(2t)$, again impossible. Thus the two row gaps agree as signed numbers. At any common cancellation of the two row pairs the coefficient ratios agree too. The $2$ by $2$ coefficient matrix has rank one. Hence $Q$ factors into two binomials up to modulation.

\paragraph{Just one small partition.}
If a product has not yet been found there must be a contributing partition of modulus $q\le2N/t$, since otherwise the loss is at most $t/2$. All other partitions together contribute at most $Nt/L$. In each of the two blocks of this partition subtract the least frequency. The remaining frequencies are integer multiples of $1/q$ giving two polynomials of degrees at most $b=\lfloor qt\rfloor$. Zeros of the partition require common roots on this grid. Fewer than $b$ common roots would give a loss at most
\[
                (b-1)/q+Nt/L\le t-t/(2N)+Nt/L<t-Mt^2
\]
for small $t$. Thus both polynomials have degree $b$ and the same $b$ roots. They are proportional. This rules out unequal block sizes and gives a product of binomials for two pairs.

\paragraph{Bounded period.}
If $q=Q_0\le 2L^2/t$, normalize the first frequency to zero to obtain a polynomial of degree $b\le qt$. It has to have $b$ distinct roots on the grid, each active. Missing even a fraction $1/M$ of a class would cost at least $1/(Mq)$ compared to $t$, which exceeds $Mt^2$ for small $t$. This proves the first alternative with $C=\lceil2L^2\rceil$.

\paragraph{Products.}
In a product of binomials the total span is the sum of the two absolute gaps, since the two extreme coefficients are nonzero. A binomial contributes either no zeros or one class of modulus the order of its gap. A factor with no zeros can be replaced by a binomial having a zero at a remaining active index with the same gap. Replace the two positive gaps by $1/q,1/r$ with the same orders and prescribe the same zero classes by choosing the coefficients. This cannot increase the width.

If a class modulo $r$ is only partly active its contribution beyond the other class is at most $(1-1/M)/r$. Replace $r$ by $r'=M\lceil r/M\rceil$ and choose the new offset uniformly among the active residues modulo $r'$. Its mean additional contribution is at least $(1-M/q)/r'$ since the support has density at least $1/M$. This is strictly larger for small $t$, since $q,r\ge1/t$. The same argument applies to the other factor. Thus both classes must be active.

\paragraph{The finite computations.}
For fixed $b$ the first interval has bounded length. To test a candidate $q$, take the monic polynomial with $b$ distinct prescribed roots and choose which elementary symmetric functions must vanish to enforce the term bound. Each vanishing is a sum of a bounded number of roots of unity. Partition its terms into minimal vanishing sums. By Mann's theorem \cite{b22-mann} the ratios within each such part have orders dividing the product of the primes up to its size. Thus one can enumerate finitely many possible ratios, keeping those tuples that vanish and lie in the group of $q$th roots. This leaves linear congruences modulo $q$ in the $b$ root indices. Activity imposes finitely many choices of classes modulo $\gcd(q,M)$, which are also linear congruences after multiplication by $q/\gcd(q,M)$. Exclude equal indices by inclusion and exclusion on pairs. Smith normal form counts solutions to each resulting system, since a diagonal entry $u$ gives either zero solutions or $\gcd(q,u)$ according to divisibility of the right side. All dimensions are bounded and integer bit complexity is polynomial.

In the second alternative take $q\le r$. We need only $1/t<q\le3/t$, since a larger $q$ gives density below $t-Mt^2$. For each template list the active classes $a\bmod u,c\bmod v$ with $u,v\mid M$. Use them to prescribe offsets modulo these divisors with $u\mid q,v\mid r$. They cover every active possibility by the Chinese remainder theorem. With $g=\gcd(q,r)$ the intersection is forced for all offsets exactly when
\[
                       g\mid H,\qquad H=\gcd(u,v,a-c).
\]
Indeed the offset difference must always vanish modulo $g$. If this fails disjoint offsets exist. The best density is therefore $1/q+1/r$ minus $g/(qr)$ in the forced case, with no subtraction otherwise.

For each $q$ seek $r\ge\max(q,1/(t-1/q))$. Test the first such $r$ in each residue modulo $M$ compatible with $v\mid r$. This covers the forced case since there $g=\gcd(q,r,M)$ is fixed in the residue class, and any earlier unforced case does at least as well. For the unforced case also test the first $r$ divisible by $\operatorname{lcm}(e,v)$ for each divisor $e$ of $q$ with $e\nmid H$. These candidates suffice because every unforced pair supplies such a divisor. The divisor lists through $3/t$ require $O(t^{-1}\log(2/t))$ entries by summing the numbers of multiples. This proves the computation bounds. The accompanying \texttt{band\_pairs.py} implements the second alternative, including the choice of offsets.
\end{proof}

\begin{corollary}\label{p22:sharp}
If $4k_0\le l<6k_0$, the set of subsequential limits of
\[
                   \frac{d_l(\beta+t)-d+t}{t^4}
\]
is a closed interval $[0,C_4]$ with $0<C_4<\infty$.
\end{corollary}
\begin{proof}\proofmark{sharp}
Corollary~\ref{p22:poly} gives boundedness. The error is zero at $t=1/(jM)$ by a single active progression. To prove a positive upper limit fix small $T$ and take $t\in[T,2T]$. An error below $cT^4$ puts $t$ within $cT^4$ above one of the candidate losses. The first alternative gives $O(1/T)$ candidates. In the second we have $1/(2T)\le q\le3/T$. All losses for this $q$ are at most $1/q+1/r$ and at least $1/q$. Divide at $R=\lceil c^{-1/2}T^{-2}\rceil$. For $r\le R$ there are at most two candidate values per pair. For $r>R$ the entire range has length at most $1/R+cT^4$. The total covered length is at most
\[
       O(cT^3)+O(T^{-1})(2RcT^4+1/R+cT^4)=O(\sqrt c\,T)
\]
for $0<c\le1$. Choose $c$ small, independently of $T$. This proves the strict lower bound on the upper limit.

Finally the loss $d-d_l(\beta+t)$ is nondecreasing. Take $0<z<C_4=\limsup_{t\downarrow0}(d_l(\beta+t)-d+t)/t^4$. Choose arbitrarily small $b>0$ with normalized error above $z$, and $a\in(0,b)$ with error zero. The function $F(t)=t-zt^4-(d-d_l(\beta+t))$ increases by at most $v-u$ between $u<v$. On a mesh of $[a,b]$ of width at most $a^5$, the first nonnegative value therefore lies in $[0,a^5]$. Dividing by the fourth power of the mesh point gives a normalized error within $a$ of $z$. This proves the interval.
\end{proof}

\paragraph{Effect on acquisition.}
In Theorem~\ref{p21:effect} on quadratic sampling, the smallest periodic support density is the sharp erasure fraction for a uniform stability estimate, also for bounded scaled drifts and polynomial amplitudes. Theorem~\ref{p22:der} therefore gives the loss of tolerable erasures from increasing the allowed band. For unknown error locations in a comparison of two $k$-term signals use $l=2k$ and count the union of the two possible corrupt sets. These deductions concern the limiting fraction. A fixed finite aperture still requires a stability bound.

\begin{research}\label{question-4}
At arbitrary fixed sparsity, can one compute the threshold on every rational band in time polynomial in the bit length of its width?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}